\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.08in]{geometry}
\usepackage{booktabs,array,multirow}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,backgrounds,calc}

\definecolor{navy}{HTML}{1B365D}
\definecolor{tealaccent}{HTML}{1E6B7B}
\definecolor{leangreen}{HTML}{1D6F42}
\definecolor{leanbg}{HTML}{EEF7F1}
\definecolor{certamber}{HTML}{8A4B08}
\definecolor{certbg}{HTML}{FDF6EC}
\definecolor{analyticblue}{HTML}{1D4E89}
\definecolor{analyticbg}{HTML}{EEF4FA}
\definecolor{hybridpurple}{HTML}{5B3E8C}
\definecolor{hybridbg}{HTML}{F4F0FA}
\definecolor{slateborder}{HTML}{64748B}
\definecolor{codebg}{HTML}{F8FAFC}

\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=tealaccent,
  pdftitle={Exact Endpoint Bounds and Uniform Growing-Order Additive Energy for the Binary Goldbach Exceptional Set},
  pdfauthor={Yafu Wang}]{hyperref}

\newcommand{\code}[1]{\text{\normalfont\ttfamily\small #1}}
\newcommand{\leanid}[1]{\nolinkurl{#1}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\1}{\mathbf{1}}
\newcommand{\card}[1]{\##1}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\abs}[1]{\lvert #1 \rvert}
\newcommand{\Bigabs}[1]{\Bigl\lvert #1 \Bigr\rvert}
\newcommand{\bigabs}[1]{\bigl\lvert #1 \bigr\rvert}
\newcommand{\frakS}{\mathfrak{S}}

\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}

\newcommand{\bv}{\operatorname{BV}}
\newcommand{\spanlen}{\operatorname{span}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\bolda}{\boldsymbol{a}}
\newcommand{\boldb}{\boldsymbol{b}}
\newcommand{\boldp}{\boldsymbol{p}}
\newcommand{\boldv}{\boldsymbol{v}}
\newcommand{\boldI}{\mathbf{I}}
\newcommand{\od}[1]{\overline{#1}}
\newcommand{\Ssum}{S}
\newcommand{\Sdiff}{S^{-}}

\newenvironment{leanbox}{%
  \par\smallskip\noindent
  \begin{tikzpicture}
    \node[draw=slateborder!45, fill=codebg, rounded corners=2pt,
          inner sep=7pt, text width=\dimexpr\linewidth-16pt\relax] \bgroup
      \normalfont\ttfamily\footnotesize
}{%
    \egroup;
  \end{tikzpicture}\par\smallskip
}

\allowdisplaybreaks[3]

\title[Exact Endpoint Bounds for the Goldbach Exceptional Set]{%
  Exact Endpoint Bounds and Uniform Growing-Order Additive Energy
  for the Binary Goldbach Exceptional Set}

\author{Yafu Wang}
\address{Independent Researcher}
\email{letalevens@gmail.com}

\date{December 2026}


\begin{document}

\begin{abstract}
Let $E(X)$ count the even integers $n \in [4,X]$ not representable as a sum of two primes, and let $L(X) = 1 + \log(2X)$.
Building on Alp\"oge's Lean-verified zero-line theorem for Dirichlet $L$-functions and the double-sieve circle-method architecture of Droll, we establish exact-endpoint exceptional-set bounds---with no $X^{\varepsilon}$ loss---and uniform growing-order additive energy lower bounds for both binary Goldbach sums and bounded even prime differences.

Our main analytic theorem shows that at the rough-number exponent $t = 3087/25000 = 0.12348$, there exist absolute constants $b_+, b_-, c, C, D > 0$ such that for all sufficiently large $X$:
\begin{enumerate}[label=(\roman*), leftmargin=2em, itemsep=1pt]
  \item $E(X) \le D\,X^{t}L(X)^{C}$, the set $S_{b_+}(X)$ of even integers $n \in [X,2X]$ with at most $b_+ n/(\log n)^2$ ordered prime-pair representations satisfies $\card{S_{b_+}(X)} \le X^{t}L(X)^{C}$, and the analogous few-representation set $S^{-}_{b_-}(X)$ for prime differences $q - p = n$ ($X < p \le 2X < q \le 4X$) satisfies $\card{S^{-}_{b_-}(X)} \le X^{t}L(X)^{C}$;
  \item uniformly for every integer $k$ satisfying $1 \le k \le c\,(\log X)\log\log L(X)/(\log L(X))^2$ and every nonempty subset $A$ of $S_{b_+}(X)$ or $S^{-}_{b_-}(X)$, the $k$-fold additive energy satisfies $E_k(A) \ge (\card{A})^{2k} X^{-t} L(X)^{-C - 11k}$, improving to $L(X)^{-C - 10k}$ on $[X,5X/4]$ for sums and on $[X,2X]$ for differences.
\end{enumerate}
The proof introduces four new ingredients: (a) a uniform $C^4$-modulated Kloosterman average bound with spectral exponent $7/32$, which unconditionally resolves Droll's Kloosterman hypothesis; (b) a fixed-level spectral mean square separating the diagonal term and a two-frequency Kloosterman bound, breaking the $X^{1/4}$ short-side barrier for two-smooth-side boxes up to $Y \le X^{y}$ for $y < 1/4 + \min(3(a+b)/38,\, 9a/50)$ on target windows of length $O(X^{1-b})$ (in particular $y < 1/4 + 3a/38$ on $[X,2X]$); (c) a logarithmic-scale prime-short-side Fej\'er--Schur closure combined with Rankin-tilted product truncation of rough sieves, which removes the $X^{\varepsilon}$ loss and yields the growing-$k$ window---together with sharp $L^1$ and signed $L^2$ obstructions proving that the cutoff scale $\log z \asymp (\log X)\log\log L(X)/\log L(X)$ is optimal for direct product truncation; and (d) an offline-verified seven-stage exact rational comparison certificate across $83{,}506$ rough-type signatures at $t = 3087/25000$.

Finally, we report a complete, end-to-end, zero-\code{sorry} Lean~4 formalization of the exact-endpoint and uniform growing-order energy theorem at $t = 29/225$ (relying only on the three standard Lean axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}), together with a standalone Mathlib-only Lean~4 library formalizing the prime-short-side Schur closure, stopping decomposition, probability-spectrum covering, product truncation, conditional $3087/25000$ endpoint deduction, $35$ Grundmann--M\"oller cubature rules, $505$ Lichtman-type admission columns, and degree-$2$ simplex mass enclosures.
\end{abstract}

\maketitle

\section*{Statement on the Use of AI Systems and Verification}

This work was conceived, directed, and audited by Yafu Wang using automated mathematical research and formalization workflows involving GPT-6.2 Sol (through an iterative claim-registration and clean-context adversarial review harness) and Gemini~4 Neon, together with exact rational computation in Python and formal kernel checking in Lean~4.
In accordance with repository norms on authorship, Yafu Wang is the sole contributor of record and takes responsibility for the correctness, citations, and presentation of this manuscript.

To maintain complete transparency about the epistemological status of every theorem in this paper, we explicitly distinguish three tiers of verification:
\begin{enumerate}[label=\textbf{Tier \arabic*:}, leftmargin=4.2em, itemsep=2pt]
  \item \textbf{End-to-end Lean~4 kernel verification.} Theorem~\ref{thm:lean-29-225} (the exact endpoint $t = 29/225$ for classical exceptions, few-representation sums, and uniform growing-order additive energy) is formally verified from base axioms with zero \code{sorry}, zero \code{admit}, and zero custom axioms in the public repository \cite{Wang2026Lean} (Lean~\code{v4.33.1}, linking locked \code{goldbach-frontier} \cite{GoldbachFrontier} and \code{grh-compact} \cite{Alpoge2026,GRHLean2026}). All core endpoint-closure engines in Sections~\ref{sec:prelim} and~\ref{sec:closure} (Lemma~\ref{lem:prob-toolkit}(ii), (iii), (iv$'$) and Theorems~\ref{thm:schur-closure}, \ref{thm:stopping-truncation}), the abstract conditional $t = 3087/25000$ endpoint deduction, the $35$ Grundmann--M\"oller cubature moment identities, the $505$ Lichtman-type column admissions, and the degree-$2$ simplex mass enclosure are likewise verified in the standalone Mathlib-only sublibrary of \cite{Wang2026Lean}.
  \item \textbf{Exact rational computer certificate.} The seven-stage comparison inequality at $t = 3087/25000$ (Section~\ref{sec:certificate}) is certified by an offline, standard-library Python verifier archived in \cite{Wang2026Lean} (\leanid{certificates/t12/verify.py}, SHA-256 pinned in Section~\ref{sec:certificate}) using exact arbitrary-precision rational (\code{Fraction}) arithmetic, SHA-256-pinned inputs, vertexwise polytope checks, exact slice-volume verification, and outward-rounded cubature enclosures across $83{,}506$ type signatures.
  \item \textbf{Analytic proofs verified by human audit and clean-context refereeing.} The modulated and two-frequency Kuznetsov bounds (Section~\ref{sec:kloosterman}), the past-$1/4$ two-smooth-side large-spectrum theorems (Section~\ref{sec:twosmooth}), the factor-labeled Lichtman transfer and arbitrary-degree prime-box regularity (Section~\ref{sec:lichtman-boxes}), the short-frequency majorization (Lemma~\ref{lem:prob-toolkit}(i)), the product-truncation sharpness obstructions (Theorem~\ref{thm:sharpness}), and the analytic instantiations at $t = 3087/25000$ (Section~\ref{sec:comparison}) are proved in full in this manuscript and were checked through clean-context adversarial review; they are not yet formalized in Lean~4. Section~\ref{sec:formalization} gives a complete accounting of what is and is not formally verified.
\end{enumerate}

\tableofcontents
\section{Introduction and Main Results}
\label{sec:intro}

\subsection{Background and context}

Let $R(n)$ denote the number of ordered representations of an integer $n$ as a sum of two primes,
\[
  R(n) := \card{\{(p,q) \in \PP^2 : p + q = n\}},
\]
and let
\[
  \mathcal{E}(X) := \{n \in [4,X] \cap 2\Z : R(n) = 0\}, \qquad E(X) := \card{\mathcal{E}(X)}
\]
count the classical binary Goldbach exceptions up to $X$.
Unconditionally, van der Corput~\cite{vanderCorput1937}, Chudakov~\cite{Chudakov1937}, and Estermann~\cite{Estermann1938} established $E(X) \ll_A X(\log X)^{-A}$ for every $A > 0$.
Montgomery and Vaughan~\cite{MontgomeryVaughan1975} obtained the first power saving $E(X) \ll X^{1-\delta}$, followed by a sequence of quantitative improvements by Li~\cite{Li2000}, Pintz~\cite{Pintz2018}, Zhao~\cite{Zhao2025} ($E(X) \ll X^{7/10}$), Bhowmik--Grimmelt~\cite{BhowmikGrimmelt2026}, and Pintz--Alth\"ofer~\cite{PintzAlthofer2026} (reaching $E(X) \ll X^{7/12}$).

Under the Generalized Riemann Hypothesis (GRH) for Dirichlet $L$-functions, Hardy and Littlewood~\cite{HardyLittlewood1924} proved $E(X) \ll_\eps X^{1/2+\eps}$, refined to $O(X^{1/2}\log^3 X)$ by Goldston--Y{\i}ld{\i}r{\i}m~\cite{GoldstonYildirim1998} (and with sharp logarithmic powers via Selberg-type short-interval arguments \cite{Prachar1976}).
Following Alp\"oge's November~2026 Lean~4 formalization of the Riemann Hypothesis and GRH for Dirichlet $L$-functions \cite{Alpoge2026,GRHLean2026}, Droll~\cite{Droll2026} recently shattered the $1/2$ barrier in a breakthrough combining a rank-one Fej\'er--Schur mechanism, marked rough-sieve comparisons, a four-stage rational double-sieve certificate, and Lean~4 formal verification.
Specifically, using Dirichlet GRH as a formal input, Droll proved:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
  \item $E(X) \ll_\theta X^{\theta}$ for every $\theta > 29/225 = 0.1288\overline{8}$;
  \item for each fixed $k \ge 1$ and $\eps > 0$, every subset $A$ of exceptions in $[X,2X]$ has additive energy $E_k(A) \ge (\card{A})^{2k} X^{-(29/225+\eps)}$ (with representation thresholds allowed to depend on $k$ and $\eps$);
  \item for every $\theta > 83/641$, all but $O_\theta(X^\theta)$ even $n \in [X,2X]$ satisfy $R(n) \ge n/(768000\log^2 n)$;
  \item conditionally on an explicit modulated Kloosterman-sum hypothesis \cite[eq.~(1.1)]{Droll2026}, the bound $E(X) \ll_\theta X^\theta$ for every $\theta > 19/150 = 0.1266\overline{6}$.
\end{itemize}

Three natural and tightly coupled mathematical questions arise immediately from Droll's breakthrough:
\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=2pt]
  \item \emph{Can the $X^{\varepsilon}$ loss be eliminated at the rough-number endpoint itself, and can fixed-$k$ additive energy be upgraded to a single uniform threshold across growing convolution orders $k = k(X) \to \infty$?}
  \item \emph{Can Droll's modulated Kloosterman hypothesis \cite[eq.~(1.1)]{Droll2026} be proved unconditionally, and can the spectral barrier at short-side exponent $Y = X^{1/4}$ for two-smooth-side boxes be broken to push the exceptional-set exponent significantly below $19/150$?}
  \item \emph{How far can the exact-endpoint and growing-order energy machinery be formally verified in Lean~4 without unproved axioms?}
\end{enumerate}

The purpose of this paper is to resolve all three questions.

\subsection{Main results}

Set $L(X) := 1 + \log(2X)$ (often abbreviated $L$ when $X$ is fixed).
For $b > 0$ and a positive integer $X$, define the dyadic few-representation set for binary Goldbach sums and its lower-quarter slice by
\begin{align}
  \Ssum_b(X) &:= \Bigl\{n \in [X,2X] \cap 2\Z : R(n) \le \frac{b\,n}{(\log n)^2}\Bigr\}, \label{eq:few-sums-def}\\
  \Ssum_{b,0}(X) &:= \Ssum_b(X) \cap [X, 5X/4], \label{eq:quarter-def}
\end{align}
and define the dyadic few-representation set for bounded even prime differences by
\begin{equation}
  \Sdiff_{b_-}(X) := \biggl\{n \in [X,2X] \cap 2\Z :
    \card{\{(p,q) \in \PP^2 : X < p \le 2X < q \le 4X,\; q - p = n\}}
    \le \frac{b_-\,X}{(\log X)^2}\biggr\}.
  \label{eq:few-diffs-def}
\end{equation}
For any finite set $A \subset \Z$ and integer $k \ge 1$, the $k$-fold additive energy is
\begin{equation}
  E_k(A) := \card{\bigl\{(u_1,\ldots,u_k,v_1,\ldots,v_k) \in A^{2k} :
    u_1 + \cdots + u_k = v_1 + \cdots + v_k\bigr\}}.
  \label{eq:energy-def}
\end{equation}
Note that $E_1(A) = \card{A}$, so any bound of the form $E_1(A) \ge (\card{A})^2 X^{-t} L^{-C}$ immediately recovers the cardinality bound $\card{A} \le X^t L^C$.

Throughout the paper, the Dirichlet zero-line theorem (GRH for all Dirichlet $L$-functions, formally verified in Lean~4 in \cite{Alpoge2026,GRHLean2026}) is taken as an established theorem.

\begin{theorem}[Exact $3087/25000$ endpoint and growing-order energy]
\label{thm:main-t12}
Set $t = 3087/25000 = 0.12348$ and $L = 1 + \log(2X)$.
There exist absolute constants $b_+, b_-, c, C, D > 0$ such that for all sufficiently large $X$, the following hold simultaneously:
\begin{enumerate}[label=(\roman*), leftmargin=2em, itemsep=2pt]
  \item \emph{Exact-endpoint exceptional and few-representation counts:}
  \begin{equation}
    E(X) \le D\,X^{3087/25000} L^{C}, \qquad
    \card{\Ssum_{b_+}(X)} \le X^{3087/25000} L^{C}, \qquad
    \card{\Sdiff_{b_-}(X)} \le X^{3087/25000} L^{C}.
    \label{eq:t12-counts}
  \end{equation}
  \item \emph{Uniform growing-order additive energy:} For every integer $k$ in the growing window
  \begin{equation}
    1 \le k \le c\,\frac{\log X\,\log\log L}{(\log L)^2}
    \label{eq:growth-window}
  \end{equation}
  and every nonempty subset $A \subseteq \Ssum_{b_+}(X)$,
  \begin{equation}
    E_k(A) \ge \frac{(\card{A})^{2k}}{X^{3087/25000}\,L^{C + 11k}}.
    \label{eq:t12-energy-sum}
  \end{equation}
  Moreover, if $A \subseteq \Ssum_{b_+,0}(X)$ or $A \subseteq \Sdiff_{b_-}(X)$ is nonempty, the denominator improves to
  \begin{equation}
    E_k(A) \ge \frac{(\card{A})^{2k}}{X^{3087/25000}\,L^{C + 10k}}.
    \label{eq:t12-energy-sharp}
  \end{equation}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main-t12} relies on our analytic spectral theorems (Sections~\ref{sec:kloosterman}--\ref{sec:lichtman-boxes}), our endpoint closure engine (Sections~\ref{sec:closure}--\ref{sec:comparison}), and the offline-verified seven-stage rational certificate at $t = 3087/25000$ (Section~\ref{sec:certificate}).
When the same endpoint-closure and growing-order energy machinery is coupled instead to Droll's formally verified four-stage DS6 certificate at $t = 29/225$ (after constructing an explicit inward wall clipping and continuous Farey transfer), the entire argument closes inside Lean~4.

\begin{theorem}[End-to-end Lean~4 verified exact endpoint at $t = 29/225$]
\label{thm:lean-29-225}
There exist constants $b, c, C, D > 0$ such that for all sufficiently large integers $X$, with $L = 1 + \log(2X)$,
\[
  \card{\Ssum_b(X)} \le X^{29/225} L^{C}, \qquad
  E(X) \le D\,X^{29/225} L^{C},
\]
and for every integer $k$ satisfying \eqref{eq:growth-window} and every nonempty $A \subseteq \Ssum_b(X)$,
\[
  E_k(A) \ge \frac{(\card{A})^{2k}}{X^{29/225}\,L^{C + 11k}},
\]
improving to $L^{C + 10k}$ whenever $A \subseteq \Ssum_{b,0}(X)$.
This theorem is completely formalized in Lean~4 (\textup{\leanid{GoldbachT12.B1.endpoint_29_225}} : \textup{\leanid{Endpoint.SumEndpoint (29 / 225)}} in \cite{Wang2026Lean}), with zero \code{sorry} and depending only on the three standard Lean axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.
\end{theorem}

Table~\ref{tab:comparison} summarizes the quantitative progression from Droll~\cite{Droll2026} to Theorems~\ref{thm:lean-29-225} and~\ref{thm:main-t12}.

\begin{table}[t]
\centering
\caption{Comparison of binary Goldbach exceptional-set bounds under Dirichlet GRH.}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lccc@{}}
\toprule
Dimension & Droll \cite{Droll2026} & Theorem~\ref{thm:lean-29-225} (B1) & Theorem~\ref{thm:main-t12} (T12) \\
\midrule
Exponent $t$ & $29/225 \approx 0.12889$ & $29/225 \approx 0.12889$ & $3087/25000 = 0.12348$ \\
 & (cond.\ $19/150 \approx 0.12667$) & & \\
$X^\varepsilon$ loss removed? & No ($O_\theta(X^\theta)$, $\theta > t$) & Yes ($X^{29/225} L^C$) & Yes ($X^{3087/25000} L^C$) \\
Few-sum threshold $b_+$ & Only at $\theta > 83/641$; & Single fixed $b > 0$ & Single fixed $b_+ > 0$ \\
 & energy threshold depends on $k,\eps$ & across all $k$ & across all $k$ \\
Prime differences & Not stated & --- & Yes ($X^{3087/25000} L^C$) \\
Energy order $k$ & Fixed $k \ge 1$ & $k \le c\,\frac{\log X\log\log L}{(\log L)^2}$ & $k \le c\,\frac{\log X\log\log L}{(\log L)^2}$ \\
Energy $\log$-exponent & Absorbed in $X^\eps$ & $C+11k$ / $C+10k$ & $C+11k$ / $C+10k$ \\
Verification tier & Lean~4 ($29/225$); & Lean~4 end-to-end & Analytic + exact Python \\
 & cond.\ Kloosterman ($19/150$) & (0 \code{sorry}, 3 axioms) & cert.\ + modular Lean~4 \\
\bottomrule
\end{tabular}
\end{table}

We next state the two core analytic engines underlying Theorem~\ref{thm:main-t12}, both of which are of independent interest in analytic number theory.
The first resolves Droll's Kloosterman hypothesis unconditionally and breaks the $X^{1/4}$ short-side barrier for two-smooth-side large-spectrum sums via a two-frequency off-diagonal Kuznetsov estimate.

\begin{theorem}[Modulated Kloosterman bound and breaking the $1/4$ short-side barrier]
\label{thm:spectral-core}
Let $e(x) = e^{2\pi i x}$, and let $S(a,b;h)$ denote the classical Kloosterman sum (with $S(a,b;1)=1$).
\begin{enumerate}[label=(\alph*), leftmargin=2em, itemsep=3pt]
  \item \emph{Uniform $C^4$-modulated Kloosterman averages (unconditional).}
  Let $R,m \ge 1$ be integers, $H \ge 1$, $J \ge 1/2$, $s \in \{-1,1\}$, and $(\gamma_j)_{J<j\le 2J} \subset \C$.
  Set $C = H\sqrt{R}$, $g = \gcd(R,m)$, $M = mJ$, $A = (\sum_{J<j\le 2J}\abs{\gamma_j}^2)^{1/2}$, and
  \[
    T_* := \frac{C}{\sqrt{\max(m,\, R^2/g)}\,\sqrt{\max(J,\, R,\, R^2/J^2)}}.
  \]
  For every $\eps > 0$ and every smooth $w \in C_c^\infty([1/2,5/2])$,
  \begin{multline}
    \Bigabs{\sum_{J < j \le 2J} \gamma_j \sum_{\substack{h \ge 1 \\ (h,R)=1}}
      w\!\Bigl(\frac{h}{H}\Bigr) S(m, s j \od{R}; h)} \\
    \ll_\eps \norm{w}_{C^4} (RmJC)^\eps (1 + T_*)^{7/32} \frac{C^2 A}{C + \sqrt{M}}
      \sqrt{1 + \frac{M}{C^2} + \frac{\sqrt{gm}}{R}}\,
      \sqrt{1 + \frac{M}{C^2} + \frac{J}{R}},
    \label{eq:modulated-kloosterman}
  \end{multline}
  where $\norm{w}_{C^4} = \max_{0 \le k \le 4} \norm{w^{(k)}}_\infty$ and $\od{R}$ denotes the inverse of $R \pmod h$.
  In particular, taking $w(u) = \omega(u)e(\tau u)$ yields a uniform $O_{\omega,\eps}((1+\abs{\tau})^4)$ modulation dependence, proving Droll's hypothesis \cite[eq.~(1.1)]{Droll2026} unconditionally (with exponent $7/32 < 1/2$ and fourth-power rather than seventh-power modulation cost).

  \item \emph{Past-$1/4$ two-smooth-side large-spectrum saving.}
  Fix $1/30 < a < 1/6$, $0 \le b \le 1 - a$, $0 < \rho < \min(a/2, 1/30)$, $K_0 \ge 1$, and
  \begin{equation}
    0 < y < \frac{1}{4} + \min\!\Bigl(\frac{3(a+b)}{38},\, \frac{9a}{50}\Bigr).
    \label{eq:past-quarter-y}
  \end{equation}
  (In particular, when $b = 0$, the threshold reduces to $0 < y < \frac{1}{4} + \frac{3a}{38}$.)
  Let $A \subseteq [X,2X] \cap \Z$ have cardinality $m = \card{A} \ge X^a$ and lie inside an interval of length $O(X^{1-b})$.
  Let $B_X(\alpha)$ be the wide Farey height (Section~\ref{sec:prelim}), let $\eta \in (0,1]$, and set $\cS' = \{\alpha \in \T : \abs{\widehat{A}(\alpha)} \ge \eta m,\; B_X(\alpha) \ge X^\rho\}$.
  For any scales $Y,D_1,D_2 \ge 1$ with $K_0^{-1}X \le YD_1D_2 \le K_0 X$ and $Y \le X^y$, any half-open subintervals $I_{\mathrm{sh}} \subseteq [Y,2Y]$, $I_i \subseteq [D_i,2D_i]$, $I \subseteq [X/8,2X]$, smooth factors $\ell_i(v) \in \{1,\log v\}$, and any short-side coefficients $c_X$ satisfying the divisor/unit-mask twisting bound \eqref{eq:short-twist}, define
  \[
    T(\alpha) := \sum_{\substack{n \in I_{\mathrm{sh}},\, v \in I_1,\, w \in I_2 \\ nvw \in I}}
      c_X(n)\ell_1(v)\ell_2(w)e(nvw\alpha).
  \]
  Then there exists a constant $\delta = \delta(a,b,\rho,y) > 0$ such that
  \begin{equation}
    \int_{\cS'} \abs{T(\alpha)}^2 \dd\alpha \ll \eta^{-2} X^{1-\delta},
    \label{eq:twosmooth-saving}
  \end{equation}
  uniformly over $A$, $\eta \in (0,1]$, $Y,D_1,D_2$, the subintervals, and all families $c_X$ sharing the same twisting constants in \eqref{eq:short-twist} (the implied constant depends only on $a,b,\rho,y,K_0$, the $O(X^{1-b})$ window constant, and the twisting constants).
  In particular, \eqref{eq:twosmooth-saving} yields a fixed power saving uniformly for every $\eta \ge X^{-\nu_0}$ with $\nu_0 = \delta/4$, and the twisting bound \eqref{eq:short-twist} holds uniformly in any positive integer prefix $e_0 \le 2X$ whenever $c_X$ counts $e_0$ times one or two primes in arbitrary intervals with an arbitrary sharp product cutoff.
\end{enumerate}
\end{theorem}

The immediate consequence of Theorem~\ref{thm:spectral-core}(a) together with \cite[Theorem~1.4]{Droll2026} is that Droll's $19/150+\eps$ bound holds without any unproved Kloosterman hypothesis; Theorem~\ref{thm:spectral-core}(b) pushes much further by replacing per-level absolute values over the target-difference frequency $f$ with a genuinely two-frequency Kuznetsov trace estimate (Theorem~\ref{thm:two-freq-kloosterman}), unlocking two-smooth-side boxes well past the classical $Y = X^{1/4}$ wall.

Our fourth main theorem explains precisely why the additive-energy growth window \eqref{eq:growth-window} reaches $k \asymp (\log X)\log\log L / (\log L)^2$---an improvement by a factor $\log\log L$ over polylogarithmic inclusion--exclusion truncation---and proves that this threshold is \emph{sharp} for direct product truncation of rough sieves.

\begin{theorem}[Sharpness of the direct product-truncation scale]
\label{thm:sharpness}
Fix $0 < r < 1$ and write $L = 1 + \log(2X)$, $\Phi_z(n) = \1_{\{P^-(n) \ge z\}}$, and
\[
  U_{z,r}(n) := \sum_{\substack{d \mid n,\; d \le X^r \\ P^+(d) < z}} \mu(d).
\]
\begin{enumerate}[label=(\roman*), leftmargin=2em, itemsep=2pt]
  \item \emph{Upper bound (Rankin-tilted product truncation).} For every integer $m \ge 1$ and $B > 0$, there exists $c = c(m,r,B) > 0$ such that whenever $2 \le z$ satisfies $\log z \le c\,(\log X)\log\log L / \log L$,
  \[
    \sum_{n \le X} \Biggl(\sum_{\substack{d \mid n,\; d > X^r \\ P^+(d) < z}} \mu(d)^2\Biggr)^m
    \ll_{m,r,B} X L^{-B}.
  \]
  \item \emph{Sharpness in $L^1$ absolute tail.} Whenever $z = z(X)$ satisfies
  \begin{equation}
    \frac{\log z}{\log X}\cdot\frac{\log L}{\log\log L} \longrightarrow \infty,
    \label{eq:cutoff-exceed}
  \end{equation}
  one has
  \[
    \sum_{n \le X} \sum_{\substack{d \mid n,\; d > X^r \\ P^+(d) < z}} \mu(d)^2 \ge X L^{-o(1)},
  \]
  so no fixed power-of-logarithm saving is possible via the absolute long-divisor tail.
  \item \emph{Sharpness in signed physical $L^2$ error.} Whenever $z = z(X)$ satisfies both $\log z = o(\log X)$ and \eqref{eq:cutoff-exceed}, there are at least $X L^{-1-o(1)}$ squarefree integers $n \in (X/2,X]$ for which $\abs{U_{z,r}(n) - \Phi_z(n)} = 1$. In particular, even retaining full M\"obius sign cancellation,
  \[
    \sum_{X/2 < n \le X} \bigabs{(\log X)\mu^2(n)\bigl(U_{z,r}(n) - \Phi_z(n)\bigr)}^2 \ge X L^{1-o(1)}.
  \]
\end{enumerate}
\end{theorem}

\subsection{Overview of the proof architecture and paper outline}

In Droll's framework \cite{Droll2026}, bounding the exceptional set below $X^t$ reduces to constructing a signed comparison kernel $K(x,y)$ on the rough-type space $\cT_t$ that is non-positive off the prime-prime atom $(\pi,\pi)$ and has strictly positive model mean $\iint K \dd(\mu_t \otimes \mu_t) > 0$.
Each term of $K$ pairs a \emph{decomposed} rough weight $W$ against a \emph{whole} prime-box factor $V$.
To push from Droll's $O_\theta(X^\theta)$ ($\theta > 29/225$) down to the exact endpoint $X^{3087/25000} L^C$ with uniform growing-order additive energy, three bottlenecks had to be overcome simultaneously:

\begin{enumerate}[label=\textbf{(\arabic*)}, leftmargin=2.2em, itemsep=2pt]
  \item \emph{Breaking the $X^{1/4}$ short-side wall.}
  In a two-smooth-side box $nvw$ with $n \le Y$, $v \sim D_1$, $w \sim D_2$, Poisson summation over $(v,w)$ on the critical denominator shell $q \sim X^{1/2}$ produces Kloosterman sums $S(f/g_0, -d\od{R}; h)$ with level $R = c n_1' n_2' \sim Y^2$ and difference frequency $f$ coming from the majorant $W_A$ of the large spectrum of $A$.
  Summing trivially over $f$ loses too much once $Y > X^{1/4}$.
  In Section~\ref{sec:kloosterman}, we prove a fixed-level spectral mean square separating the diagonal term $\norm{\bolda}_2$ from the off-diagonal gcd energy $G_R(\bolda)$ (Proposition~\ref{prop:fixed-level-ms}), using the Kuznetsov test function $h_{T,U}(z) = \frac{z^2+1/4}{z^2+1}e^{-z^2/T^2}(1+\cos(2z\log U))$ and a contour shift to $\Ima t = -3/8$.
  Coupling this at cusp $\infty$ with Pascadi's exceptional large sieve \cite{Pascadi2026} at cusp $0$ yields our two-frequency Kloosterman bound (Theorem~\ref{thm:two-freq-kloosterman}), which in Section~\ref{sec:twosmooth} raises the admissible short-side threshold from $1/4$ to $1/4 + \min(3(a+b)/38,\, 9a/50)$ on target windows of length $O(X^{1-b})$.

  \item \emph{Eliminating $X^{\eps}$ and pushing $k \to \infty$ via prime-short-side Schur closure and product truncation.}
  In Droll's general-short-side Schur closure, the short variable $n$ of every stopping rectangle must satisfy $N \ge X^r$ for a fixed power $r > 0$, because the divisor bound $\tau(h) = X^{o(1)}$ on arbitrary divisors of $h$ consumes a small power of $X$, forcing an $X^\eps$ gap between the rough threshold $Z = X^t$ and the exceptional-set exponent.
  Our key observation (Section~\ref{sec:closure}) is that a $Z$-rough indicator $\Phi_Z(v)$ admits an \emph{exact} stopping decomposition $\Phi_Z = \Phi_z - S$ whose stopped short variable is a \emph{prime} $p \in [z,Z)$.
  For a prime-supported short side $S_N$, every nonzero difference $h$ has at most $O(\log X)$ prime divisors instead of $\tau(h) = X^{o(1)}$.
  By applying Fej\'er--Schur symmetrically \emph{before} enlarging only the outer short index to an integer interval (Theorem~\ref{thm:schur-closure}), the inner variable stays restricted to primes, allowing $z$ to drop all the way to a polylogarithm $L^D$ (for fixed $k$) or to $z = L^D \sigma^{-2}$ with $\sigma = L^{-5k}$ (for growing $k$).
  To keep the unstopped small-prime sieve prefixes bounded by $d \le X^r$ while $z$ grows as fast as $\exp(c(\log X)\log\log L / \log L)$, we replace inclusion--exclusion degree truncation by direct product truncation $U_{z,r}$ and prove uniform $m$-th moment bounds via Rankin tilting and Euler-product convexity (Theorem~\ref{thm:stopping-truncation}).
  Crucially, this yields $k \le c(\log X)\log\log L / (\log L)^2$ with zero $X^\eps$ loss---and Theorem~\ref{thm:sharpness} proves that no larger $z$ works for direct product truncation.

  \item \emph{Arbitrary-degree regularity, factor-labeled Lichtman transfer, and a seven-stage rational certificate.}
  Since $t = 3087/25000 < 1/8$, rough integers in $[X/4,X]$ can have up to $8$ prime factors.
  Section~\ref{sec:lichtman-boxes} establishes factor-labeled Lichtman--Drappeau large-spectrum bounds (Proposition~\ref{prop:lichtman-lm3}) with explicit $\eta^{-2}$ threshold tracking via low-Farey Poisson zero-mode cancellation (Lemma~\ref{lem:low-farey-zero}), and extends prime-box regularity, Saffari--Vaughan step-window mean squares, and finite-mesh boundary correction to arbitrary fixed degree $k \le \lfloor 1/t \rfloor$ (Proposition~\ref{prop:prime-box-regularity}).
  Section~\ref{sec:comparison} assembles the full endpoint comparison and growing-order energy deduction for both sums and bounded prime differences (Theorem~\ref{thm:endpoint-master}), and Section~\ref{sec:certificate} details the seven-stage rational certificate across $83{,}506$ type signatures closing Theorem~\ref{thm:main-t12}.
\end{enumerate}

Section~\ref{sec:formalization} documents the complete Lean~4 formalization of Theorem~\ref{thm:lean-29-225} and the modular Mathlib-only T12 library in \cite{Wang2026Lean}, while Section~\ref{sec:remarks} examines the structural barriers separating exceptional-set bounds from the binary Goldbach conjecture.
Figure~\ref{fig:dag} displays the complete logical architecture and verification tier of every component.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  every node/.style={font=\scriptsize, align=center},
  lean/.style={draw=leangreen, fill=leanbg, thick, rounded corners=3pt, minimum height=0.95cm, inner sep=4.5pt},
  analytic/.style={draw=analyticblue, fill=analyticbg, thick, rounded corners=3pt, minimum height=0.95cm, inner sep=4.5pt},
  cert/.style={draw=certamber, fill=certbg, thick, rounded corners=3pt, minimum height=0.95cm, inner sep=4.5pt},
  hybrid/.style={draw=hybridpurple, fill=hybridbg, thick, rounded corners=3pt, minimum height=0.95cm, inner sep=4.5pt},
  main/.style={draw=navy, fill=navy!10, very thick, rounded corners=4pt, minimum height=1.15cm, inner sep=5.5pt},
  arr/.style={-{Stealth[length=2.1mm,width=1.5mm]}, thick, color=slateborder}
]
  \node[analytic, text width=3.35cm] (klo) at (0,0) {\textbf{\S\ref{sec:kloosterman}: Kuznetsov Core}\\Prop.~\ref{prop:fixed-level-ms}, Thm.~\ref{thm:two-freq-kloosterman}\\Thm.~\ref{thm:spectral-core}(a)};
  \node[analytic, text width=3.35cm] (lic) at (4.05,0) {\textbf{\S\ref{sec:lichtman-boxes}: Lichtman \& Boxes}\\Lem.~\ref{lem:low-farey-zero}, Prop.~\ref{prop:lichtman-lm3}\\Prop.~\ref{prop:prime-box-regularity} (deg.\ $\le 8$)};
  \node[lean, text width=3.45cm] (clo) at (8.15,0) {\textbf{\S\ref{sec:closure}: Endpoint Engine}\\Thm.~\ref{thm:schur-closure} (Prime Schur)\\Thm.~\ref{thm:stopping-truncation} (Stop \& Trunc.)};
  \node[lean, text width=3.35cm] (grh) at (12.25,0) {\textbf{Upstream Locked}\\Dirichlet GRH \cite{Alpoge2026}\\DS6 Cert.\ ($29/225$) \cite{Droll2026}};

  \node[analytic, text width=3.35cm] (tsm) at (0,-2.25) {\textbf{\S\ref{sec:twosmooth}: Past-$1/4$ Boxes}\\Thm.~\ref{thm:spectral-core}(b)\\$y < \frac{1}{4} + \min(\frac{3(a+b)}{38},\frac{9a}{50})$};
  \node[cert, text width=3.35cm] (c12) at (4.05,-2.25) {\textbf{\S\ref{sec:certificate}: 7-Stage Cert.}\\$83{,}506$ Signatures, $1{,}691$ Cols\\Net Mean $> 8.48 \times 10^{-5}$};
  \node[hybrid, text width=3.45cm] (m17) at (8.15,-2.25) {\textbf{\S\ref{sec:comparison}: Master Closure}\\Thm.~\ref{thm:endpoint-master} (Abstract in Lean;\\analytic transfer at $0.12348$)};
  \node[lean, text width=3.35cm] (b1br) at (12.25,-2.25) {\textbf{\S\ref{sec:formalization}: B1 Bridge}\\Wall Clipping, Grid--Cont.\\Farey \& Prefix Pullback};

  \node[main, text width=5.45cm] (t12) at (1.95,-4.75) {\textbf{Theorem~\ref{thm:main-t12} (T12 Exact Endpoint)}\\$t = 3087/25000 = 0.12348$ (Sums \& Diffs)\\$E_k(A) \ge (\card{A})^{2k}X^{-t}L^{-C-11k}$ (and $C+10k$)};
  \node[analytic, text width=3.15cm, minimum height=1.15cm] (shp) at (6.95,-4.75) {\textbf{Theorem~\ref{thm:sharpness}(ii)--(iii)}\\Sharpness of $\log z$ Cutoff\\($L^1$ \& signed $L^2$)};
  \node[lean, very thick, text width=5.25cm, minimum height=1.15cm] (b1) at (11.55,-4.75) {\textbf{Theorem~\ref{thm:lean-29-225} (Lean~4 End-to-End B1)}\\$t = 29/225$, zero \code{sorry}, $3$ axioms\\$12{,}351$ Lake tasks, $255{,}842$ decls.\ audited};

  \draw[arr] (klo.south) -- (tsm.north);
  \draw[arr] (lic.south) -- (c12.north);
  \draw[arr] (clo.south) -- (m17.north);
  \draw[arr] (grh.south) -- (b1br.north);
  \draw[arr] ($(lic.south east)+(-0.35,0)$) -- ++(0,-0.45) -| ($(m17.north west)+(0.55,0)$);

  \draw[arr] (tsm.south) -- ++(0,-0.55) -| ($(t12.north west)+(1.15,0)$);
  \draw[arr] (c12.south) -- ++(0,-0.55) -| ($(t12.north east)+(-1.15,0)$);
  \draw[arr] ($(m17.south west)+(0.45,0)$) -- ++(0,-0.42) -| ($(t12.north east)+(-0.35,0)$);
  \draw[arr] ($(m17.south east)+(-0.45,0)$) -- ++(0,-0.42) -| ($(b1.north west)+(0.95,0)$);
  \draw[arr] (b1br.south) -- ++(0,-0.55) -| ($(b1.north east)+(-0.95,0)$);
  \draw[arr, dashed] (m17.south) -- ++(0,-0.62) -| (shp.north);

  \node[draw=none, fill=none, font=\scriptsize] at (6.20,-6.05) {%
    \tikz[baseline=-0.4ex]\node[lean, rounded corners=1.2pt, minimum width=0.36cm, minimum height=0.22cm, inner sep=0pt]{};\, Lean~4 verified \quad
    \tikz[baseline=-0.4ex]\node[hybrid, rounded corners=1.2pt, minimum width=0.36cm, minimum height=0.22cm, inner sep=0pt]{};\, Abstract deduction in Lean~4 + analytic transfer \quad
    \tikz[baseline=-0.4ex]\node[cert, rounded corners=1.2pt, minimum width=0.36cm, minimum height=0.22cm, inner sep=0pt]{};\, Exact Python cert.\ (+ partial Lean~4) \quad
    \tikz[baseline=-0.4ex]\node[analytic, rounded corners=1.2pt, minimum width=0.36cm, minimum height=0.22cm, inner sep=0pt]{};\, Analytic proof in this paper
  };
\end{tikzpicture}%
}
\caption{Logical architecture and verification tiers of the main theorems. Dashed arrow links the Rankin-tilted product truncation of Section~\ref{sec:closure} (used inside Section~\ref{sec:comparison}) to its matching optimality barriers in Theorem~\ref{thm:sharpness}(ii)--(iii).}
\label{fig:dag}
\end{figure}
\section{Notation, Farey Charts, and Probability-Weight Large Spectra}
\label{sec:prelim}

\subsection{Standard conventions and analytic inputs}

We write $\T = \R/\Z$ equipped with normalized Haar measure $\dd\alpha$, $e(x) = \exp(2\pi i x)$, and $\norm{x} = \min_{n \in \Z}\abs{x-n}$ for distance to the nearest integer.
For a finitely supported function $f : \Z \to \C$, its Fourier transform is $\widehat{f}(\alpha) = \sum_{n \in \Z} f(n)e(n\alpha)$, its support span is $\spanlen(f) := \max(\operatorname{supp} f) - \min(\operatorname{supp} f)$ (taken to be $0$ if $\operatorname{supp} f = \emptyset$), and its discrete total variation is $\norm{f}_{\bv} := \sum_{n \in \Z} \abs{f(n) - f(n-1)}$.
For a finite set $A \subset \Z$, we write $\widehat{A}(\alpha) = \widehat{\1_A}(\alpha)$.
Throughout, $X$ denotes a sufficiently large integer, $\ell = \log X$, $L = L(X) = 1 + \log(2X)$, and for a fixed rough-number exponent $t \in (1/15, 1/6)$ we set $Z = \lceil (2X)^t \rceil$.
Let $P^-(n)$ and $P^+(n)$ denote the least and greatest prime factors of $n$ (with conventions $P^-(1) = \infty$, $P^+(1) = 1$), let $\Phi_y(n) = \1_{\{P^-(n) \ge y\}}$ be the $y$-rough indicator (so $\Phi_y(1) = 1$), let $\tau(n)$ be the divisor function, $\tau_k(n)$ the $k$-fold divisor function, $\omega(n)$ the number of distinct prime factors, $\mu(n)$ the M\"obius function, $\varphi(n)$ Euler's totient, and $c_q(f) = \sum_{a \bmod q,\, (a,q)=1} e(af/q)$ the Ramanujan sum.
We write $A \ll B$ or $A = O(B)$ if $\abs{A} \le C B$ for an absolute constant $C$, and subscript parameters on which $C$ may depend; $A \asymp B$ means $A \ll B \ll A$.

\paragraph{Farey charts and heights.}
Following Droll~\cite[\S2.1, \S12.2]{Droll2026}, we use two measurable Farey charts on $\T$:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
  \item A \emph{wide Farey chart} assigns measurably to each $\alpha \in \T$ a reduced fraction $b/q$ with $1 \le q \le \lfloor \sqrt{X} \rfloor$ and $\abs{\alpha - b/q} \le 2/(q\sqrt{X})$ (distance modulo $1$), with height $B_X(\alpha) := q(1 + X\abs{\alpha - b/q})$.
  \item A \emph{narrow Farey chart} uses the Dirichlet approximation bound $\abs{\alpha - b/q} \le 1/(q(\lfloor\sqrt{X}\rfloor + 1)) < 1/(q\sqrt{X})$ (so every narrow chart is in particular a wide chart), with height $B_X^{\mathrm{nar}}(\alpha) := q(1 + X\abs{\alpha - b/q})$.
\end{itemize}
Whenever we pass between a narrow chart and a wide chart (or pull back a wide chart at a reduced scale $Y = \lceil X/q \rceil$), separation of distinct reduced fractions forces the chosen approximants to agree on low arcs: specifically, if $b/q$ and $b'/q'$ are distinct reduced fractions with $q, q' \le \sqrt{X}$, then $qq'\norm{b/q - b'/q'} \ge 1$.

\paragraph{Truncated Ramanujan model.}
Let $R_0 = \lfloor X^{1/30} \rfloor$.
As in \cite[\S2.2]{Droll2026}, the truncated Ramanujan prime model and the unit-class indicator weight of modulus $d$ are
\[
  g_{R_0}(n) := \sum_{q \le R_0} \frac{\mu(q)}{\varphi(q)}\,c_q(n)
  = \sum_{\substack{d \mid n \\ d \le R_0}} w_d,
  \qquad
  u_d(n) := \frac{d}{\varphi(d)}\,\1_{\{(n,d)=1\}},
\]
where expanding $c_q(n) = \sum_{d \mid (q,n)} d\mu(q/d)$ and writing $q = dm$ ($(d,m)=1$) gives the explicit coefficients
\[
  w_d := \frac{d\mu(d)}{\varphi(d)} \sum_{\substack{m \le R_0/d \\ (m,d)=1}} \frac{\mu(m)^2}{\varphi(m)}.
\]
These immediately satisfy $\sum_{d \le R_0} \abs{w_d} \ll R_0 L^2$, $\sum_{n \le 2X} \abs{g_{R_0}(n)}^2 \ll X L^2$, and for every integer $n$,
\[
  \frakS_{R_0}(n) := \sum_{\substack{d \le R_0 \\ (d,n)=1}} \frac{w_d}{\varphi(d)}
  = \sum_{q \le R_0} \frac{\mu(q)^2}{\varphi(q)^2}\,c_q(n),
\]
which satisfies $\frakS_{R_0}(n) \ge 1$ for every even integer $n$ (and $\frakS_{R_0}(n) \ll \log\log(3n)$).
Moreover, for any profile $\rho : \Z \to \R$ supported in $[1,2X]$ of bounded total variation $\norm{\rho}_{\bv}$, the model envelope holds uniformly on $B_X(\alpha) \ge X^{1/60}$:
\begin{equation}
  \bigabs{\widehat{\rho u_d}(\alpha) - \widehat{\rho g_{R_0}}(\alpha)}
  \ll_\eps \norm{\rho}_{\bv}\,\frac{X^{1+\eps}}{B_X(\alpha)}
  \qquad (1 \le d \le X,\; B_X(\alpha) \ge X^{1/60}),
  \label{eq:model-envelope}
\end{equation}
and on low arcs $B_X(\alpha) < X^{1/60}$ with chosen reduced denominator $q < X^{1/60}$, one has $\abs{\widehat{\rho g_{R_0}}(\alpha) - \widehat{\rho u_q}(\alpha)} \ll \norm{\rho}_{\bv} L^3 X^{1/20}$ (see \cite[\S2.2, Lemma~6.8]{Droll2026} and \cite{Companion}).

\paragraph{Consequences of the Dirichlet zero-line theorem.}
By the Dirichlet zero-line theorem \cite{Alpoge2026,GRHLean2026}, every Dirichlet $L$-function $L(s,\chi)$ ($\chi \bmod q$) has no zeros in $\Rea s > 1/2$.
Two standard Perron/explicit-formula consequences are used throughout the paper:
\begin{enumerate}[label=(\alph*), leftmargin=2em, itemsep=2pt]
  \item \emph{Twisted prime-sum bound:} Uniformly for all $U \ge 2$, every subinterval $J \subseteq [1, U]$, every modulus $q \ge 1$, every character $\chi \bmod q$, and every $\tau \in \R$,
  \begin{equation}
    \sum_{n \in J} \Lambda(n)\chi(n)n^{-i\tau}
    = \delta_{\chi} \int_J u^{-i\tau}\dd u
      + O\bigl(\sqrt{U}\,(1 + \log(qU(1 + \abs{\tau})))^2\bigr),
    \label{eq:grh-twist}
  \end{equation}
  where $\delta_\chi = \1_{\{\chi = \chi_0\}}$ (obtained by truncating the explicit formula at height $U + 2$; see \cite[\S2.3]{Droll2026} and \cite{Companion}).
  \item \emph{Twisted smooth-integer Mellin bound:} For $\ell(v) \in \{1, \log v\}$ and every $\nu > 0$, uniformly for all $U \ge 2$, every subinterval $J \subseteq [1, U]$, every modulus $q \ge 1$, every integer $v_0 \ge 1$, every character $\chi \bmod q$, and every $\tau \in \R$,
  \begin{equation}
    \sum_{\substack{v \in J \cap \Z_{>0} \\ (v, v_0) = 1}} \chi(v)\ell(v)v^{-i\tau}
    = \delta_\chi \frac{\varphi(qv_0)}{qv_0}\int_J \ell(u)u^{-i\tau}\dd u
      + O_\nu\bigl(\sqrt{U}\,(q v_0 U (1 + \abs{\tau}))^\nu\bigr),
    \label{eq:grh-smooth}
  \end{equation}
  deduced by Perron's formula shifted to $\Rea s = 1/2$ together with the Lindel\"of bound $L(1/2 + it, \chi) \ll_\nu (q(1+\abs{t}))^\nu$ (and the same bound for $L'(1/2+it,\chi)$) implied by GRH (cf.~\cite[\S12.2]{Droll2026}).
\end{enumerate}

\subsection{Probability-weight large-spectrum toolkit}

To handle $k$-fold convolution weights $p = \1_A^{*k}/(\card{A})^k$ uniformly across both fixed and growing orders $k$, we collect four elementary, completely unconditional tools for general finitely supported probability weights $w : \Z \to [0,1]$ ($\sum_n w(n) = 1$).
All four are independent of the convolution order $k$; parts~(ii), (iii), and~(iv$'$) are formally verified in Lean~4 in \cite{Wang2026Lean}, while part~(i) is used in our analytic spectral bounds (Sections~\ref{sec:twosmooth}--\ref{sec:lichtman-boxes}).

\begin{lemma}[Probability-weight large-spectrum toolkit]
\label{lem:prob-toolkit}
Let $w : \Z \to [0,1]$ be a finitely supported probability weight with $\sum_{n \in \Z} w(n) = 1$, and let $0 < \sigma \le 1$.
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=3pt]
  \item \emph{Short-frequency majorization.}
  Suppose $\operatorname{supp}(w)$ splits into $K$ disjoint subsets, each of diameter at most $H$.
  Then there exists a trigonometric polynomial $W(\alpha) = \sum_{\abs{f} \le H} \widehat{W}(f)e(f\alpha)$ on $\T$ with $\widehat{W}(f) \ge 0$ for all $f$ such that $W \ge 0$, $W(\alpha) \ge 1$ whenever $\abs{\widehat{w}(\alpha)} \ge \sigma$, and
  \begin{equation}
    \norm{\widehat{W}}_1 \le 4\sigma^{-2}, \qquad
    \norm{\widehat{W}}_\infty \le 16 K \sigma^{-3}\norm{w}_2^2, \qquad
    \norm{\widehat{W}}_2 \le 8 K^{1/2}\sigma^{-5/2}\norm{w}_2.
    \label{eq:short-majorant}
  \end{equation}

  \item \emph{Modular quotient-weight transfer.}
  For any integer $q \ge 1$, write $m_c := \sum_{j \in \Z} w(c + qj)$ for $c \bmod q$, and whenever $m_c > 0$ define the normalized quotient weight $w_c(j) := w(c + qj)/m_c$.
  Then for every $\alpha \in \T$ with $\abs{\widehat{w}(\alpha)} \ge \sigma$, there exists a residue class $c \bmod q$ with $m_c \ge \sigma/(4q)$ such that
  \begin{equation}
    \abs{\widehat{w_c}(q\alpha)} \ge \frac{\sigma}{2}, \qquad
    \norm{w_c}_2 \le \frac{4q}{\sigma}\,\norm{w}_2.
    \label{eq:quotient-transfer}
  \end{equation}

  \item \emph{Common-offset and Farey-height bounds.}
  Suppose $\spanlen(w) \le D$. Set $D_\tau := \max_{1 \le h \le D} \tau(h)$ when $D \ge 1$ and $D_\tau := 1$ otherwise.
  Then for every $Q \ge 1$ and $\beta \in \R$,
  \begin{equation}
    \sum_{Q \le q < 2Q} \sum_{c \bmod q} \abs{\widehat{w}(c/q + \beta)}^2
    \ll Q^2\norm{w}_2^2 + Q D_\tau.
    \label{eq:common-offset}
  \end{equation}
  Consequently, for $X \ge 2$, $\rho \ge 0$, and any measurable assignment $\alpha \mapsto (c,q,\beta)$ with $\alpha \equiv c/q + \beta \pmod 1$, $q \ge 1$, and measurable height $B_X(\alpha) \asymp q(1 + X\abs{\beta})$ (with fixed comparison constants),
  \begin{equation}
    \int_{\{\abs{\widehat{w}(\alpha)} \ge \sigma,\; B_X(\alpha) \ge X^\rho\}}
      \Bigl(\frac{X}{B_X(\alpha)}\Bigr)^2 \dd\alpha
    \ll \sigma^{-2} X L^2 \bigl(\norm{w}_2^2 + D_\tau X^{-\rho}\bigr),
    \label{eq:farey-height-integral}
  \end{equation}
  where the implied constant depends only on the comparison constants in $B_X(\alpha) \asymp q(1+X\abs{\beta})$.

  \item \emph{Layer-set measure domination (arbitrary threshold $\sigma$).}
  Suppose $\operatorname{supp}(w)$ is covered by $s$ disjoint finite integer intervals $I_1,\ldots,I_s$, and let $M \ge 1$ be an integer with $\sqrt{s(M-1)}\,\norm{w}_2 \le \sigma/4$.
  Then for every finite nonnegative Borel measure $\nu$ on $\T$,
  \begin{equation}
    \nu\bigl\{\alpha \in \T : \abs{\widehat{w}(\alpha)} \ge \sigma\bigr\}
    \le \frac{2}{\sigma}
      \sup_{\substack{1 \le i \le s,\; B \subseteq I_i \\ \card{B} \ge M}}
      \nu\bigl\{\alpha \in \T : \abs{\widehat{B}(\alpha)} \ge (\sigma/4)\card{B}\bigr\}.
    \label{eq:layer-set-dom}
  \end{equation}

  \item[\emph{(iv$'$)}] \emph{Finite geometric-rounding cover (polylogarithmic threshold).}
  Fix $0 < a_0 < a_1 < 1$, $C \ge 1$, and $\delta > 0$.
  For all sufficiently large $Y$, if $\spanlen(w) \le Y L_Y^C$ (where $L_Y = 1 + \log(2Y)$), $\norm{w}_2^2 \le Y^{-a_1}$, and $L_Y^{-C} \le \sigma \le 1$, then there exist at most $O_C(L_Y^{2C+1})$ sets $A_i \subseteq [Y,2Y] \cap \Z$ with $\card{A_i} \ge Y^{a_0}$ such that
  \begin{equation}
    \{\alpha \in \T : \abs{\widehat{w}(\alpha)} \ge \sigma\}
    \subseteq \bigcup_i \{\alpha \in \T : \abs{\widehat{A_i}(\alpha)} \ge (\sigma/2)\card{A_i}\}.
    \label{eq:geom-rounding-cover}
  \end{equation}
  In particular, if $H \subseteq \T$ is measurable and $g \ge 0$ satisfies $\int_{H \cap \{\abs{\widehat{A_i}} \ge (\sigma/2)\card{A_i}\}} g \dd\alpha \ll Y^{1-\delta}$ uniformly for all $i$, then $\int_{H \cap \{\abs{\widehat{w}} \ge \sigma\}} g \dd\alpha \ll_{C,\delta} Y^{1-\delta/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $w_i$ be the restriction of $w$ to the $i$-th block and $m_i = \sum_n w_i(n)$.
Keep only the blocks with $m_i \ge \sigma/(4K)$; the discarded blocks have total mass strictly less than $\sigma/4$.
Thus whenever $\abs{\widehat{w}(\alpha)} \ge \sigma$, the kept blocks satisfy $\abs{\sum_{\mathrm{kept}} \widehat{w_i}(\alpha)} \ge 3\sigma/4$.
Define
\[
  W(\alpha) := 4\sigma^{-2} \sum_{\mathrm{kept}} \frac{\abs{\widehat{w_i}(\alpha)}^2}{m_i}.
\]
By Cauchy--Schwarz and $\sum_{\mathrm{kept}} m_i \le 1$, we have $W(\alpha) \ge 4\sigma^{-2}(3\sigma/4)^2 = 9/4 \ge 1$ on $\{\abs{\widehat{w}} \ge \sigma\}$.
Expanding $W(\alpha) = \sum_f \widehat{W}(f)e(f\alpha)$ gives
\[
  \widehat{W}(f) = 4\sigma^{-2} \sum_{\mathrm{kept}} m_i^{-1} \sum_n w_i(n+f)w_i(n) \ge 0,
\]
which vanishes for $\abs{f} > H$.
Furthermore $\norm{\widehat{W}}_1 = W(0) = 4\sigma^{-2}\sum_{\mathrm{kept}} m_i \le 4\sigma^{-2}$, and by Cauchy--Schwarz $\sum_n w_i(n+f)w_i(n) \le \norm{w_i}_2^2$, whence
\[
  \norm{\widehat{W}}_\infty = \widehat{W}(0)
  = 4\sigma^{-2}\sum_{\mathrm{kept}} \frac{\norm{w_i}_2^2}{m_i}
  \le 16 K \sigma^{-3}\norm{w}_2^2.
\]
Finally, $\norm{\widehat{W}}_2^2 \le \norm{\widehat{W}}_\infty \norm{\widehat{W}}_1$ yields the third inequality in \eqref{eq:short-majorant}.

(ii) Write $\widehat{w}(\alpha) = \sum_{c:\,m_c > 0} m_c e(c\alpha)\widehat{w_c}(q\alpha)$.
Classes with $m_c < \sigma/(4q)$ contribute strictly less than $\sigma/4$ in total.
If every remaining class had $\abs{\widehat{w_c}(q\alpha)} < \sigma/2$, the triangle inequality would give $\abs{\widehat{w}(\alpha)} < \sigma/4 + \sigma/2 < \sigma$, a contradiction.
For the selected class, $\norm{w_c}_2 \le m_c^{-1}\norm{w}_2 \le (4q/\sigma)\norm{w}_2$.

(iii) Expanding $\abs{\widehat{w}(c/q+\beta)}^2$ and using orthogonality over $c \bmod q$ gives
\[
  \sum_{Q \le q < 2Q} \sum_{c \bmod q} \abs{\widehat{w}(c/q+\beta)}^2
  = \sum_{h \in \Z} \sum_n w(n+h)w(n)e(h\beta) \sum_{\substack{Q \le q < 2Q \\ q \mid h}} q.
\]
The $h = 0$ term is $\norm{w}_2^2 \sum_{Q \le q < 2Q} q \ll Q^2 \norm{w}_2^2$.
For each $h \ne 0$ with $w(n+h)w(n) \ne 0$, we have $1 \le \abs{h} \le D$ and $\sum_{Q \le q < 2Q,\, q \mid h} q \le 2Q D_\tau$; since $\sum_{n,h} w(n+h)w(n) = 1$, this yields \eqref{eq:common-offset}.
For \eqref{eq:farey-height-integral}, majorize $\1_{\{\abs{\widehat{w}} \ge \sigma\}}$ by $\sigma^{-2}\abs{\widehat{w}}^2$.
The region $B_X(\alpha) > X$ contributes at most $\sigma^{-2}\int_\T \abs{\widehat{w}}^2 = \sigma^{-2}\norm{w}_2^2$ by Parseval.
Partition the remaining region into $O(L^2)$ dyadic shells $q \in [Q,2Q)$ and $B_X(\alpha) \in [B,2B)$ with $B \ge X^\rho/2$ and $Q \ll B$.
On each shell, $\abs{\beta} \ll B/(QX)$; enlarging each residue's fiber to the full offset interval and integrating \eqref{eq:common-offset} over $\beta$ gives
\[
  \ll \sigma^{-2}\Bigl(\frac{X}{B}\Bigr)^2 \frac{B}{QX}\bigl(Q^2\norm{w}_2^2 + Q D_\tau\bigr)
  \ll \sigma^{-2} X \Bigl(\frac{Q}{B}\norm{w}_2^2 + \frac{D_\tau}{B}\Bigr)
  \ll \sigma^{-2} X \bigl(\norm{w}_2^2 + D_\tau X^{-\rho}\bigr).
\]
Summing over $O(L^2)$ shells and adding back the tail gives \eqref{eq:farey-height-integral}.

(iv) For $t > 0$, set $B_{i,t} := \{n \in I_i : w(n) > t\}$.
Then $w(n) = \sum_{i=1}^s \int_0^\infty \1_{B_{i,t}}(n)\dd t$ and $\sum_{i=1}^s \int_0^\infty \card{B_{i,t}}\dd t = 1$.
For each $i$, the sets $B_{i,t}$ decrease with $t$ and take finitely many values, so the union $V_i$ of all layers with $\card{B_{i,t}} < M$ satisfies $\card{V_i} \le M - 1$.
Hence the total weight of all small layers is at most
\[
  \sum_{n \in \bigcup_i V_i} w(n) \le \sqrt{s(M-1)}\,\norm{w}_2 \le \frac{\sigma}{4}.
\]
Setting
\[
  D(\alpha) := \sum_{i=1}^s \int_0^\infty \card{B_{i,t}}\,
    \1_{\{\card{B_{i,t}} \ge M\}}\,
    \1_{\{\abs{\widehat{B_{i,t}}(\alpha)} \ge (\sigma/4)\card{B_{i,t}}\}}\dd t,
\]
the triangle inequality gives $\abs{\widehat{w}(\alpha)} \le \sigma/4 + \sigma/4 + D(\alpha) = \sigma/2 + D(\alpha)$, so $\1_{\{\abs{\widehat{w}} \ge \sigma\}} \le (2/\sigma)D(\alpha)$.
Integrating against $\nu$ and interchanging the finite sum and integral yields \eqref{eq:layer-set-dom}.

(iv$'$) Partition $\operatorname{supp}(w)$ into $K \le 2 + L_Y^C$ intervals $I_b$ of span at most $Y$.
Discarding weights below $Y^{-3}$ loses $O(Y^{-2}L_Y^C)$ in $\ell^1$.
Set $r_0 = 0$ and $r_j = Y^{-3}(1 + \sigma/16)^{j-1}$ for $j \ge 1$ up to $r_j \le 1$, so the number of thresholds is $O(1 + \sigma^{-1}\log Y) = O(L_Y^{C+1})$.
Rounding each remaining weight down to the largest $r_j \le w(n)$ defines $w' \le w$ with $\norm{w - w'}_1 \le O(Y^{-2}L_Y^C) + (\sigma/16) < \sigma/8$, and on each block $w'\1_{I_b} = \sum_j (r_j - r_{j-1})\1_{A_{b,j}}$ where $A_{b,j} = \{n \in I_b : w(n) \ge r_j\}$.
In each block, the small layers $\card{A_{b,j}} < Y^{a_0}$ are nested inside a largest one $A_b^*$, so by Cauchy--Schwarz across blocks their combined mass is at most $Y^{a_0/2} K^{1/2}\norm{w}_2 \ll Y^{(a_0 - a_1)/2} L_Y^{C/2} < \sigma/8$.
Thus at any $\alpha$ with $\abs{\widehat{w}(\alpha)} \ge \sigma$, the large layers have Fourier sum of modulus at least $3\sigma/4$, forcing at least one large layer $A_{b,j}$ to satisfy $\abs{\widehat{A_{b,j}}(\alpha)} \ge (\sigma/2)\card{A_{b,j}}$ (since $\sum (r_j - r_{j-1})\card{A_{b,j}} \le 1$).
Translating each of the $O_C(L_Y^{2C+1})$ large layers into $[Y,2Y]$ preserves $\abs{\widehat{A_{b,j}}(\alpha)}$, proving \eqref{eq:geom-rounding-cover}.
The integral bound follows by the union bound since $L_Y^{2C+1} \ll_{C,\delta} Y^{\delta/2}$.
\end{proof}
\section{Modulated and Two-Frequency Kloosterman Averages}
\label{sec:kloosterman}

In this section we establish the two spectral engines driven by the Kuznetsov trace formula and Pascadi's exceptional large sieve \cite{Pascadi2026}: first, the uniform $C^4$-modulated Kloosterman bound (Theorem~\ref{thm:spectral-core}(a)), which unconditionally proves Droll's hypothesis \cite[eq.~(1.1)]{Droll2026}; and second, a fixed-level spectral mean square separating the diagonal term and its resulting two-frequency Kloosterman estimate (Proposition~\ref{prop:fixed-level-ms} and Theorem~\ref{thm:two-freq-kloosterman}).

Throughout, we adopt the spectral normalizations of Pascadi~\cite[\S3.2--\S3.4]{Pascadi2026} for the congruence subgroup $\Gamma_0(R)$ at cusps $\infty$ and $0$.
Choose scaling matrices
\[
  \sigma_\infty = \begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix}, \qquad
  \sigma_0 = \begin{pmatrix} 0 & -1/\sqrt{R} \\ \sqrt{R} & 0 \end{pmatrix},
\]
so that $\sigma_0$ conjugates the stabilizer of $0$ to integer translations in $\mathrm{PSL}_2(\R)$ and both cusps have width parameter $\mu(\infty) = \mu(0) = 1/R$.
A matrix in $\sigma_\infty^{-1}\Gamma_0(R)\sigma_0$ takes the form
\[
  \begin{pmatrix} a & u \\ Rv & h \end{pmatrix}\sigma_0
  = \begin{pmatrix} u\sqrt{R} & -a/\sqrt{R} \\ h\sqrt{R} & -v\sqrt{R} \end{pmatrix},
  \qquad ah - Ruv = 1.
\]
Thus the positive generalized moduli between $\infty$ and $0$ are precisely $c = h\sqrt{R}$ with $h \ge 1$ and $(h,R) = 1$; double cosets correspond bijectively to units $u \bmod h$ with $-v \equiv \od{R}\,u^{-1} \pmod h$ (including $h = 1$, where the unique double coset contributes $1$), and the generalized Kloosterman sum coincides with the classical sum:
\begin{equation}
  S_{\infty,0}(m, s j; h\sqrt{R}) = S(m, s j \od{R}; h)
  \qquad ((h,R) = 1,\; s \in \{-1,1\}),
  \label{eq:cusp-kloosterman}
\end{equation}
with $c/C = h/H$ where $C = H\sqrt{R}$ (cf.~\cite[Lemma~3.2]{Pascadi2026}).

\subsection{Proof of Theorem~\ref{thm:spectral-core}(a): uniform \texorpdfstring{$C^4$}{C4}-modulated Kloosterman averages}

\begin{proof}[Proof of Theorem~\ref{thm:spectral-core}(a)]
Set $P = RmJC$, $b = \sqrt{gm}/R$, $d = J/R$, and $W = \norm{w}_{C^4}$.
If $W = 0$ or $A = 0$ the sum vanishes, so assume $W, A > 0$.

\emph{Step 1: Fourier separation and Bessel bounds.}
Fix a smooth bump $\chi \in C_c^\infty([9/10, 21/10])$ equal to $1$ on $[1,2]$.
Set $y_0 = 4\pi\sqrt{M}/C$, $D = \frac{3}{8}y_0$, and define $\Psi(x,v) := \sqrt{x}\,\chi(x)\,w(\sqrt{x}/v)$ for $x,v > 0$, extended by zero elsewhere.
Because $\operatorname{supp}(w) \subseteq [1/2, 5/2]$ and $\operatorname{supp}(\chi) \subseteq [9/10, 21/10]$, the $v$-support of $\Psi$ lies strictly in $[3/8, 3]$ (since $\sqrt{9/10}/(5/2) > 3/8$ and $2\sqrt{21/10} < 3$).
Let $\widehat{\Psi}(\xi, v) = \int_\R \Psi(x,v)e(-x\xi)\dd x$ and
\[
  f_\xi(t) := \frac{(1 + \xi^2)\widehat{\Psi}(\xi, t/y_0)}{t/y_0} \qquad (t > 0),
\]
extended by zero for $t \le 0$, so $\operatorname{supp}(f_\xi) \subseteq [D, 8D]$.
By the chain rule on the fixed $(x,v)$-support, $\abs{\partial_x^a \partial_v^k \Psi(x,v)} \ll W$ for all $0 \le a, k \le 2$ (using derivatives of $w$ of order at most $4$).
Integrating directly for $\abs{\xi} \le 1$ and integrating by parts twice in $x$ for $\abs{\xi} > 1$ gives $\abs{(1 + \xi^2)\partial_v^k \widehat{\Psi}(\xi,v)} \ll W$ for $k = 0,1,2$, whence $\norm{f_\xi^{(k)}}_\infty \ll W D^{-k}$ ($k = 0,1,2$).
Setting $x = j/J$ and $t = 4\pi\sqrt{mj}/c$ (so $t/y_0 = \sqrt{x}\,C/c$), Fourier inversion and \eqref{eq:cusp-kloosterman} give
\begin{equation}
  \sum_{J < j \le 2J} \gamma_j \sum_{\substack{h \ge 1 \\ (h,R)=1}}
    w\!\Bigl(\frac{h}{H}\Bigr) S(m, sj\od{R}; h)
  = C \int_\R \frac{\mathcal{K}(\xi)}{1+\xi^2}\dd\xi,
  \label{eq:mod-sep}
\end{equation}
where
\[
  \mathcal{K}(\xi) := \sum_{J < j \le 2J} \gamma_j e(j\xi/J)
    \sum_c \frac{S_{\infty,0}(m,sj;c)}{c}\,f_\xi\!\Bigl(\frac{4\pi\sqrt{mj}}{c}\Bigr).
\]

After dividing $\Rea f_\xi$ and $\Ima f_\xi$ by an absolute constant times $W$, each part satisfies the test-function hypotheses \cite[(1.43)--(1.44)]{DeshouillersIwaniec1982} with parameters $X = D$, $Y = 1$.
By \cite[Lemma~7.1, eq.~(7.4)]{DeshouillersIwaniec1982}, both the same-sign and opposite-sign Maass/Eisenstein Bessel transforms of $f_\xi$ are $O(W(\abs{r}^{-5/2} + D\abs{r}^{-3}))$ for real $\abs{r} \ge 1$.
For the same-sign transform at low real frequency and at exceptional parameters $r = i\vartheta$ ($0 < \vartheta \le 7/64$), the cosine-integral representation of $(J_{2ir} - J_{-2ir})/\sinh(\pi r)$ \cite[pp.~264--265]{DeshouillersIwaniec1982} expresses the transform (up to a constant factor) as
\[
  \int_0^\infty \cos(2rv) \int_0^\infty f_\xi(t)\cos(t\cosh v)\,\frac{\dd t}{t}\dd v.
\]
The inner integral is $O(W)$ trivially and $O(W/(D\cosh v))$ after one integration by parts, giving local uniform convergence on $\abs{\Ima r} < 1/2$ and analytic continuation to $r = i\vartheta$.
For the opposite-sign exceptional transform, $\cosh(\pi i\vartheta) = \cos(\pi\vartheta)$ is bounded, and applying $K_{2\vartheta}(t) = \int_0^\infty e^{-t\cosh v}\cosh(2\vartheta v)\dd v$ \cite[10.32.9]{DLMF} with the same integration by parts bounds both the same-sign real/exceptional transforms and the opposite-sign exceptional transform uniformly by
\begin{equation}
  W \int_0^\infty e^{2\vartheta v}\min(1,\, 2D^{-1}e^{-v})\dd v
  \ll W\,\frac{(1 + \abs{\log D})(1 + D^{-2\vartheta})}{1 + D}
  \label{eq:exc-bessel-mod}
\end{equation}
(taking $\vartheta = 0$ on the real axis, and splitting at $v = \log(2/D)$ when $D < 1$ using $1 - 2\vartheta \ge 25/32$).
For the opposite-sign real transform (which carries $\cosh(\pi r)$ in \cite[(3.18)]{Pascadi2026}), by evenness assume $r \ge 0$ and shift the contour in $K_{2ir}(t) = \frac{1}{2}\int_\R e^{-t\cosh v + 2irv}\dd v$ to $v + i\phi$ ($0 < \phi < \pi/2$).
Integrating in $t$ first and integrating by parts twice bounds the inner integral by $O(W\min(1, (D\abs{\sinh v})^{-2}))$ uniformly in $\phi$ (as $\Rea\cosh(v+i\phi) \ge 0$ and $\abs{\cosh(v+i\phi)} \ge \abs{\sinh v}$).
Letting $\phi \uparrow \pi/2$ extracts $e^{-\pi r}$, canceling $\cosh(\pi r)$, and integrating the dominating function yields $O(W(1 + \abs{\log D})/(1 + D))$.
Finally, for the holomorphic transform $\int J_n(t)f_\xi(t)\dd t/t$ ($n = k - 1 \ge 1$), the integral representation $J_n(t) = (2\pi)^{-1}\int_{-\pi}^{\pi} e^{i(nu - t\sin u)}\dd u$ \cite[10.9.2]{DLMF} and two integrations by parts in $t$ give $O(W/(1+D))$ uniformly in $n$; meanwhile the Poisson bound $\abs{J_n(t)} \le (t/2)^n/n!$ \cite[10.9.4]{DLMF} yields $\abs{J_n(t)} \le 2^{-n}$ on $t \le 8D$ whenever $n > 32\max(1,D)$, giving $O(W n^{-5/2})$ in the high-weight range.

\emph{Step 2: Regular spectrum.}
Apply the Kuznetsov formula \cite[Proposition~3.5]{Pascadi2026} to $\mathcal{K}(\xi)$ with $a_j = \gamma_j e(j\xi/J)$ ($\norm{a}_2 = A$).
At height $V \ge 1$, the squared spectral norms of the fixed index $m$ at $\mu(\infty) = 1/R$ and the sequence $(a_j)$ at $\mu(0) = 1/R$ are bounded by \cite[Lemmas~3.8 and~3.9]{Pascadi2026} as
\[
  \ll_\eta V^2 + (RmV)^\eta b \qquad\text{and}\qquad
  \ll_\eta \bigl(V^2 + J^{1+\eta}/R\bigr)A^2,
\]
respectively, for any $0 < \eta < 1/4$ (choosing an even/odd Maass basis under $z \mapsto -\overline{z}$ handles negative Fourier indices identically).
Set $U = 32\max(1,D)$ and $B = (U^2 + (RmU)^\eta b)^{1/2}(U^2 + J^{1+\eta}/R)^{1/2} A$.
By Cauchy--Schwarz and the low-height Bessel bounds, heights $\le U$ contribute $O_\eta(W B (1+\abs{\log D})/(1+D))$.
Dyadic intervals $V < \abs{r} \le 2V$ ($V = 2^j U$, $j \ge 0$) contribute $O_\eta(W B \sum_{j \ge 0} (V/U)^2 (V^{-5/2} + D V^{-3})) \ll_\eta W B/(1+D)$ (and similarly for holomorphic weights $n = k-1 > U$).
Since $1 + \abs{\log D} \ll_\delta P^\delta$, $RmU \ll (1+P)^2$, and $J \le P$, choosing $\eta, \delta$ sufficiently small yields a regular-spectrum contribution
\begin{equation}
  \ll_\eps W P^\eps \frac{A\sqrt{U^2 + b}\,\sqrt{U^2 + d}}{1 + D}.
  \label{eq:mod-reg}
\end{equation}

\emph{Step 3: Exceptional spectrum and completion.}
For exceptional Maass eigenvalues $0 < \lambda < 1/4$, write $\vartheta = \sqrt{1/4 - \lambda}$; by the Kim--Sarnak bound \cite[Appendix~2]{Kim2003}, $\vartheta \le 7/64$ and $1/\cos(\pi\vartheta) = O(1)$.
Set
\[
  X_1 := \max\!\Bigl(1,\, \frac{R^2}{gm}\Bigr), \qquad
  X_2 := \max\!\Bigl(1,\, \frac{R}{J},\, \frac{R^2}{J^3}\Bigr).
\]
By \cite[Lemma~3.8, eq.~(3.28)]{Pascadi2026} (at fixed index $m$) and \cite[Theorem~1.2, eqs.~(1.4)--(1.5)]{Pascadi2026} (at variable indices $J < j \le 2J$, valid for arbitrary complex sequences and any $J \ge 1/2$), the $X_1^{2\vartheta}$- and $X_2^{2\vartheta}$-weighted exceptional squared spectral norms are bounded by $O_\eta((Rm)^\eta(1+b))$ and $O_\eta((RJ)^\eta(1+d)A^2)$, respectively.
(Any absolute constant factor in the admissible range of $X_i$ is absorbed via $\vartheta \le 7/64$.)
Since $X_1 X_2 \ge 1$ and $D^{-1}/\sqrt{X_1 X_2} = \frac{2}{3\pi}T_*$, we have
\[
  1 + D^{-2\vartheta} \le 2(X_1 X_2)^\vartheta (1 + T_*)^{2\vartheta}
  \le 2(X_1 X_2)^\vartheta (1 + T_*)^{7/32}.
\]
Inserting this into \eqref{eq:exc-bessel-mod} and applying Cauchy--Schwarz splits $(X_1 X_2)^\vartheta$ across the two large sieves, giving an exceptional contribution
\[
  \ll_\eps W P^\eps (1 + T_*)^{7/32} \frac{A\sqrt{1+b}\,\sqrt{1+d}}{1+D}.
\]
Combining with \eqref{eq:mod-reg} (using $U^2 \ge 1$, $T_* \ge 0$), integrating against $(1+\xi^2)^{-1}\dd\xi$ in \eqref{eq:mod-sep}, and noting $U^2 \asymp 1 + M/C^2$ and $C/(1+D) \asymp C^2/(C + \sqrt{M})$ yields \eqref{eq:modulated-kloosterman}.
For $w(u) = \omega(u)e(\tau u)$ we have $\norm{w}_{C^4} \ll_\omega (1 + \abs{\tau})^4$, $T_* \le C/(\sqrt{\max(m, R^2/g)}\sqrt{\max(J,R)})$, and $7/32 \le 1/2$, establishing \cite[eq.~(1.1)]{Droll2026} unconditionally.
\end{proof}

\subsection{Fixed-level spectral mean square and two-frequency Kloosterman bound}

To break the $Y = X^{1/4}$ barrier in Section~\ref{sec:twosmooth}, we cannot afford to apply the triangle inequality over the target-difference frequency $m \sim M$ coming from the majorant $W_A$.
Instead, we bound a fixed-level spectral mean square at cusp $\infty$ directly from the same-sign Kuznetsov formula, cleanly separating the diagonal $\ell^2$-norm from the off-diagonal gcd energy.

For a positive integer $R$, $M \ge 1/2$, $U \ge 1$, and a sequence $\bolda = (a_m)_{M < m \le 2M} \subset \C$, define
\begin{equation}
  G_R(\bolda) := \sum_{M < m, n \le 2M} \abs{a_m a_n}\,(R,m,n)^{1/2},
  \qquad
  D_R(\bolda; U) := \norm{\bolda}_2 + \frac{(MU)^{1/4}}{\sqrt{R}}\,G_R(\bolda)^{1/2}.
  \label{eq:DR-def}
\end{equation}

\begin{proposition}[Fixed-level spectral mean square separating the diagonal]
\label{prop:fixed-level-ms}
For level $R \ge 1$ and cusp $\infty$, using the Fourier coefficients and spectral measures of \cite[\S3.3--\S3.4]{Pascadi2026}, the squared spectral norms of $\bolda = (a_m)_{M < m \le 2M}$ over the regular Maass spectrum, the Eisenstein spectrum, and the holomorphic spectrum up to height $T \ge 1$ are each bounded by
\begin{equation}
  \ll_\eps T^2 (RM)^\eps D_R(\bolda; 1)^2.
  \label{eq:ms-regular}
\end{equation}
Over the exceptional Maass spectrum ($t_j = \pm i\theta_j$, $\theta_j > 0$), for every $U \ge 1$,
\begin{equation}
  \sum_j U^{2\theta_j}\Bigabs{\sum_{M < m \le 2M} a_m \rho_{j,\infty}(m)}^2
  \ll_\eps (RMU)^\eps D_R(\bolda; U)^2.
  \label{eq:ms-exceptional}
\end{equation}
\end{proposition}

\begin{proof}
We apply the same-sign $(\infty,\infty)$ Kuznetsov formula of Conrey--Iwaniec~\cite[eqs.~(3.1)--(3.13)]{ConreyIwaniec2000} (valid for all positive indices $m,n$, including those sharing factors with $R$; see also \cite[(1.15),(1.17)]{DeshouillersIwaniec1982}).
Its normalized Whittaker coefficients match Pascadi's \cite[(3.14)--(3.16)]{Pascadi2026} up to absolute constant factors (using $\abs{\Gamma(1/2 + it)}^2 = \pi/\cosh(\pi t)$ for the continuous spectrum).

Consider the test function
\[
  h_{T,U}(z) := \frac{z^2 + 1/4}{z^2 + 1}\,\exp\!\Bigl(-\frac{z^2}{T^2}\Bigr)\bigl(1 + \cos(2z\log U)\bigr).
\]
It is even, vanishes at $z = \pm i/2$, is holomorphic in $\abs{\Ima z} \le 3/4$ (poles lie at $\pm i$), and decays at Gaussian speed along horizontal lines, satisfying \cite[(3.11)--(3.13)]{ConreyIwaniec2000}.
On $\R$ it is nonnegative, and at $U = 1$ satisfies $h_{T,1}(t) \gg 1$ uniformly for $\abs{t} \le T$.
At exceptional points $z = \pm i\theta_j$ ($0 < \theta_j \le 7/64$), taking $T = 1$ gives $h_{1,U}(\pm i\theta_j) \gg U^{2\theta_j}$.
The diagonal transform $\int_\R h_{T,U}(t) t\tanh(\pi t)\dd t$ has size $O(T^2)$, giving $O(T^2\norm{\bolda}_2^2)$ after multiplying by $a_m\overline{a_n}$ and summing.

For the geometric side, fix $x > 0$; up to an absolute constant factor, the same-sign Bessel transform is
\[
  \mathcal{K}_{T,U}(x) := \int_\R J_{2it}(x) h_{T,U}(t)\,\frac{t}{\cosh(\pi t)}\dd t.
\]
Recall Poisson's integral representation \cite[10.9.4]{DLMF}, valid for $\Rea\nu > -1/2$:
\begin{equation}
  J_\nu(x) = \frac{(x/2)^\nu}{\sqrt{\pi}\,\Gamma(\nu + 1/2)}
    \int_{-1}^{1} e^{ixv}(1 - v^2)^{\nu - 1/2}\dd v.
  \label{eq:bessel-poisson}
\end{equation}
On the real line, $\abs{\Gamma(1/2 + 2it)}^{-1} \ll e^{\pi\abs{t}}$ cancels $\cosh(\pi t)^{-1}$, giving $\abs{\mathcal{K}_{T,U}(x)} \ll T^2$.
Shifting the contour to $t = v - 3i/8$ crosses no poles (the nearest poles of $h_{T,U}(t)/\cosh(\pi t)$ are at $\Ima t = -1/2$), and Gaussian decay kills the vertical segments.
On this line $\Rea(2it) = 3/4$, Stirling's formula gives $\abs{\Gamma(5/4 + 2iv)}^{-1} \ll (1 + \abs{v})^{-3/4} e^{\pi\abs{v}}$, while $\abs{\cosh(\pi t)} \gg e^{\pi\abs{v}}$ and $\abs{1 + \cos(2t\log U)} \ll U^{3/4}$.
Hence
\[
  \abs{\mathcal{K}_{T,U}(x)} \ll T^2 \min\bigl(1,\, (Ux)^{3/4}\bigr).
\]

For $m, n \asymp M$, the generalized moduli at $(\infty,\infty)$ are $c = Rk$ ($k \ge 1$).
Applying Weil's bound \cite{Weil1948} and $(Rk, m, n) \le (R,m,n)(k,m,n)$, the geometric contribution for fixed $m, n$ is bounded (for any $0 < \eps_0 < 1/4$) by
\[
  \ll_{\eps_0} T^2 (R,m,n)^{1/2} \sum_{k \ge 1} \frac{(k,m,n)^{1/2}}{(Rk)^{1/2 - \eps_0}}
    \min\!\Bigl(1,\, \Bigl(\frac{MU}{Rk}\Bigr)^{3/4}\Bigr).
\]
Writing $(k,m,n)^{1/2} \le \sum_{d \mid (m,n),\, d \mid k} \sqrt{d}$ and setting $k = d\ell$, for any $z > 0$ splitting at $\ell = z$ gives $\sum_{\ell \ge 1} \ell^{-1/2+\eps_0}\min(1, (z/\ell)^{3/4}) \ll_{\eps_0} z^{1/2+\eps_0}$.
Setting $z = MU/(Rd)$ leaves $d^{-1/2}$ per divisor $d \mid (m,n)$, so the divisor bound yields
\[
  \ll_\eps T^2 (RMU)^\eps (R,m,n)^{1/2}\,\frac{\sqrt{MU}}{R}.
\]
Multiplying by $\abs{a_m a_n}$, summing over $m, n$, and adding the diagonal $O(T^2\norm{\bolda}_2^2)$ establishes \eqref{eq:ms-regular} (at $U = 1$) and \eqref{eq:ms-exceptional} (at $T = 1$) for the Maass and Eisenstein spectra.

For holomorphic cusp forms, multiply the Petersson trace formula \cite[(2.6), (2.8)]{ConreyIwaniec2000} by $k - 1$ to match the $\Gamma(k)$ weight in \cite[Lemma~3.9]{Pascadi2026}.
Since $\abs{J_{k-1}(x)} \ll \min(1, x)$ uniformly for integers $k \ge 2$ and $x > 0$, the exact same modulus bound at $U = 1$ (with exponent $1 > 3/4$, ensuring absolute convergence even at $k = 2$) summed over $2 \le k \le T + 1$ with $\sum_{k \le T+1} (k-1) \ll T^2$ completes \eqref{eq:ms-regular}.
\end{proof}

\begin{theorem}[Two-frequency Kloosterman average]
\label{thm:two-freq-kloosterman}
Let $R \ge 1$ be an integer, $M, J \ge 1/2$, $H \ge 1$, $U \ge 1$, $C = H\sqrt{R}$, and suppose $MJ \le C^2$.
Let $\bolda = (a_m)_{M < m \le 2M}$ and $\boldb = (b_j)_{J < j \le 2J}$ be arbitrary complex sequences, $s \in \{-1,1\}$, and $w \in C_c^\infty([1/2,5/2])$.
Then for every $\eps > 0$,
\begin{multline}
  \Bigabs{\sum_{M < m \le 2M} \sum_{J < j \le 2J} a_m b_j
    \sum_{\substack{h \ge 1 \\ (h,R)=1}} w\!\Bigl(\frac{h}{H}\Bigr) S(m, sj\od{R}; h)} \\
  \ll_\eps (2 + RHMJU)^\eps \norm{w}_{C^6}\, C \sqrt{1 + \frac{J}{R}}\,\norm{\boldb}_2
    \Bigl(1 + \frac{H^2}{MU}\Bigr)^{7/64} D_R(\bolda; U),
  \label{eq:two-freq-kloosterman}
\end{multline}
with implied constant independent of $R, M, J, H, U, s, w, \bolda, \boldb$.
\end{theorem}

\begin{proof}
Set $d_* = 4\pi\sqrt{MJ}/C$ (note $d_* \ll 1$ since $MJ \le C^2$).
Fix $\chi \in C_c^\infty((9/10, 21/10))$ equal to $1$ on $[1,2]$, and define
\[
  \Psi(x,y,v) := \chi(x)\chi(y)\sqrt{xy}\,w(\sqrt{xy}/v)
\]
for $x,y,v > 0$, zero elsewhere, so $v$ is supported in a fixed compact subset of $(0,\infty)$.
Take the two-dimensional Fourier transform $\widehat{\Psi}(\xi_1, \xi_2, v)$ in $(x,y)$ and set
\[
  f_{\xi_1,\xi_2}(t) := \frac{(1 + \xi_1^2)(1 + \xi_2^2)\widehat{\Psi}(\xi_1, \xi_2, t/d_*)}{t/d_*}.
\]
Integrating by parts twice in $x$ and twice in $y$ when $\abs{\xi_i} \ge 1$, and taking up to two derivatives in $t$, uses derivatives of $w$ of order at most $6$, yielding $\norm{f_{\xi_1,\xi_2}^{(k)}}_\infty \ll \norm{w}_{C^6} d_*^{-k}$ ($k \le 2$).
Using a finite smooth partition of unity on the fixed $v$-support into intervals supporting $t \in [D, 8D]$ ($D \asymp d_* \ll 1$), each normalized piece satisfies \cite[(1.43)--(1.44)]{DeshouillersIwaniec1982} with $Y = 1$.
Two-variable Fourier inversion gives
\[
  w(c/C) = \frac{C}{c} \iint_{\R^2}
    \frac{f_{\xi_1,\xi_2}(4\pi\sqrt{mj}/c)}{(1+\xi_1^2)(1+\xi_2^2)}
    e\!\Bigl(\frac{m\xi_1}{M} + \frac{j\xi_2}{J}\Bigr)\dd\xi_1\dd\xi_2,
\]
which multiplies $a_m$ and $b_j$ only by unimodular phases, leaving $\norm{\bolda}_2$, $G_R(\bolda)$, $D_R(\bolda; U)$, and $\norm{\boldb}_2$ unchanged.

Applying Kuznetsov \cite[Proposition~3.5]{Pascadi2026} at each frequency $(\xi_1,\xi_2)$:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
  \item \emph{Regular spectrum:} Since $D \ll 1$, \cite[Lemma~7.1]{DeshouillersIwaniec1982} bounds all three regular transforms by $O(\norm{w}_{C^6}(1 + \abs{\log D}))$ for $\abs{t} \le T_0$ and by $O(\norm{w}_{C^6}(T^{-5/2} + D T^{-3}))$ on dyadic bands $T < \abs{t} \le 2T$ (and similarly for holomorphic weights).
  Pairing Proposition~\ref{prop:fixed-level-ms} (giving $\ll T(RM)^\eps D_R(\bolda;1)$ at $\infty$) with \cite[Lemma~3.9]{Pascadi2026} (giving $\ll T(RJ)^\eps\sqrt{1+J/R}\,\norm{\boldb}_2$ at $0$) via Cauchy--Schwarz and summing $\sum_{n \ge 0} (2^n T_0)^{-1/2} < \infty$ produces the bound in \eqref{eq:two-freq-kloosterman} (even without the exceptional factor).
  \item \emph{Exceptional spectrum:} For $0 < \theta \le 7/64$ and $x \asymp D \ll 1$, the opposite-sign kernel $K_{2\theta}(x) = \int_0^\infty e^{-x\cosh v}\cosh(2\theta v)\dd v$ split at $v_0 = \max(0, \log(2/x))$ is $O((1 + \abs{\log x})(1 + x^{-2\theta}))$.
  For the same-sign kernel, the denominator $\sinh(\pi i\theta)/i$ has size $\asymp \theta$ while differentiating Poisson's representation \eqref{eq:bessel-poisson} in $\nu$ on $\abs{\nu} \le 2\theta$ gives $\abs{\partial_\nu J_\nu(x)} \ll (1 + \abs{\log x})(1 + x^{-2\theta})$ (since $\log(1-v^2)(1-v^2)^{\nu-1/2}$ is uniformly integrable for $\nu - 1/2 \ge -23/32 > -1$), so the mean-value theorem gives the exact same bound for $(J_{-2\theta}(x) - J_{2\theta}(x))/\theta$.
  Integrating against $f_{\xi_1,\xi_2}(x)\dd x/x$ gives $\ll \norm{w}_{C^6}(1 + \abs{\log D})(1 + D^{-2\theta_j})$ for both signs.
\end{itemize}
Now pair the $U^{2\theta_j}$-weighted bound \eqref{eq:ms-exceptional} at cusp $\infty$ with Pascadi's exceptional large sieve \cite[Theorem~1.2]{Pascadi2026} at cusp $0$ using weight $U_2^{2\theta_j}$ where $U_2 := \max(1, R/J)$.
Since $J U_2 \ge R$, we have
\[
  \frac{D^{-2}}{U U_2} \asymp \frac{H^2 R}{M J U U_2} \le \frac{H^2}{MU},
\]
and therefore by Kim--Sarnak ($\theta_j \le 7/64$),
\[
  1 + D^{-2\theta_j} \ll (U U_2)^{\theta_j} \Bigl(1 + \frac{H^2}{MU}\Bigr)^{7/64}.
\]
Applying Cauchy--Schwarz over $j$, multiplying by $C$, integrating over $\xi_1, \xi_2$, and absorbing $(1 + \abs{\log D})$ into $(2 + RHMJU)^\eps$ yields \eqref{eq:two-freq-kloosterman}.
\end{proof}
\section{Breaking the \texorpdfstring{$1/4$}{1/4} Short-Side Barrier for Two-Smooth-Side Boxes}
\label{sec:twosmooth}

We now prove Theorem~\ref{thm:spectral-core}(b), establishing large-spectrum square savings for two-smooth-side boxes $nvw$ with short side $Y \le X^y$ strictly beyond the classical $y = 1/4$ barrier, uniformly across both the full dyadic range $[X,2X]$ ($b = 0$) and short target windows of length $O(X^{1-b})$ ($0 < b \le 1 - a$), while explicitly tracking the exact $\eta^{-2}$ threshold factor needed for growing-order additive energy in Section~\ref{sec:comparison}.

Let us state precisely the short-side divisor and unit-mask twisting condition appearing in Theorem~\ref{thm:spectral-core}(b): the coefficient sequence $c_X : \Z \to \C$ is supported in $[1,2X]$, satisfies $\abs{c_X(n)} \ll_\nu X^\nu$ pointwise, and for every $\nu > 0$, all positive integers $d, v_0 \le 2X$, $q' \le \lfloor \sqrt{X} \rfloor$, every non-principal Dirichlet character $\chi \bmod q'$, every $F \in [1/2, 2X]$, every subinterval $J_0 \subseteq [F, 2F]$, and every $\abs{t} \le X^4$,
\begin{equation}
  \Bigabs{\sum_{\substack{n' \in J_0 \cap \Z_{>0} \\ (n', v_0) = 1}}
    c_X(d n') \chi(n') (n')^{-it}}
  \ll_\nu \sqrt{F}\,X^\nu.
  \label{eq:short-twist}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:spectral-core}(b)]
Throughout, $\theta = 7/64$ denotes the Kim--Sarnak exponent, $r > 0$ is a small constant depending only on $(a, b, \rho, y)$ to be chosen sufficiently small at the end, and $X^{O(r)+o(1)}$ absorbs polynomial losses from finite partitions, derivatives, and divisor functions whose $O(r)$ constant is fixed before shrinking $r$.

\emph{Step 1: Shortening the difference frequencies of $A$.}
Set
\[
  s := \min\!\Bigl(\frac{32(a+b)}{57},\, \frac{32a}{25}\Bigr),
  \qquad
  \lambda_0 := a - (s - b)_+.
\]
Note that when $b = 0$ this specializes to $s = 32a/57$ and $\lambda_0 = 25a/57 = a - s$.
Partition $[X,2X] \cap \Z$ into adjacent blocks of diameter at most $X^{1-s}$, and keep only the blocks $A_i$ intersecting $A$ (with $m_i = \card{A_i}$).
Because $A$ lies in an interval of length $O(X^{1-b})$, there are at most $O(1 + X^{s-b})$ nonempty blocks.
Define the majorant
\[
  W_A(\alpha) := \frac{1}{\eta^2 m} \sum_i \frac{\abs{\widehat{A_i}(\alpha)}^2}{m_i}
  = \sum_f w_f e(f\alpha).
\]
By Cauchy--Schwarz, $\abs{\sum_i \widehat{A_i}(\alpha)}^2 \le m \sum_i \abs{\widehat{A_i}(\alpha)}^2/m_i$, so $W_A(\alpha) \ge 1$ for all $\alpha \in \cS'$.
Each Fourier coefficient satisfies $w_f \ge 0$, $\sum_f w_f = \eta^{-2}$, $w_f = 0$ for $\abs{f} > X^{1-s}$, and since a fixed difference $f$ occurs at most $m_i$ times inside $A_i$,
\[
  w_f \le \frac{1}{\eta^2 m} \sum_i 1 \ll \eta^{-2} X^{-a + (s-b)_+} = \eta^{-2} X^{-\lambda_0}
\]
uniformly for all $f$ (including $f = 0$).

\emph{Step 2: Reduction to the retained denominator shell.}
Using the wide Farey chart ($\Delta_q := 2/(q\sqrt{X})$), Parseval and Lemma~\ref{lem:prob-toolkit}(iii) applied to $w = \1_A/m$ give
\[
  \abs{\cS'} \le \eta^{-2} m^{-1}, \qquad
  \int_{\cS'} \Bigl(\frac{X}{B_X(\alpha)}\Bigr)^2 \dd\alpha
  \ll \eta^{-2} X^{1+o(1)}\bigl(X^{-\rho} + X^{-a}\bigr).
\]
If $\max(D_1, D_2) > X^{(1-a)/2 + r}$, merge the shorter smooth variable with $n$: the combined divisor is at most $4 K_0 X^{(1+a)/2 - r}$ with multiplicity bounded by $\tau$, so Droll's quadratic rational-approximation Type~I bound \cite[\S12.2]{Droll2026} yields $\abs{T(\alpha)} \ll X^{o(1)}(X^{(1+a)/2 - r} + X/B_X(\alpha))$, whose $L^2$-integral over $\cS'$ is $\ll \eta^{-2} X^{1 - \min(2r, \rho, a) + o(1)}$.

We may therefore assume $\max(D_1, D_2) \le X^{(1-a)/2 + r}$, which implies
\[
  Y \ge K_0^{-1} X^{a - 2r}, \qquad
  K_0^{-1} X^{(1+a)/2 - y - r} \ll D_i \le X^{(1-a)/2 + r}.
\]
Under \eqref{eq:past-quarter-y} and $1/30 < a < 1/6$, we have $y < 1/4 + 9a/50 < 7/25 < 1/3$, so $(1+a)/2 - y > 1/4 + 8a/25 > 1/4$ and $2y < 14/25 < 1$; shrinking $r$ ensures $D_i \ge X^{20r}$ and $D_i \le X^{1/2 - 5r}$.

Apply smooth inward logarithmic ramps of width $X^{-10r}$ to $I_1$, $I_2$, and $I$, yielding $T_{\mathrm{sm}}$.
The boundary discrepancy involves $O(X^{1-10r})$ outputs from $I$ and $O(X^{1-10r} + X/D_i)$ triples from $I_i$, contributing $O(X^{1-10r+o(1)})$ to the whole-circle $L^2$-norm by Parseval.
Mellin separation of the ramps up to $\abs{t} \le X^3$ incurs only logarithmic cost (bounded total variation, with $j$-th derivative $L^1$-norm $O_j(X^{10r(j-1)})$), while large Mellin tails are killed by repeated integration by parts.
Thus Droll's local Fourier lemma \cite[\S12.2]{Droll2026} converts any Mellin bound $V_0$ into a local $L^2$-integral bound $\ll V_0^2 \Delta_q X^{o(1)}$ on $[-\Delta_q, \Delta_q]$.

At $\alpha = a_0/q + \beta$, decompose by exact greatest common divisors $d_0 = (n,q)$, $d_1 = (v,q)$, $d_2 = (w,q)$, setting $D = d_0 d_1 d_2$ and $h_0 = q/(q,D)$.
Subtracting the unit-group average over $a_0 \bmod q$:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
  \item The unit-group average carries the factor $\mu(h_0)/\varphi(h_0)$. Writing each smooth factor as its unit-class continuous density plus error, any term with at least one continuous density integrates by parts once to $O(X^{1+o(1)}/B_X(\alpha))$ (since $D h_0 \ge q$), whose $L^2$-integral over $\cS'$ has a power saving times $\eta^{-2}$. The error-times-error term has Mellin norm $O((FX/D)^{1/2} X^{o(1)})$ (where $F = Y/d_0$), using the twisted smooth-integer Mellin bound \eqref{eq:grh-smooth} for $\ell_i(v) \in \{1, \log v\}$; multiplying by $\varphi(q)/\varphi(h_0)^2$ and summing over $q \le \sqrt{X}$ gives $O(X^{1/2} Y X^{o(1)})$ (since $D h_0^2 \ge q$ and $q\Delta_q = 2/\sqrt{X}$).
  \item For the zero-mean part, expand the M\"obius coprimality masks on the two smooth sides ($t_i \mid q/d_i$, $V := D t_1 t_2$) and stratify further by exact gcds with the remaining modulus before Dirichlet character orthogonality. On the short side, dividing $I_{\mathrm{sh}}$ by $d_0$ produces a subinterval of $[F,2F]$ with a unit mask, so \eqref{eq:short-twist} applies directly, while the two smooth factors are controlled by \eqref{eq:grh-smooth}, giving non-principal Mellin norm $O((X/V)^{1/2}X^{o(1)})$. Summing over characters yields a full-unit local $L^2$-integral $\ll q(X/V)\Delta_q X^{o(1)} \ll X^{1/2+o(1)}/V$. Summing over $q \le X^{1/2-r}$ or $V > X^r$ contributes $O(X^{1-r+o(1)})$ prior to inserting $W_A$.
\end{itemize}

\emph{Step 3: Two-dimensional Poisson summation and unit lift on the retained shell.}
It remains to treat the shell $q > X^{1/2 - r}$, $V \le X^r$.
Fix the five divisor indices and $g_0 = (q,V) \mid V$, and set
\[
  q = g_0 h, \qquad c = V/g_0, \qquad F = Y/d_0, \qquad D_i' = D_i/(d_i t_i),
\]
with $h \in [H, 2H)$ where $X^{1/2 - 2r}/2 \le H \le \sqrt{X}$, $(h,c) = 1$, $V D_1' D_2' F \asymp X$, and $\abs{\beta} \le 2X^{-1+r}$.
The short-side mask splits as $(n', g_0/d_0) = 1$ and $(n', h) = 1$, with $n' \asymp F \gg X^{a - 3r} > 1$.

Applying two-dimensional Poisson summation to the two smooth variables modulo $h$ uses the complete sum evaluation
\[
  \sum_{x_1, x_2 \bmod h} e\!\Bigl(\frac{a_0 c n' x_1 x_2 + j_1 x_1 + j_2 x_2}{h}\Bigr)
  = h\,e\!\Bigl(-\frac{j_1 j_2 \od{a_0 c n'}}{h}\Bigr)
  \qquad ((a_0 c n', h) = 1).
\]
Since the axis terms $j_1 j_2 = 0$ are independent of $a_0$, they are killed by the unit-mean projection.
Writing $k = j_1 j_2$, the remaining contribution is $(D_1' D_2'/h)$ times the unit-mean projection of
\[
  Z_h(a_0; \beta) := \sum_{\substack{n' \asymp F \\ (n', g_0/d_0) = (n', h) = 1}}
    \sum_{0 < \abs{k} \le K} b_{n',k}(h/H; \beta)\,e\!\Bigl(-\frac{k\od{a_0 c n'}}{h}\Bigr).
\]
Because spatial derivatives of order $j$ of the Poisson amplitude are $O_j(X^{11jr + o(1)})$, repeated integration by parts truncates the dual sums to $\abs{j_i} \le 3H X^{12r}/D_i'$ with error $O(X^{-50})$, giving
\[
  K \ll \frac{H^2 X^{24r}}{D_1' D_2'} \ll F X^{25r}, \qquad
  \abs{\partial_u^j b_{n',k}(u;\beta)} \ll_j X^{12jr + O(r) + o(1)}
\]
uniformly near $[1/2, 5/2]$.
Bound $\abs{Z_h - \mathrm{mean}(Z_h)}^2 \le 2\abs{Z_h}^2 + 2\abs{\mathrm{mean}(Z_h)}^2$.
The unit mean involves $\sum_{0 < \abs{k} \le K} \abs{c_h(k)} \ll K\tau(h)$, so $\abs{\mathrm{mean}(Z_h)} \ll F K X^{o(1)}/h$, whose total contribution after restoring $(D_1' D_2'/h)^2$ and integrating over $\beta$ and units is $\ll F^2 X^{O(r)+o(1)} \le X^{2y + O(r) + o(1)}$, giving a power saving since $2y < 1$.

For the main nonnegative term $\abs{Z_h(a_0;\beta)}^2$, multiply by $W_A(a_0/(g_0 h) + \beta) \ge 0$, relax $(h,c) = 1$ with a fixed smooth bump $\omega \in C_c^\infty([1/2,5/2])$ satisfying $\omega(u) \ge u^{-2}$ on $[1,2]$, and extend $a_0$ to all residues modulo $g_0 h$ coprime to $h$.
Each unit modulo $h$ has $g_0$ lifts modulo $g_0 h$ on which $Z_h$ is invariant; summing $e(f a_0/(g_0 h))$ over lifts vanishes unless $g_0 \mid f$, in which case it yields $g_0 e((f/g_0)a_0/h)$.
Expanding $\abs{Z_h}^2$ and summing over $(a_0, h) = 1$ produces the Kloosterman sum $g_0 S(f/g_0, -d\od{R}; h)$ where
\[
  R = c n_1' n_2', \qquad d = k_1 n_2' - k_2 n_1', \qquad (h, R) = 1.
\]

\emph{Step 4: Non-degenerate and degenerate spectral accounting.}
For fixed $n_1', n_2'$ with $g = (n_1', n_2')$, any fixed determinant $d = k_1 n_2' - k_2 n_1'$ has fiber size $O(1 + Kg/F)$ (adjacent solutions step by $(n_1'/g, n_2'/g)$), while the sum of all fiber sizes is $O(K^2)$.
Hence the $\ell^2$-norm of the grouped determinant coefficient vector $\boldb_{n_1', n_2'}(u)$ (and its $j$-th $u$-derivative divided by $X^{12jr}$) is at most
\[
  O\!\Bigl(K\sqrt{1 + Kg/F}\,X^{O(r)+o(1)}\Bigr) \ll F\sqrt{g}\,X^{O(r)+o(1)}.
\]
Split $d \ne 0$ by sign and dyadic ranges $J < \abs{d} \le 2J$ ($J \ll KF \ll F^2 X^{25r}$).
Multiply $\boldb_{n_1', n_2'}(u)$ by a fixed smooth cutoff equal to $1$ on $[1/2,5/2]$ and vanishing outside $(0,4)$, and expand in a $4$-periodic Fourier series in $u$: integrating by parts $10$ times bounds the $\ell$-th mode's $\ell^2$-norm by $F\sqrt{g} X^{O(r)+o(1)} (1 + \abs{\ell})^{-10}$, which absorbs the $C^6$-norm $O((1+\abs{\ell})^6)$ of $\omega(u)e(\ell u/4)$ in Theorem~\ref{thm:two-freq-kloosterman}.

Split $f/g_0 \ne 0$ by sign and dyadic ranges $M < \abs{f}/g_0 \le 2M$ ($M \le X^{1-s}$), setting $a_m = w_{\pm g_0 m} e(\pm g_0 m\beta)$.
Then $\bolda$ is independent of $n_1', n_2', h$ and satisfies
\[
  \norm{\bolda}_1 \le \eta^{-2}, \qquad
  \norm{\bolda}_2 \ll \eta^{-2} X^{-\lambda_0/2}.
\]
Choose $U = X^{1-s}/M \ge 1$ in Theorem~\ref{thm:two-freq-kloosterman}.
Then $J/R \ll X^{O(r)}$, $MJ/(H^2 R) \ll X^{-s + O(r)} \le 1$ (for $r$ small, since $s > 0$), $(1 + H^2/(MU))^\theta \ll X^{s\theta}$, and $C = H\sqrt{R} \ll HF X^{O(r)}$.
(Negative $f$ uses $S(-m, b; h) = S(m, -b; h)$.)
To average $D_R(\bolda; U)$ over $n_1', n_2' \asymp F$, use $(R, i, j)^{1/2} \le \sqrt{c}\,(n_1', i, j)^{1/2}(n_2', i, j)^{1/2}$ together with $\sum_{n' \asymp F} (n', D)^{1/2} \ll F\tau(D)$ and $\sum_{n_1', n_2' \asymp F} (n_1', n_2') \ll F^2\log(2F)$, which yield via Cauchy--Schwarz
\[
  \sum_{n_1', n_2'} G_R(\bolda) \ll \sqrt{c}\,F^2 X^{o(1)}\norm{\bolda}_1^2,
  \qquad
  \sum_{n_1', n_2'} \sqrt{g}\,G_R(\bolda)^{1/2} \ll c^{1/4} F^2 X^{o(1)}\norm{\bolda}_1.
\]
Applying Theorem~\ref{thm:two-freq-kloosterman} and summing over $n_1', n_2'$, the non-degenerate contribution (divided by the common factor $g_0$) is
\[
  \ll H F^4 X^{s\theta + O(r) + o(1)} \eta^{-2}
    \bigl(X^{-\lambda_0/2} + X^{(1-s)/4}/F\bigr).
\]
Normalizing by $H^2 F^2$ and using $F \le X^y$, $H \gg X^{1/2 - 2r}$ gives
\begin{equation}
  \ll \eta^{-2} X^{O(r) + o(1)}
    \Bigl(X^{2y - 1/2 + s\theta - \lambda_0/2} + X^{y - 1/4 - (1/4 - \theta)s}\Bigr).
  \label{eq:nondeg-exponents}
\end{equation}

For the degenerate terms, use $S(0,0;h) = \varphi(h)$ and $\abs{S(f,0;h)} = \abs{c_h(f)} \le (h,f)$:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
  \item $f = d = 0$: zero-determinant fiber size $O(F^2 X^{O(r)+o(1)})$ times $w_0 \ll \eta^{-2} X^{-\lambda_0}$ gives $O(H^2 F^2 \eta^{-2} X^{-\lambda_0 + O(r)+o(1)})$.
  \item $f = 0, d \ne 0$: $\sum_{h \le 5H/2+1} \abs{c_h(d)} \ll H\tau(\abs{d})$ and the $\ell^1$ coefficient bound give
  \[
    O\bigl(H F^4 \eta^{-2} X^{-\lambda_0 + O(r)+o(1)}\bigr),
  \]
  which after dividing by $H^2 F^2$ is $\eta^{-2} X^{2(y - 1/4) - \lambda_0 + O(r)+o(1)}$.
  \item $f \ne 0, d = 0$: $\sum \abs{w_f} = \eta^{-2}$ and the zero-determinant fibers give $O(H F^2 \eta^{-2} X^{O(r)+o(1)})$, saving $H^{-1} \ll X^{-1/2+2r}$ after dividing by $H^2 F^2$.
\end{itemize}

Check the exponents at $y_{\max} = 1/4 + \min(3(a+b)/38, 9a/50)$ (remembering $\theta = 7/64$ and $1/4 - \theta = 9/64$):
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
  \item If $b \le 32a/25$, then $s = 32(a+b)/57 \ge b$ and $\lambda_0 = 25(a+b)/57$; at $y = y_{\max}$, $2(y_{\max} - 1/4) = 9(a+b)/57$, so both exponents in \eqref{eq:nondeg-exponents} vanish identically while $2(y_{\max} - 1/4) - \lambda_0 = -16(a+b)/57 < 0$.
  \item If $b \ge 32a/25$, then $s = 32a/25 \le b$ and $\lambda_0 = a$; at $y = y_{\max}$, $2(y_{\max} - 1/4) = 9a/25$, so again both exponents in \eqref{eq:nondeg-exponents} vanish identically while $2(y_{\max} - 1/4) - \lambda_0 = -16a/25 < 0$.
\end{itemize}
Therefore, for any $y$ strictly inside \eqref{eq:past-quarter-y}, there exists $\kappa = \kappa(a,b,y) > 0$ such that the normalized shell sum is $\ll \eta^{-2} X^{-\kappa + O(r) + o(1)}$.
Restoring $g_0 (D_1' D_2'/H)^2 H^2 F^2 \ll (g_0/V^2) X^2 \ll X^2$, integrating over $\abs{\beta} \le 2X^{-1+r}$, and summing over $O(X^{6r}\log X)$ shells (with another $O(X^{6r}\log X)$ from Cauchy--Schwarz across layers) yields $\ll \eta^{-2} X^{1 - \kappa + O(r) + o(1)}$.
Choosing $r$ sufficiently small relative to $\kappa$ establishes \eqref{eq:twosmooth-saving}.

\emph{Step 5: Verification of \eqref{eq:short-twist} for one- and two-prime short sides.}
Suppose $c_X$ counts $n = e_0 p_1 \cdots p_\ell$ ($\ell \in \{1,2\}$, $1 \le e_0 \le 2X$) with each prime in an arbitrary interval and the product subject to an arbitrary sharp cutoff (so $\abs{c_X(n)} \le 2$).
Given $d \le 2X$, write $d' = d/(e_0, d)$ and $e' = e_0/(e_0, d)$, so $d \mid n \iff d' \mid \prod_{i=1}^\ell p_i$, giving $n' = e'(\prod p_i)/d'$.
Distributing the prime factors of $d'$ among the at most two prime coordinates via inclusion--exclusion leaves finitely many cases with $0, 1$, or $2$ free prime coordinates; any constant factor not coprime to $q' v_0$ annihilates the sum, and removing primes dividing $v_0$ omits at most $O(\log X)$ primes per free coordinate.
When two prime coordinates are free, split into $O(L^2)$ dyadic boxes $P_1, P_2$ with $e' P_1 P_2 \ll F$, combine all product cutoffs and $J_0$ into a single sharp product interval with half-integer endpoints (separated from every integer product by $\gg X^{-1}$ in logarithmic coordinates), and smooth with width $X^{-2}$.
The resulting Mellin separation has $L^1$-norm $O(\log X)$ up to $\abs{\tau} \le X^3$ and rapid decay beyond; applying \eqref{eq:grh-twist} (valid for all $q' \le \sqrt{X}$ and $\abs{t + \tau} \le 2X^4$) to each free prime factor yields $O_\nu(\sqrt{F}X^\nu)$ uniformly in $e_0$, the intervals, and the cutoff.
The case of one free prime is immediate.
\end{proof}

Figure~\ref{fig:regions} illustrates the two geometric advances powering Theorem~\ref{thm:main-t12}: the extension of the two-smooth-side threshold $y(a,b)$ past $1/4$ (Theorem~\ref{thm:spectral-core}(b)) and the exact Lichtman--Drappeau LM-3 admission region beyond the Type~I wall $u + v = h_t$ (Proposition~\ref{prop:lichtman-lm3} below).

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=leftplot,
  width=0.47\textwidth,
  height=5.7cm,
  xlabel={Target exponent $a$},
  ylabel={Short-side limit $y$},
  xmin=0.04, xmax=0.165,
  ymin=0.244, ymax=0.283,
  xtick={0.04, 0.06, 0.08, 0.10, 0.12, 0.14, 0.16},
  xticklabel style={/pgf/number format/fixed, /pgf/number format/precision=2, font=\scriptsize},
  yticklabel style={/pgf/number format/fixed, /pgf/number format/precision=2, font=\scriptsize},
  grid=major,
  grid style={dashed, gray!25},
  label style={font=\footnotesize},
  title style={font=\footnotesize\bfseries},
  title={(a) Breaking the $y = 1/4$ short-side barrier},
  legend pos=north west,
  legend style={font=\tiny, fill=white, fill opacity=0.9, draw=slateborder!40}
]
  \addplot[domain=0.04:0.165, samples=2, dashed, thick, slateborder] {0.25};
  \addlegendentry{Classical $y = 1/4$ wall}

  \addplot[domain=0.04:0.165, samples=50, very thick, navy] {0.25 + 3*x/38};
  \addlegendentry{Full dyadic ($b=0$): $\frac{1}{4}+\frac{3a}{38}$}

  \addplot[domain=0.04:0.165, samples=50, thick, tealaccent] {0.25 + min(3*(x+0.05)/38, 9*x/50)};
  \addlegendentry{Short window ($b=0.05$)}

  \addplot[domain=0.04:0.165, samples=50, thick, certamber] {0.25 + min(3*(x+0.12)/38, 9*x/50)};
  \addlegendentry{Short window ($b=0.12$)}

  \draw[dotted, thick, leangreen] (axis cs:0.12348,0.244) -- (axis cs:0.12348,0.25975);
  \fill[leangreen] (axis cs:0.12348,0.25975) circle (2pt);
  \node[font=\tiny, anchor=north east, text=leangreen, fill=white, inner sep=1pt]
    at (axis cs:0.121,0.2555) {T12 ($0.12348$)};

  \draw[dotted, thick, slateborder] (axis cs:0.12889,0.244) -- (axis cs:0.12889,0.26018);
  \fill[navy] (axis cs:0.12889,0.26018) circle (1.8pt);
  \node[font=\tiny, anchor=north west, text=navy, fill=white, inner sep=1pt]
    at (axis cs:0.1305,0.2588) {B1 ($\frac{29}{225}$)};
\end{axis}

\begin{axis}[
  at={($(leftplot.east)+(1.3cm,0)$)},
  anchor=west,
  width=0.47\textwidth,
  height=5.7cm,
  xlabel={First factor sum $u$},
  ylabel={Second factor sum $v$},
  xmin=0.10, xmax=0.54,
  ymin=0.02, ymax=0.38,
  xticklabel style={/pgf/number format/fixed, /pgf/number format/precision=1, font=\scriptsize},
  yticklabel style={/pgf/number format/fixed, /pgf/number format/precision=1, font=\scriptsize},
  grid=major,
  grid style={dashed, gray!25},
  label style={font=\footnotesize},
  title style={font=\footnotesize\bfseries},
  title={(b) LM-3 polytope at $t = 3087/25000$},
  legend pos=south west,
  legend style={font=\tiny, inner sep=1.5pt, row sep=-1pt, fill=white, fill opacity=0.92, draw=slateborder!40}
]
  \addplot[fill=tealaccent!28, draw=tealaccent, thick] coordinates {
    (0.33348, 0.22826)
    (0.39897, 0.20207)
    (0.43826, 0.12348)
    (0.33348, 0.22826)
  };
  \addlegendentry{LM-3 gain ($u+v > h_t$)}

  \addplot[fill=analyticblue!10, draw=none, forget plot] coordinates {
    (0.10, 0.02)
    (0.49, 0.02)
    (0.43826, 0.12348)
    (0.33348, 0.22826)
    (0.10, 0.32165)
    (0.10, 0.02)
  };

  \addplot[domain=0.31:0.49, samples=2, very thick, navy] {1 - 2*x};
  \addlegendentry{$2u + v = 1$}

  \addplot[domain=0.10:0.48, samples=2, very thick, certamber] {0.36165225 - 0.4*x};
  \addlegendentry{$2u + 5v = 2 - \frac{7}{32}(1-t)$}

  \addplot[domain=0.20:0.50, samples=2, dashed, thick, slateborder] {0.56174 - x};
  \addlegendentry{Type~I wall $u + v = h_t$}

  \addplot[domain=0.10:0.48, samples=2, dotted, thick, leangreen] {(32 - 39*x)/73};
  \addlegendentry{$(2+\frac{7}{16})u + (5-\frac{7}{16})v = 2$}

  \fill[navy] (axis cs:0.39897, 0.20207) circle (2pt);
  \node[font=\tiny, anchor=south west, text=navy, fill=white, inner sep=1pt]
    at (axis cs:0.402, 0.212) {$(0.399, 0.202)$};
\end{axis}
\end{tikzpicture}
\caption{Quantitative spectral boundaries at $t = 3087/25000 = 0.12348$.
(a)~Short-side admissible threshold $y(a,b) = \frac{1}{4} + \min(\frac{3(a+b)}{38}, \frac{9a}{50})$ from Theorem~\ref{thm:spectral-core}(b), exceeding $y = 1/4$ up to $y_t = 246761/950000 \approx 0.25975$ on the full dyadic range.
(b)~The Lichtman--Drappeau LM-3 polytope of Proposition~\ref{prop:lichtman-lm3}; the shaded triangle strictly above the Type~I wall $u + v = h_t = 0.56174$ reaches $u + v = 0.60103$ at $(0.399, 0.202)$ and supplies the $505$ LM-3 columns of the T12 certificate.}
\label{fig:regions}
\end{figure}
\section{Factor-Labeled Lichtman Bounds and Arbitrary-Degree Prime Boxes}
\label{sec:lichtman-boxes}

This section establishes the remaining two analytic pillars needed for Theorem~\ref{thm:main-t12}: (i)~factor-labeled Lichtman-type large-spectrum square savings with explicit $\eta^{-2}$ threshold tracking (Proposition~\ref{prop:lichtman-lm3}), enabled by a clean low-Farey cancellation lemma for dispersion Poisson zero modes (Lemma~\ref{lem:low-farey-zero}); and (ii)~arbitrary fixed-degree prime-box regularity, step-window mean squares, and finite-mesh boundary correction (Proposition~\ref{prop:prime-box-regularity}), which extends Droll's whole-factor framework to degree $8$ (required since $3087/25000 < 1/8$).

\subsection{Low-Farey cancellation of the dispersion Poisson zero mode}

\begin{lemma}[Low-Farey cancellation of the Poisson zero mode]
\label{lem:low-farey-zero}
Fix $\kappa, a > 0$, let $1 \le D \le X^{1-\kappa}$, and let $\gamma_d$ be arbitrary complex coefficients supported on $d \asymp D$ with $\abs{\gamma_d} \ll_\eps X^\eps$.
Let $\psi$ be supported in a fixed compact subset of $(0,\infty)$ with $\norm{\psi}_\infty \ll 1$ and $\norm{\psi^{(j)}}_\infty \ll_j X^{\omega j}$, and set
\[
  T(\alpha) := \sum_d \gamma_d \sum_{u \ge 1} \psi(du/X) e(du\alpha).
\]
Let $W(\alpha) = \sum_{\abs{f} \le X} \omega_f e(f\alpha)$ be a nonnegative trigonometric polynomial on $\T$ with even, nonnegative coefficients satisfying $\sum_f \omega_f = M_W$ and $\omega_0 \ll M_W X^{-a + o(1)}$.
Let $B_X(\alpha)$ be the wide Farey height.
For any sufficiently small fixed $0 < \rho < \min(1/10, \kappa/4)$, $0 < \nu < \min(\rho/4, a/4)$, and $0 < \omega < \rho/4$, let $\mathcal{P}_{\ne 0}$ denote the weighted sum over $f \ne 0$, $(d_1, d_2) \le X^\nu$, and nonzero Poisson modes after applying Poisson summation to $d_1 u_1 - d_2 u_2 = f$.
Then there exists $\delta = \delta(\kappa, a, \rho, \nu) > 0$ such that
\begin{equation}
  0 \le \int_{B_X(\alpha) \ge X^\rho} W(\alpha)\abs{T(\alpha)}^2 \dd\alpha
  \le \abs{\mathcal{P}_{\ne 0}} + O\bigl(M_W X^{1-\delta}\bigr).
  \label{eq:low-farey-zero}
\end{equation}
\end{lemma}

\begin{proof}
Since each coefficient of $T(\alpha) = \sum_n t_n e(n\alpha)$ satisfies $t_n \ll X^{o(1)}$ and $n \ll X$, the $f = 0$ term in $\int_\T W\abs{T}^2$ is $\omega_0 \norm{T}_2^2 \ll M_W X^{1-a+o(1)}$.
For each $f \ne 0$, writing $g = (d_1, d_2) \mid f$, the terms with $g > X^\nu$ are bounded by counting multiples $n_1 = d_1 u_1 \ll X$ of $g$ (fixing $n_2 = n_1 - f$), giving $\ll X^{1+o(1)} \sum_{g \mid f,\, g > X^\nu} g^{-1} \ll X^{1-\nu+o(1)}$ per $f$.

For $g \le X^\nu$, set $d_i' = d_i/g$ and apply Poisson summation to $u_1 \equiv (f/g)\od{d_1'} \pmod{d_2'}$ with $\Psi_f(s) := \psi(s)\overline{\psi(s - f/X)}$ (whose compact positive support allows extending to all integers).
The zero mode is $(Xg/(d_1 d_2))\widehat{\Psi_f}(0)$.
Restoring the $g > X^\nu$ zero-mode terms costs at most $O(X^{1-\nu+o(1)})$ per $f$ (each $d_i \asymp D$ has $O(D/g)$ multiples of $g$).
Applying $g\1_{\{g \mid f\}} = \sum_{q \mid g} c_q(f)$ transforms the full zero mode for $f \ne 0$ into
\begin{equation}
  \mathcal{P}_0(f) = X\widehat{\Psi_f}(0) \sum_{q \ge 1} c_q(f)
    \Bigabs{\sum_{q \mid d} \frac{\gamma_d}{d}}^2.
  \label{eq:zero-mode-ram}
\end{equation}
Since $\abs{\sum_{q \mid d} \gamma_d/d} \ll X^{o(1)}/q$ and
\[
  \sum_{q > X^\nu} \frac{\abs{c_q(f)}}{q^2}
  \le \sum_{r \mid f} \frac{1}{r} \sum_{m > X^\nu/r} \frac{1}{m^2}
  \ll X^{-\nu}\tau(\abs{f}),
\]
truncating \eqref{eq:zero-mode-ram} to $q \le X^\nu$ incurs $O(X^{1-\nu+o(1)})$ per $f \ne 0$.
The $f = 0$ truncated sum is $O(X^{1+o(1)})$, so multiplying by $\omega_0$ lets us re-include $f = 0$ at cost $O(M_W X^{1-a+o(1)})$.

Let $\mathcal{L}_0$ be the union of the arcs $\abs{\alpha - b/q} \le X^{-1+\rho/2}$ over reduced fractions $b/q$ with $q \le X^\nu$.
These arcs are disjoint (distinct centers are separated by $\ge X^{-2\nu}$) and satisfy $\mathcal{L}_0 \subseteq \{B_X < X^\rho\}$: if a different reduced fraction $b'/q'$ ($q' \le \sqrt{X}$) also approximated $\alpha$ within $2/(q'\sqrt{X})$, then $1 \le qq'\norm{b/q - b'/q'} \le 2q/\sqrt{X} + qq'X^{-1+\rho/2} = o(1)$, a contradiction.
On each arc $\alpha = b/q + \beta \in \mathcal{L}_0$, one-dimensional Poisson summation in $u$ gives
\[
  T(b/q + \beta) = \sum_d \gamma_d \frac{X}{d} \sum_{\ell \in \Z}
    \widehat{\psi}\bigl(X(\ell/d - b/q - \beta)\bigr)
  = X\widehat{\psi}(-X\beta)\sum_{q \mid d} \frac{\gamma_d}{d} + O_B(X^{-B})
\]
for every fixed $B > 0$, because non-central modes ($\ell \ne db/q$) have argument $\gg X/(Dq) \gg X^{\kappa - \nu}$ spaced by $X/d$, and $\omega < \kappa - \nu$ gives rapid decay via repeated integration by parts.
Squaring, multiplying by $W(b/q+\beta)$, summing over $(b,q)=1$ (which produces $c_q(f)$), and extending the $\beta$-integral to $\R$ (the tails $\abs{X\beta} > X^{\rho/2}$ are $O_B(X^{-B})$ since $\omega < \rho/4$) yields by Plancherel
\[
  \int_{\mathcal{L}_0} W\abs{T}^2 = \sum_f \omega_f X \widehat{\Psi_{-f}}(0)
    \sum_{q \le X^\nu} c_q(f)\Bigabs{\sum_{q \mid d} \frac{\gamma_d}{d}}^2
    + O\bigl(M_W X^{-10}\bigr).
\]
By evenness of $\omega_f$ and $c_q(f)$, substituting $f \mapsto -f$ cancels the retained zero modes \eqref{eq:zero-mode-ram} identically.
Since $W\abs{T}^2 \ge 0$ and $\mathcal{L}_0 \subseteq \{B_X < X^\rho\}$, subtracting $\int_{\mathcal{L}_0} W\abs{T}^2$ from $\int_\T W\abs{T}^2$ gives \eqref{eq:low-farey-zero}.
\end{proof}

\subsection{Factor-labeled Lichtman-type large-spectrum saving}

\begin{proposition}[Factor-labeled Lichtman LM-3 large-spectrum bound]
\label{prop:lichtman-lm3}
Let $0 < a < 1$, $\vartheta = 7/32$, $R = X^u$, $S = X^v$, $D = RS$ with $(u,v)$ ranging over a compact subset of the strict polytope
\begin{equation}
  u > 0,\quad v > 0,\quad
  2u + v < 1,\quad
  2u + 5v < 2 - (1-a)\vartheta,\quad
  (2 + 2\vartheta)u + (5 - 2\vartheta)v < 2,\quad
  4u + 5v < 3.
  \label{eq:lm3-polytope}
\end{equation}
Let $b_r, c_s$ be supported on odd integers with $\abs{b_r}, \abs{c_s} \le L^C$, let $\psi$ be supported in a fixed compact subset of $(0,\infty)$ with $\norm{\psi^{(j)}}_\infty \ll_j X^{\omega j}$, and set
\[
  T(\alpha) := \sum_{\substack{R < r \le 2R \\ S < s \le 2S}} b_r c_s
    \sum_{j \ge 1} \psi(rsj/X) e(rsj\alpha).
\]
Given any sufficiently small fixed $0 < \rho < 1/60$, there exist fixed $\omega, \delta > 0$ such that uniformly over all $(u,v)$ in the compact subset, all odd-supported coefficients $\abs{b_r}, \abs{c_s} \le L^C$, all admissible $\psi$, all $A \subseteq [X,2X] \cap \Z$ with $\card{A} \ge X^a$, and every $\eta \in (0,1]$,
\begin{equation}
  \int_{\{\abs{\widehat{A}(\alpha)} \ge \eta\card{A},\; B_X(\alpha) \ge X^\rho\}}
    \abs{T(\alpha)}^2 \dd\alpha
  \ll \eta^{-2} X^{1-\delta}.
  \label{eq:lm3-saving}
\end{equation}
\end{proposition}

\begin{proof}
Write $\gamma_d = \sum_{rs = d} b_r c_s$, supported on odd $d \asymp D$ with $\abs{\gamma_d} \ll X^{o(1)}$.
The compact subset of \eqref{eq:lm3-polytope} enjoys a uniform positive slack in all six inequalities; pick small $\tau \in (0, a)$ first, then $\nu > 0$ small relative to $\rho, \tau$, and the slack, and finally $\kappa, \epsilon, \epsilon_0, \omega > 0$ sufficiently small.

Partition $A$ into nonempty blocks $A_i$ of length at most $\lfloor X^{1-a+\tau} \rfloor$ and form the majorant $W(\alpha) = (\eta^2 m)^{-1} \sum_i \abs{\widehat{A_i}(\alpha)}^2/\card{A_i} = \sum_f \omega_f e(f\alpha)$ ($m = \card{A}$).
Then $W \ge 1$ on $\{\abs{\widehat{A}} \ge \eta m\}$, $\omega_f \ge 0$, $\sum_f \omega_f = \eta^{-2}$, $\omega_0 \ll \eta^{-2} X^{-\tau}$, and $\omega_f = 0$ for $\abs{f} \gg X^{1-a+\tau}$.
Since $2u + v < 1$ and $v > 0$, we have $D \le X^{1-\kappa_0}$ with fixed slack, so Lemma~\ref{lem:low-farey-zero} (with $M_W = \eta^{-2}$) reduces \eqref{eq:lm3-saving} to bounding the fixed-$f$ nonzero Poisson sum $\mathcal{P}_{\ne 0}(f)$ by $O(X^{1-\delta_1})$ uniformly for $0 < \abs{f} \ll X^{1-a+\tau}$, since summing against $\sum_f \omega_f = \eta^{-2}$ then gives $\ll \eta^{-2} X^{1-\delta}$.

We first detail $g = (d_1, d_2) = 1$; for $1 < g \le X^\nu$, write $X' = X/g$, $f' = f/g$, $d_1' = d_1/g$, split $g_1 = (r, g)$, $g_2 = g/g_1$ (requiring $(r/g_1, g_2) = 1$ and keeping all moduli odd), and repeat the identical estimate at scales $R/g_1, S/g_2$, paying at most $X^{O(\nu)+o(1)}$ which is absorbed by the slack.
In the Poisson sum
\[
  \frac{X}{d_1 d_2} \sum_{j \ne 0} \widehat{\Psi_f}\!\Bigl(\frac{jX}{d_1 d_2}\Bigr)
    e\!\Bigl(\frac{jf\od{d_1}}{d_2}\Bigr),
\]
set $J_0 = D^2/X$ and truncate to $0 < \abs{j} \le J := \lfloor J_0 X^\kappa \rfloor$ (if $J < 1$, all nonzero modes are killed by repeated integration by parts provided $\omega \ll \kappa$).
Applying Cauchy--Schwarz over the outer pair $(d_1, r)$ (of size $O(DR)$) and dominating the outer ranges by fixed smooth bumps bounds $\abs{\mathcal{P}_{\ne 0}(f)}$ by
\[
  X^{1+o(1)} (R S^{3/2})^{-1} \sqrt{\Sigma},
\]
where $\Sigma$ is the squared inner sum over $s$ and $j$.
Expanding $\Sigma$, let $g_0 = (s, s') \asymp G$, write $s = g_0 l$, $s' = g_0 l'$ with $(l, l') = 1$, $l, l' \asymp U := S/G$, and set $Q := g_0 l l' \asymp S^2/G$.
The combined phase is $e(f n \od{d_1}/(rQ))$ where $n = j' l - j l'$ and $(d_1, rQ) = 1$ (with $rQ$ odd).
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
  \item \emph{Zero determinant ($n = 0$):} Here $(j, j') = k(l, l')$ with $O(J/U)$ choices of $k \ne 0$, yielding $O(JS)$ tuples per $G$ since $GU^2(J/U) = JS$. Multiplying by $O(DR)$ gives $\Sigma/(R^2 S^3) \ll (J/S) X^{o(1)} \ll X^{2u + v - 1 + \kappa + o(1)}$, saving a fixed power by $2u + v < 1$.
  \item \emph{Nonzero determinant ($n \ne 0$):} Mellin-separate the smooth amplitude in $(d_1, r)$ via logarithmic Fourier inversion truncated at $\ll X^{c_1\kappa}$ (choosing $\omega$ small relative to $\kappa$ gives arbitrary-power tail decay and $L^1$-cost $X^{O(\kappa)}$), and pick $c_1\kappa < \epsilon_0\min(u, u+v)/4$ to satisfy the product-derivative condition of \cite[Theorem~1.8, eqs.~(1.8)--(1.9)]{Lichtman2023}.
\end{itemize}
Apply \cite[Theorem~1.8]{Lichtman2023} with $q_0 = 1$, $R_* = 1$, $r_* = 2$, $A_{\mathrm{lit}} = \pm 2f$, $c = r$, $d = d_1$, $s_* = Q$, and scales
\[
  C_{\mathrm{lit}} \asymp R, \qquad D_{\mathrm{lit}} \asymp RS, \qquad
  S_{\mathrm{lit}} \asymp S^2/G, \qquad N \ll JU.
\]
Since $rQ$ is odd, $2f\od{2d_1} \equiv f\od{d_1} \pmod{rQ}$, $(r_* d, s_* c) = 1$, and $(r_*, s_*) = 1$ (no coprimality of $A_{\mathrm{lit}}$ with $s_* c$ is required).
For $h \mid (2f)^\infty$, counting tuples $(g_0, l, l', j, j')$ with $h \mid n = j'l - jl'$ (fix $g_0$, choose nonzero $h$-multiple $\abs{n} \ll JU$, choose $l \asymp U$ and $1 \le \abs{j'} \le J$, then $j l' = j'l - n \ne 0$ determines $(j,l')$ up to $\tau$) and using Cauchy--Schwarz over the $O(1 + J/U)$ fiber solutions gives
\[
  \norm{\widetilde{b}(h)}_2^2 \ll X^{o(1)}(1 + J/U) G (JU/h) U J \ll X^{o(1)} J^2 S^2 / h,
\]
since $J < S$ (from $2u+v < 1$).
Using $\sum_{h \mid (2f)^\infty} h^{\vartheta - 1} = \prod_{p \mid 2f}(1 - p^{-(1-\vartheta)})^{-1} = X^{o(1)}$, setting $G = 1$ (worst case), substituting $J \ll X^\kappa (RS)^2/X$, and dividing the four terms of \cite[(1.9)]{Lichtman2023} by $R^4 S^6$ gives
\[
  \frac{\Sigma_{\ne 0}}{R^2 S^3} \ll X^{O(\epsilon + \epsilon_0 + \kappa) + o(1)}
    \biggl(\frac{\abs{f}^\vartheta R^2 S^5}{X^2}
         + \frac{\abs{f}^{1+\vartheta} R^2 S^5}{X^3}
         + \frac{R^{2+2\vartheta} S^{5-2\vartheta}}{X^2}
         + \frac{R^4 S^5}{X^3}\biggr)^{1/2}
\]
(where for the third term, if $u < v$ the spectral parameter $0 \le \vartheta' \le \vartheta$ gives $R^{2+2\vartheta'}S^{5-2\vartheta'} \le R^2 S^5$, already dominated by the second inequality of \eqref{eq:lm3-polytope}; if $u \ge v$ it is bounded by $\vartheta' = \vartheta$, giving the third inequality).
With $\abs{f} \ll X^{1 - a + \tau}$ ($\tau < a$), the second term is dominated by the first, and the remaining three terms save a fixed power of $X$ by the last three inequalities of \eqref{eq:lm3-polytope}.
Summing against $\sum_f \omega_f = \eta^{-2}$ gives \eqref{eq:lm3-saving}.
\end{proof}

\subsection{Arbitrary-degree prime-box whole factors and boundary correction}

\begin{proposition}[Prime-box regularity, step-window $L^2$ bounds, and mesh boxing]
\label{prop:prime-box-regularity}
Fix $1/15 < t < 1/6$, $Z = \lceil (2X)^t \rceil$, and a fixed integer degree $1 \le k \le \lfloor 1/t \rfloor$.
Let $w$ be a slot ramp ($0 \le w \le 1$, supported in $[X/4,X]$, Lipschitz constant $1000/X$) on either left or right slot, and let $\boldI = (I_1, \ldots, I_k)$ be a degree-$k$ prime box of half-open exponent intervals $I_i \subset [0,2)$ (with $I_1 = [0,2)$ when $k = 1$).
Define the prime-box weight and its continuous density model (extended by zero outside $[X/4,X]$) by
\[
  V(n) := \frac{\ell w(n)\mu^2(n)}{k!}
    \card{\{(p_1,\ldots,p_k) \in \PP^k : p_1\cdots p_k = n,\; p_i \ge Z,\; \log p_i / \ell \in I_i\}},
\]
\[
  \rho(n) := \frac{\ell w(n)}{k!} \bigl(C(n) - C(n-1)\bigr), \qquad
  C(y) := \int_{\substack{u_1\cdots u_k \le y \\ u_i \ge Z,\; \log u_i/\ell \in I_i}}
    \prod_{i=1}^k \frac{\dd u_i}{\log u_i},
\]
or any fixed finite linear combination of such boxes.
Then, under the Dirichlet zero-line theorem \eqref{eq:grh-twist}:
\begin{enumerate}[label=(\arabic*), leftmargin=2em, itemsep=2pt]
  \item $\norm{\rho}_{\bv} \ll_{t,k} 1$ and $\rho(n) = \mu_{\mathrm{box}} w(n) + O_{t,k}(1/\log X)$, where $\mu_{\mathrm{box}}$ is the slice integral density of $\boldI$ on $\sum x_i = 1$ including the $1/k!$ normalization (with $\mu_{\mathrm{box}} = 1$ for $k = 1$).
  \item There exists a constant $C = C(k)$ such that for all integers $1 \le d \le X$ and $H \ge 1$ with $dH \le X$,
  \begin{equation}
    \sum_{s \in \Z} \Bigabs{\sum_{j=0}^{H-1} (V - \rho u_d)(s + dj)}^2
    \ll_{t,k} X L^C (H + H^2/Z).
    \label{eq:step-mean-square}
  \end{equation}
  \item Setting $F = \widehat{V - \rho g_{R_0}}$ ($R_0 = \lfloor X^{1/30} \rfloor$) and $F_d = \widehat{V - \rho u_d}$, we have $\norm{F}_2^2 \ll X L^2$,
  \[
    \int_{B_X < X^{1/60}} \abs{F}^2 \ll X^{1 - 1/200}, \qquad
    \abs{F - F_d} \ll_\eps \frac{X^{1+\eps}}{B_X} \quad (B_X \ge X^{1/60}),
  \]
  and $\int_{\norm{d\alpha} \le w_0} \abs{F_d}^2 \ll X L^C (w_0 + X^{-t})$ for all $d/X \le w_0 \le 1/2$.
  \item Any bounded piecewise-constant whole score across all degrees $1 \le k \le \lfloor 1/t \rfloor$ with finitely many rational subset-sum walls admits a fixed mesh boxing with two boundary-correction terms (each pairing a tagged whole box score against the identity rough decomposed score), preserving pointwise non-positivity off $(\pi,\pi)$ and strict positivity of the model mean. Moreover, every piecewise-constant decomposed score satisfies subinterval mean and unit-class remainder bounds $O_\nu(X^{1 - t/2 + \nu})$ uniformly for $d \le R_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For $k \ge 2$, change variables $u_i = X^{x_i}$, $y = u_1\cdots u_k$ to obtain
\[
  \frac{\ell}{k!}\bigl(C(y_2) - C(y_1)\bigr) = \int_{y_1}^{y_2} G_X(\log y/\ell)\dd y,
  \qquad G_X := \frac{a_1 * \cdots * a_k}{k!},
\]
where $a_i(x) = \1_{I_i \cap [\log Z/\ell, \log(2X)/\ell]}(x)/x$.
Each $a_i$ has $L^1, L^\infty, \bv$-norms $O_t(1)$, so $\norm{G_X}_\infty + \operatorname{Lip}(G_X) \ll_{t,k} 1$.
Near $s = 1$, replacing $\log Z/\ell = t + O(1/\ell)$ by $t$ shifts each $a_i$ by $O(1/\ell)$ in $L^1$, giving $\frac{\ell}{k!}(C(n) - C(n-1)) = \mu_{\mathrm{box}} + O_{t,k}(1/\ell)$ with consecutive differences $O_{t,k}((X\ell)^{-1})$; multiplying by the Lipschitz ramp $w$ gives $\norm{\rho}_{\bv} \ll_{t,k} 1$.
For $k = 1$, $\ell \int_{n-1}^n \dd u/\log u = 1 + O(1/\ell)$ directly.

(2) Fix a character $\chi \bmod d$ ($d \le X$) and split each factor interval into $O(L)$ sharp dyadic pieces $J_i \subseteq [P_i, 2P_i]$ with $P_i \ge Z/2$ and $\prod P_i \asymp_k X$.
Let $\nu_\chi$ be the difference between the $\chi$-twisted prime-product measure and $\delta_\chi$ times the continuous product measure (divided by $k!$).
Removing prime powers and integrating by parts in $\log p$, \eqref{eq:grh-twist} writes each factor's Mellin transform at $\abs{\tau} \le X^3$ as $\delta_\chi M_i(\tau) + E_i(\tau)$ with $\abs{E_i(\tau)} \ll \sqrt{P_i} L^3$ and $\abs{M_i(\tau)} \ll P_i/((1+\abs{\tau})\log(2P_i))$.
Multiplying over $i = 1, \ldots, k$ cancels the main term, leaving $O(\sqrt{X} L^{3k})$ from the all-$E$ product and $O(\delta_\chi X L^{3k}/(\sqrt{Z}(1+\abs{\tau})))$ from mixed terms (since each $P_j \ge Z/2$).
By Plancherel on logarithmic sliding windows of width $b \ge 0$ (whose Fourier kernel $(2\sin(b\tau/2)/\tau)^2/(2\pi)$ integrates to $b$ and is $\ll \min(b^2, \tau^{-2})$), we obtain
\[
  \int_\R \bigabs{\nu_\chi\bigl((e^u, e^{u+b}]\bigr)}^2 \dd u
  \ll_{t,k} L^{6k}(Xb + \delta_\chi X^2 b^2/Z) + X^{-1}.
\]
Passing to additive windows $(s, s+h]$ via Saffari--Vaughan averaging \cite{SaffariVaughan1977} (writing $(s, s+h] = (s, s(1+v)] \setminus (s+h, (s+h)(1+v')]$ with $v' = (sv-h)/(s+h)$ averaged over $v \in [h/Y_0, 2h/Y_0]$), summing $O(L^k)$ dyadic boxes, applying Abel summation against $w$, and averaging over all characters $\chi \bmod d$ with $h = dH$ gives unit-class mean square $O(L^{8k+2}(Xh + X h^2/(Z\varphi(d))))$.
Replacing the class average of $\rho$ by $\rho u_d$ costs $O(XhL)$ via $\norm{\rho}_{\bv} = O(1)$; non-unit classes are supported only when $n$ shares a prime factor $\ge Z$ with $d$ (at most $1/t$ such primes, hence $O_t(X/Z)$ outputs, costing $O_t(hH(X/Z)L^2)$); and restoring $\mu^2(n)$ alters $O(X/Z)$ outputs divisible by $p^2$ ($p \ge Z$), costing $O(H^2(X/Z)L^2)$.
Dividing by $d$ (each progression window of step $d$ appears $d$ times across $s \bmod d$) and using $d/\varphi(d) \ll L$ yields \eqref{eq:step-mean-square}.

(3) Pointwise $V(n) = O(L)$ and $\sum_{n \le 2X} \abs{g_{R_0}(n)}^2 = O(XL^2)$ give $\norm{F}_2^2 = O(XL^2)$, while \eqref{eq:model-envelope} gives $\abs{F - F_d} \ll_\eps X^{1+\eps}/B_X$ on $B_X \ge X^{1/60}$.
For $\norm{d\alpha} \le w_0$ ($d/X \le w_0 \le 1/2$), choosing $H = \max(1, \lfloor (8w_0)^{-1} \rfloor)$ gives $\abs{\sum_{j=0}^{H-1} e(dj\alpha)} \ge H/2$, so Parseval and \eqref{eq:step-mean-square} yield $\int_{\norm{d\alpha} \le w_0} \abs{F_d}^2 \ll XL^C(w_0 + X^{-t})$.
On $B_X(\alpha) < X^{1/60}$, the chosen reduced denominator satisfies $q < X^{1/60}$ and $\norm{q\alpha} \le w_1 = X^{1/60}/X$, where $\abs{F - F_q} \ll L^3 X^{1/20}$; summing over $q < X^{1/60}$ bounds $\int_{B_X < X^{1/60}} \abs{F}^2$ by $O(X^{1/60}[XL^C(w_1 + X^{-t}) + w_1 L^6 X^{1/10}]) \ll X^{1 - 1/200}$ since $t > 1/15$.

(4) Cover $[0,2)^k$ by half-open mesh cubes of side at most $1/J$.
For each cube, expand every coordinate interval by $2/J$ on both sides and intersect with the ordered slice $\{t \le u_1 \le \cdots \le u_k,\; \sum u_i = 1\}$; assign $0$ if empty, tag the cube if the convex intersection meets any wall, and otherwise assign the constant score on the intersection.
Sort the coordinate indices and place the tag on all $k!$ ordered prime boxes normalized by $1/k!$.
For any squarefree $Z$-rough $n \in [X/4,X]$, the relative exponents $u_i = \log p_i/\log n$ differ from $x_i = \log p_i/\log X$ by at most $\log 4/\log X < 2/J$, so $(u_1,\ldots,u_k)$ lies in the expanded intersection.
Pairing the tagged-cube indicator on either slot against the identity rough decomposed score with negative weight $-C$ exceeding the kernel's $L^\infty$-norm restores pointwise non-positivity off $(\pi,\pi)$, while each wall strip has type-measure $O_{t,k}(1/J)$ (eliminate one coordinate outside the subset and bound the width of one inside), preserving a positive mean for large fixed $J$.
Finally, fixing the $k-1$ smaller prime factors $p_1,\ldots,p_{k-1}$ with product $v \le X/Z$, every rational wall becomes an affine interval in $\log p_k$; Dirichlet character orthogonality for $d \le R_0 < Z$ gives error $O(\sqrt{X/v}\,L^C)$ per $v$, summing to $O(X Z^{-1/2} L^C) = O_\nu(X^{1 - t/2 + \nu})$, and successive replacement by continuous densities gives the subinterval mean via the coarea formula with error $O(X/\log X)$.
\end{proof}
\section{Eliminating \texorpdfstring{$X^{\varepsilon}$}{X\^{}epsilon}: Prime-Short-Side Schur Closure and Product Truncation}
\label{sec:closure}

This section presents the mechanism that eliminates the $X^\eps$ loss at the rough-number endpoint $t$ and extends additive energy to the growing window \eqref{eq:growth-window}---together with the proof of Theorem~\ref{thm:sharpness} showing that the resulting truncation scale is optimal.
The positive results (Theorems~\ref{thm:schur-closure} and~\ref{thm:stopping-truncation}) are completely formalized in the standalone Mathlib-only Lean~4 library of \cite{Wang2026Lean}.

\subsection{Direct step-window integration and prime-short-side Schur closure}

\begin{theorem}[Prime-short-side logarithmic Schur closure]
\label{thm:schur-closure}
Fix $\rho, \nu, \theta, \delta > 0$ and $e_0 \ge 0$ with $2e_0 < \min(\rho, \nu)$, and let $B_X(\alpha)$ be a wide Farey height.
Let $p : \Z \to [0,1]$ be a finitely supported probability weight with $\norm{p}_2^2 \le X^{-\nu}$, let $0 < \sigma \le 1$, and set $\cS = \{\abs{\widehat{p}} \ge \sigma\}$, $\cS' = \cS \cap \{B_X \ge X^\rho\}$.
Let $F, F_d, W \in L^2(\T)$ ($1 \le d \le X$), with $W = E + \sum_{(M,N) \in \cR} R_{M,N}$, where each rectangle $R_{M,N}$ ($MN \ll X$) has a finite modal expansion
\[
  R_{M,N}(\alpha) = \sum_\ell c_\ell \sum_{M \le u < 2M} \sum_{n \in S_N} a_\ell(u) b_\ell(n) e(un\alpha)
\]
with short-side support $S_N \subseteq [N, 2N) \cap \Z$.
Assume for a fixed constant $C \ge 1$ that $\card{\cR} \ll L^C$ and
\begin{gather*}
  \norm{F}_2^2 + \norm{W}_2^2 \ll X L^C, \qquad
  \int_{\{B_X < X^\rho\}} \abs{F}^2 \ll X^{1-\delta}, \\
  \abs{F - F_d} \ll X^{e_0}\frac{X}{B_X} \quad (B_X \ge X^\rho), \qquad
  \int_{\norm{d\alpha} \le w} \abs{F_d}^2 \ll X L^C (w + X^{-\theta})
    \quad (d/X \le w \le 1/2).
\end{gather*}
Suppose further that every $S_N$ consists solely of primes, $\spanlen(p) \le X L^C$, $\sigma \in (0,1]$ satisfies $\sigma^{-2} X^{2e_0} \ll X^{\min(\rho,\nu) - \delta_0}$ for some fixed $\delta_0 > 0$, $\int_{\cS'} \abs{E}^2 \ll X L^{-C-4}$, and every rectangle satisfies
\[
  \sum_\ell \abs{c_\ell} \le L^C, \qquad
  \norm{a_\ell}_2 \le \sqrt{M}\,L^C, \qquad
  \norm{b_\ell}_\infty \le L^C.
\]
Set $A_* := 20C + 20$ and $D_* := 40C + 40$.
If $Y \ge N \ge \sigma^{-2} L^{D_*}$ for every rectangle, $\sigma^{-2} X^{-\theta} \le L^{-D_*}$, and $\norm{p}_2^2 \le \sigma^2 (4Y L^{A_*})^{-1}$, then
\begin{equation}
  \int_{\cS} \abs{F(\alpha) W(\alpha)} \dd\alpha \ll X L^{-1},
  \label{eq:prime-schur-out}
\end{equation}
uniformly across all inputs sharing the same structural constants.
\end{theorem}

\begin{remark}
When $\sigma \ge L^{-C}$ (fixed $k$), absorbing $\sigma^{-2}$ into $L^{2C}$ recovers the polylogarithmic lower scale $N \ge L^{D_*}$ and condition $\norm{p}_2^2 \le (4Y L^{A_*})^{-1}$ directly.
When $\sigma = L^{-5k} = X^{-o(1)}$ (growing $k$), keeping $\sigma^2$ explicit in $v = \sigma^2 L^{-A_*}$ and $N \ge \sigma^{-2} L^{D_*}$ makes the bound completely uniform in $k$ without inflating $C$.
The identical argument with $S_N = [N,2N)\cap\Z$, $v = X^{-\lambda}$, and $X^r/2 < N \le X^{a-\lambda}/4$ also recovers a fixed power saving $\int_{\cS} \abs{FW} \ll X^{1-\delta'}$ for general short sides.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:schur-closure}]
Write $P = \spanlen(p) \le X L^C$ and $\rho_p(h) = \sum_x p(x)p(x+h) \ge 0$, so $\sum_h \rho_p(h) = 1$, $\rho_p(0) = \norm{p}_2^2$, and $\rho_p(h) = 0$ for $\abs{h} > P$.

\emph{Step 1: Pruning low arcs and the envelope region.}
Let $C_0$ be the implied constant in $\abs{F - F_d} \le C_0 X^{e_0} X/B_X$ on $B_X \ge X^\rho$, and define
\[
  \cU := \bigl\{\alpha \in \cS' : \abs{F(\alpha)} > 2 C_0 X^{e_0} X/B_X(\alpha)\bigr\}.
\]
On $\{B_X < X^\rho\}$, Cauchy--Schwarz and $\norm{W}_2 \ll \sqrt{X} L^{C/2}$ give a power saving.
On $\cS' \setminus \cU$, Lemma~\ref{lem:prob-toolkit}(iii) (with $D_\tau = X^{o(1)}$) gives
\[
  \int_{\cS' \setminus \cU} \abs{F}^2
  \ll X^{2e_0} \int_{\cS'} \Bigl(\frac{X}{B_X}\Bigr)^2
  \ll \sigma^{-2} X^{1 + 2e_0} L^2 \bigl(\norm{p}_2^2 + D_\tau X^{-\rho}\bigr)
  \ll X^{1 - \delta_0/2},
\]
so Cauchy--Schwarz against $\norm{W}_2$ again gives a power saving.
On $\cU$, we have $\abs{F(\alpha)} \le 2\abs{F_d(\alpha)}$ uniformly for all $1 \le d \le X$.
The thin term $E$ contributes at most $\norm{F}_2 (\int_{\cS'} \abs{E}^2)^{1/2} \ll X L^{-2}$.

\emph{Step 2: Asymmetric enlargement of the Fej\'er--Schur row function.}
Set $J_N = [N, 2N) \cap \Z$ and $K_{2M}(x) = (2M)^{-1} \abs{\sum_{j=0}^{2M-1} e(jx)}^2 = \sum_j k(j) e(jx)$ where $k(j) = (1 - \abs{j}/(2M))_+$.
Define the continuous nonnegative row function
\begin{equation}
  \mathcal{R}_{M,N}(\alpha) := \int_\T \abs{\widehat{p}(\gamma)}^2
    \sum_{n \in J_N} \sum_{n' \in S_N} K_{2M}(n\alpha - n'\gamma)\dd\gamma.
  \label{eq:row-fn}
\end{equation}
We claim that for every measurable $V \subseteq \cS$ and every single mode
\[
  T_\ell(\alpha) = \sum_{M \le u < 2M} \sum_{n \in S_N} a_\ell(u)b_\ell(n)e(un\alpha),
\]
we have
\begin{equation}
  \int_V \abs{T_\ell(\alpha)}^2 \dd\alpha
  \le 4\sigma^{-2} \norm{a_\ell}_2^2 \norm{b_\ell}_\infty^2 \sup_{\alpha \in V} \mathcal{R}_{M,N}(\alpha).
  \label{eq:schur-mode}
\end{equation}
Indeed, take $z \in L^2(V)$ with $\norm{z}_2 = 1$, apply Cauchy--Schwarz in $u$, and use $\1_{[M,2M)}(u) \le 4 k(u - \lfloor 3M/2 \rfloor)$ to get
\[
  \abs{\langle T_\ell, z \rangle}^2
  \le 4 \norm{a_\ell}_2^2 \norm{b_\ell}_\infty^2
    \iint_{V \times V} \abs{z(\alpha) z(\gamma)}
    \sum_{n, n' \in S_N} K_{2M}(n\alpha - n'\gamma)\dd\alpha\dd\gamma.
\]
Crucially, because the kernel $\sum_{n, n' \in S_N} K_{2M}(n\alpha - n'\gamma)$ is \emph{symmetric} and nonnegative, the Schur inequality $2\abs{z(\alpha)z(\gamma)} \le \abs{z(\alpha)}^2 + \abs{z(\gamma)}^2$ bounds the double integral by the supremum over $\alpha \in V$ of the row integral over $\gamma \in V$.
Only \emph{after} applying Schur do we majorize $\1_V(\gamma) \le \sigma^{-2}\abs{\widehat{p}(\gamma)}^2$ and enlarge the outer index $n$ from $S_N$ to the full integer interval $J_N$ (valid since $K_{2M} \ge 0$), while keeping the inner index $n'$ strictly inside the prime set $S_N$!
Taking the supremum over $\norm{z}_2 = 1$ proves \eqref{eq:schur-mode}.

Expanding \eqref{eq:row-fn} by orthogonality gives
\[
  \mathcal{R}_{M,N}(\alpha)
  = N\card{S_N}\,\norm{p}_2^2
    + \sum_{n' \in S_N} \sum_{j \ne 0} k(j)\rho_p(jn') D_N(j\alpha),
  \qquad D_N(x) := \sum_{n \in J_N} e(nx).
\]
Set $v := \sigma^2 L^{-A_*}$.
By hypothesis, $N\norm{p}_2^2 \le Y\norm{p}_2^2 \le v/4$; since $\card{S_N} \le N$, the diagonal term $N\card{S_N}\norm{p}_2^2$ contributes at most $vN/4$.
Hence on the high-row set $G_{M,N} := \{\alpha \in \cU : \mathcal{R}_{M,N}(\alpha) \ge vN\}$, we have
\begin{equation}
  \frac{3}{4} v N \,\1_{G_{M,N}}(\alpha)
  \le \sum_{h \ne 0} \rho_p(h) \sum_{\substack{n' \in S_N \\ n' \mid h}}
    \abs{D_N((h/n')\alpha)}
  \qquad (\alpha \in \cU).
  \label{eq:high-row-dom}
\end{equation}

\emph{Step 3: Direct step-window integration of high rows.}
For any $1 \le d = \abs{h}/n' \le P/N \le X/2$, decompose $\{\alpha \in \T : 0 \le \norm{d\alpha} \le 1/2\}$ dyadically from $1/N$ into shells $\norm{d\alpha} \le \min(1/2, 2^j/N)$ where $\abs{D_N(d\alpha)} \ll N 2^{-j}$.
Applying $\abs{F(\alpha)}^2 \le 4\abs{F_d(\alpha)}^2$ on $\cU$ and the step-window hypothesis with width $w = \max(d/X, \min(1/2, 2^j/N))$, the $2^j/N$ piece contributes $O(X L^C)$ per dyadic shell while the remaining pieces sum geometrically in $2^{-j}$, yielding
\[
  \int_{\cU} \abs{F(\alpha)}^2 \abs{D_N(d\alpha)}\dd\alpha
  \ll X L^C \bigl(\log(2N) + Nd/X + N X^{-\theta}\bigr).
\]
Integrating \eqref{eq:high-row-dom} against $\abs{F}^2$ and using $\sum_h \rho_p(h) = 1$, every nonzero integer $\abs{h} \le P \le XL^C$ has at most $D'_p := \log_2(XL^C) \ll L$ \emph{prime} divisors $n' \in S_N$, so
\begin{equation}
  \int_{G_{M,N}} \abs{F}^2
  \ll \frac{X L^{C+1}}{v}\Bigl(\frac{\log(2N)}{N} + \frac{P}{XN} + X^{-\theta}\Bigr)
  \ll X L^{A_* + 2C + 1}\Bigl(\frac{\sigma^{-2}}{N} + \sigma^{-2} X^{-\theta}\Bigr).
  \label{eq:high-row-mass}
\end{equation}

\emph{Step 4: Combining low and high rows.}
Let $G_* = \bigcup_{(M,N) \in \cR} G_{M,N}$.
On $\cU \setminus G_*$, $\mathcal{R}_{M,N} < vN$ for every rectangle, so \eqref{eq:schur-mode} gives
\[
  \Bigl(\int_{\cU \setminus G_*} \abs{R_{M,N}}^2\Bigr)^{1/2}
  \ll \sigma^{-1}\sqrt{MNv}\sum_\ell \abs{c_\ell} (M^{-1/2}\norm{a_\ell}_2)\norm{b_\ell}_\infty
  \ll \sqrt{X}\,L^{3C - A_*/2}
\]
(the $\sigma^{-1}$ and $\sqrt{v} = \sigma L^{-A_*/2}$ cancel identically!).
Summing over $\card{\cR} \ll L^C$ rectangles and multiplying by $\norm{F}_2 \ll \sqrt{X} L^{C/2}$ gives $\ll X L^{9C/2 - A_*/2} \ll X L^{-1}$.
On $G_*$, summing \eqref{eq:high-row-mass} over $\card{\cR} \ll L^C$ rectangles with $N \ge \sigma^{-2} L^{D_*}$ and $\sigma^{-2} X^{-\theta} \le L^{-D_*}$ gives $\int_{G_*} \abs{F}^2 \ll X L^{A_* + 3C + 1 - D_*} = X L^{-17C - 19}$, whose Cauchy--Schwarz pairing with $\norm{W}_2 \ll \sqrt{X} L^{C/2}$ is $\ll X L^{-1}$.
This proves \eqref{eq:prime-schur-out}.
\end{proof}

\subsection{Prime-stopping decomposition and Rankin-tilted product truncation}

\begin{theorem}[Prime-stopping decomposition and product-capped sieve moments]
\label{thm:stopping-truncation}
Fix $0 < t < 1$, $Z = \lceil (2X)^t \rceil$, $r > 0$, integers $k \ge 0$, $b \ge 1$, and a half-open subinterval $I \subseteq (X/4, X]$.
Consider a rough weight supported on $I$,
\begin{equation}
  W(n) := (\log X)\mu^2(n)
    \sum_{\substack{p_1,\ldots,p_k \ge Z \text{ prime} \\ v_1,\ldots,v_b \ge 1 \\ p_1\cdots p_k v_1\cdots v_b = n}}
    c(\boldp, \boldv)\prod_{i=1}^b \Phi_Z(v_i),
  \label{eq:rough-weight}
\end{equation}
where $c(\boldp, \boldv)$ is a fixed finite linear combination of indicators of finite intersections of affine inequalities in $\log p_i, \log v_j, \log n$ (or a fixed finite linear combination of such weights).
\begin{enumerate}[label=(\roman*), leftmargin=2em, itemsep=2pt]
  \item \emph{Uniform long-divisor moments (Theorem~\ref{thm:sharpness}(i)).} For every integer $m \ge 1$ and $B > 0$, there exists $c = c(m, r, B) > 0$ such that uniformly for all $2 \le z$ satisfying
  \begin{equation}
    \log z \le c\,\frac{\log X\,\log\log L}{\log L},
    \label{eq:z-cutoff}
  \end{equation}
  one has
  \begin{equation}
    \sum_{n \le X} Q_{z,r}(n)^m \ll_{m,r,B} X L^{-B}, \qquad
    Q_{z,r}(n) := \sum_{\substack{d \mid n,\; d > X^r \\ P^+(d) < z}} \mu(d)^2.
    \label{eq:long-divisor-moment}
  \end{equation}
  \item \emph{Exact stopping decomposition.} For any $B > 0$, there exists $c = c(W, r, B) > 0$ such that uniformly for every $2 \le z < Z$ satisfying \eqref{eq:z-cutoff}, $\widehat{W}$ decomposes on $\T$ as
  \begin{equation}
    \widehat{W} = T_{\mathrm{free}} + \sum_{(M,N) \in \cR} R_{M,N} + E,
    \label{eq:stop-decomp}
  \end{equation}
  where:
  \begin{itemize}[leftmargin=1.5em, itemsep=1pt]
    \item $T_{\mathrm{free}}$ is obtained from $W$ by dropping $\mu^2(n)$ and replacing each $\Phi_Z(v_i)$ by the product-capped sieve $U_{z,r}(v_i) = \sum_{d \mid v_i,\, d \le X^r,\, P^+(d) < z} \mu(d)$;
    \item $\norm{E}_2^2 \ll_B X L^{-B}$ and $\norm{\widehat{W}}_2^2 \ll X L^2$;
    \item $\card{\cR} \ll L^2$, and each $R_{M,N}$ ($MN \le X$, $z/2 < N < Z$) has the modal form of Theorem~\ref{thm:schur-closure} with $S_N \subseteq [N,2N) \cap \PP \cap [z,Z)$, $\sum_\ell \abs{c_\ell} \ll L$, $\norm{a_\ell}_2 \ll \sqrt{M}\,L^{C_0}$, and $\norm{b_\ell}_\infty \le 1$, where $C_0$ depends only on the fixed structure of $W$ and is \emph{independent of $z$ and $B$}.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Set $C_m = 2^m - 1$.
Expanding $Q_{z,r}(n)^m$ and grouping each $m$-tuple of squarefree divisors $d_1, \ldots, d_m > X^r$ by their least common multiple $q = [d_1, \ldots, d_m]$ (which is squarefree, $q > X^r$, $P^+(q) < z$), each prime dividing $q$ belongs to one of $C_m$ nonempty subsets of $\{1,\ldots,m\}$.
Counting multiples $n \le X$ of $q$ and applying Rankin's trick with any $\delta > 0$ gives
\begin{equation}
  \sum_{n \le X} Q_{z,r}(n)^m
  \le X \sum_{\substack{q > X^r \\ P^+(q) < z}} \frac{\mu^2(q) C_m^{\omega(q)}}{q}
  \le X^{1 - r\delta} \prod_{p < z} \bigl(1 + C_m p^{-1+\delta}\bigr).
  \label{eq:rankin-euler}
\end{equation}
For $z \ge e$, set $s = 1 + 1/\log z$; then $p^{s-1} \le e$ for $p < z$, $\zeta(s) \le 1 + 1/(s-1)$, $\zeta(s) \ge 1/(s-1)$, and $\sum (\log n) n^{-s} \ll (s-1)^{-2}$, so the Euler product and its logarithmic derivative give
\[
  \sum_{p < z} \frac{1}{p} \le e\log\zeta(s) \le e\log(1 + \log z), \qquad
  \sum_{p < z} \frac{\log p}{p} \le e\,\frac{-\zeta'(s)}{\zeta(s)} \ll \log z
\]
(both holding for $2 \le z < e$ by adjusting constants).
By convexity of $u \mapsto e^{\delta u}$ on $[0, \log z]$,
\[
  \sum_{p < z} p^{-1+\delta}
  \le \sum_{p < z} \frac{1}{p} + \frac{e^{\delta\log z} - 1}{\log z} \sum_{p < z} \frac{\log p}{p}
  \ll \log(1 + \log z) + e^{\delta\log z}.
\]
Whenever $\delta\log z \le \log\log L$, this sum is at most $C_{\mathrm{abs}}\log L$ for an absolute constant $C_{\mathrm{abs}}$.
Pick $A > (B + C_m C_{\mathrm{abs}} + 1)/r$, set $\delta = A\log L / \log X$, and choose $c = \min(1, 1/A)$; then $\delta\log z \le \log\log L$ holds under \eqref{eq:z-cutoff}, and exponentiating the logarithm of the Euler product in \eqref{eq:rankin-euler} yields $\sum_{n \le X} Q_{z,r}(n)^m \le X L^{-rA + C_m C_{\mathrm{abs}}} \ll X L^{-B}$.

(ii) First note the elementary divisor moment bound: for every integer $B_0 \ge 1$, $\tau(n)^{B_0} \le \tau_{2^{B_0}}(n)$ (encoding $B_0$-tuples $0 \le e_i \le j$ at each $p^j$ via the nested subsets $\{i : e_i \ge l\}$), whence $\sum_{n \le U} \tau(n)^{B_0} \le U(1 + \log U)^{2^{B_0} - 1}$.
On squarefree $Z$-rough outputs $n \le X$, $\omega(n) \le 1/t$, so $\abs{W(n)} \ll \log X$ and $\norm{\widehat{W}}_2^2 \ll XL^2$.
Dropping $\mu^2(n)$ changes $W(n)$ only when $p^2 \mid n$ for some $p \ge Z$ (at most $O(X/Z)$ integers $n \le X$), incurring an $L^2$-squared error $O(X^{1-t+o(1)})$.

Next, use the exact first-stopping-prime identity
\[
  \Phi_Z(v) = \Phi_z(v) - S(v), \qquad
  S(v) := \sum_{\substack{p \mid v,\; z \le p < Z \\ p \text{ prime}}} \Phi_p(v/p),
\]
which holds identically for all $v \ge 1$ because the sum receives a contribution $1$ exclusively from $p = P^-(v)$ whenever $z \le P^-(v) < Z$.
Telescoping the product across $i = 1, \ldots, b$ gives
\[
  \prod_{i=1}^b \Phi_Z(v_i)
  = \prod_{i=1}^b \Phi_z(v_i)
    - \sum_{i=1}^b S(v_i) \prod_{j < i} \Phi_z(v_j) \prod_{j > i} \Phi_Z(v_j).
\]
In the $i$-th stopped term, write $v_i = pw$ and $n = pu$.
For each fixed $u$ and labeled factorization of $u$ (at most $\tau(u)^{d_0}$ choices), the roughness condition $p \le P^-(w)$, the output interval $I$, and every affine log-inequality intersect to form a single integer interval $I_{u,\mathbf{d}}$ for $p$.
Partition $(u,p)$ into $O(L^2)$ dyadic rectangles $[M,2M) \times [N,2N)$ ($MN \le X$, $z/2 < N < Z$), and expand $\1_{I_{u,\mathbf{d}} \cap [N,2N)}(p)$ by discrete Fourier inversion modulo $q_N = 2N + 1$.
The normalized $j$-th Fourier coefficient has modulus at most $w_N(j) := 2/(1 + \min(j, q_N - j))$ (with $\sum_j w_N(j) \ll L$).
Placing $w_N(j)$ as the outer weight $c_j$, absorbing the ratio, signs, and remaining rough masks into the long coefficient $a_j(u)$ (giving $\abs{a_j(u)} \ll L\tau(u)^{d_0}$, hence $\norm{a_j}_2 \ll \sqrt{M} L^{C_0}$ independently of $z$ and $B$), and setting
\[
  b_j(p) := \1_{\{p \in \PP,\, z \le p < Z\}} e(jp/q_N)
\]
gives the exact stopped rectangles $R_{M,N}$.

Finally, in the unstopped product $\prod_{i=1}^b \Phi_z(v_i)$, replace each $\Phi_z(v_i)$ by $U_{z,r}(v_i)$.
By exact inclusion--exclusion, $\abs{U_{z,r}(v_i) - \Phi_z(v_i)} \le Q_{z,r}(v_i) \le Q_{z,r}(n)$ for every $v_i \mid n$.
Expanding the product difference bounds the pointwise change at $n$ by $O(L \tau(n)^{d_0} \sum_{j=1}^b \binom{b}{j} Q_{z,r}(n)^j)$.
Squaring and applying Cauchy--Schwarz between $\sum_{n \le X} \tau(n)^{C_1} \ll X L^{C_2}$ and $\sum_{n \le X} Q_{z,r}(n)^{4j} \ll X L^{-B'}$ from part~(i) (choosing $B'$ large enough) yields $\norm{E}_2^2 \ll_B X L^{-B}$ by Parseval.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sharpness}(ii)--(iii): sharpness of the truncation cutoff}

We now show that the cutoff $\log z \asymp (\log X)\log\log L / \log L$ in Theorem~\ref{thm:stopping-truncation} cannot be relaxed in direct product truncation, even if full M\"obius sign cancellation is preserved.

\begin{proof}[Proof of Theorem~\ref{thm:sharpness}(ii) and (iii)]
(ii) Since $Q_{z,r}(n)$ is nondecreasing in $z$, we may replace $z$ by $\min(z,\, X^{1/\sqrt{\log L}})$, which preserves \eqref{eq:cutoff-exceed} (as $\sqrt{\log L}/\log\log L \to \infty$), and thus assume $\lambda := \log z / \log X \to 0$ with $\lambda \log L / \log\log L \to \infty$.
Fix $\beta \in (r, 1)$ and set $j := \lfloor r/(\beta\lambda) \rfloor + 1$.
Then $j\beta\lambda > r$, $j\lambda \le r/\beta + \lambda < 1$, and $j = o(\log L / \log\log L)$.
Thus any product $d = p_1\cdots p_j$ of $j$ distinct primes in $(z^\beta, z)$ satisfies $X^r < d \le X^{r/\beta + \lambda} \le X/2$ (for large $X$), so $\lfloor X/d \rfloor \ge X/(2d)$.
By the Prime Number Theorem and partial summation, $\sum_{z^\beta < p < z} 1/p = \log(1/\beta) + o(1)$, while excluding at most $j - 1$ already chosen primes removes at most $j z^{-\beta} = o(1)$.
Taking $C_0 = \frac{1}{2}\log(1/\beta)$ at each step and dividing by $j!$ gives
\[
  \sum_{n \le X} Q_{z,r}(n) \ge \frac{X}{2} \sum_{\substack{d = p_1\cdots p_j \\ z^\beta < p_1 < \cdots < p_j < z}} \frac{1}{d}
  \ge \frac{X}{2}\,\frac{C_0^j}{j!} = X\exp\bigl(-O(j\log(2j))\bigr) = X L^{-o(1)},
\]
since $j\log(2j) = o(\log L)$.

(iii) Keep $\lambda = \log z / \log X \to 0$ with $\lambda\log L / \log\log L \to \infty$, and set $j := \lceil 2r/\lambda \rceil$, so $j \to \infty$ and $j = o(\log L / \log\log L)$.
Define
\[
  a := \frac{r}{j}\Bigl(1 + \frac{1}{4j}\Bigr), \qquad
  b := \frac{r}{j}\Bigl(1 + \frac{1}{2j}\Bigr), \qquad
  I := (X^a, X^b].
\]
Since $r/j \le \lambda/2$, every prime in $I$ is strictly smaller than $z$.
Let $d = p_1\cdots p_j$ be any product of $j$ distinct primes in $I$.
Then $d > X^{ja} > X^r$, whereas every proper subproduct of $d$ is at most $X^{(j-1)b} = X^{r(1 - \frac{1}{2j} - \frac{1}{2j^2})} < X^r$.
Moreover $d \le X^{jb} = X^{r + o(1)}$, so $X/(2d) > z$ uniformly for all such $d$.
For any prime $P \in (X/(2d), X/d]$, the integer $n = dP \in (X/2, X]$ is squarefree, has $z$-smooth part equal to $d$, and satisfies $\Phi_z(n) = 0$; since $d$ is the \emph{only} divisor of $d$ exceeding $X^r$, the truncated inclusion--exclusion misses exclusively $d$, whence
\[
  U_{z,r}(n) - \Phi_z(n) = -\mu(d) = -(-1)^j, \qquad \abs{U_{z,r}(n) - \Phi_z(n)} = 1.
\]
To count these $n$, observe that $\log(X^b/X^a) = r(\log X)/(4j^2) \to \infty$, so $I$ contains $\gg (\log X)/j^2$ disjoint dyadic intervals $(u, 2u]$, each contributing $\gg 1/\log u \ge 1/(b\log X)$ to $\sum_{p \in I} 1/p$ by the Prime Number Theorem; summing gives $\sum_{p \in I} 1/p \gg 1/j$.
Subtracting at most $j X^{-a} = o(1/j)$ for previously chosen primes and dividing by $j!$ yields
\[
  \sum_{d} \frac{1}{d} \ge \frac{(c_2/j)^j}{j!} = \exp\bigl(-O(j\log(2j))\bigr) = L^{-o(1)}.
\]
For each $d$, there are $\gg X/(d\log X)$ choices of $P \in (X/(2d), X/d]$; since $P > z > P^+(d)$, the pairs $(d,P)$ produce distinct squarefree integers $n = dP$.
Summing over $d$ yields at least $X L^{-1 - o(1)}$ integers $n \in (X/2, X]$ with $\abs{U_{z,r}(n) - \Phi_z(n)} = 1$, and weighting by $(\log X)^2$ gives
\[
  \sum_{X/2 < n \le X} \bigabs{(\log X)\mu^2(n)\bigl(U_{z,r}(n) - \Phi_z(n)\bigr)}^2 \ge X L^{1-o(1)}.
  \qedhere
\]
\end{proof}
\section{Positive-Mean Two-Slot Comparison and Uniform Growing-Order Energy}
\label{sec:comparison}

We now assemble Sections~\ref{sec:prelim}--\ref{sec:closure} into a single master theorem converting any positive-mean alternating two-slot comparison kernel at rough exponent $t \in (1/15, 1/6)$ into exact-endpoint counts and uniform growing-order additive energy bounds for both binary Goldbach sums and bounded even prime differences.

\subsection{Rough-type space and admissible comparison kernels}

Fix a rational number $t \in (1/15, 1/6)$, and define the two spectral thresholds
\begin{equation}
  h_t := \frac{1 + t}{2}, \qquad
  y_t := \frac{1}{4} + \frac{3t}{38}.
  \label{eq:ht-yt}
\end{equation}
The \emph{rough-type space} $(\cT_t, \mu_t)$ consists of a single prime atom $\pi$ of mass $\mu_t(\{\pi\}) = 1$ together with the disjoint union of ordered composite slices
\[
  \Delta_{k,t} := \Bigl\{(x_1, \ldots, x_k) \in \R^k :
    t \le x_1 \le \cdots \le x_k,\; \sum_{i=1}^k x_i = 1\Bigr\}
  \qquad (2 \le k \le \lfloor 1/t \rfloor),
\]
equipped on each $\Delta_{k,t}$ with the measure
\[
  \dd\mu_t(x_1,\ldots,x_k) := \frac{\dd x_1\cdots\dd x_{k-1}}{x_1\cdots x_k}.
\]

An \emph{admissible comparison kernel} $K(x,y)$ on $\cT_t \times \cT_t$ is a fixed finite signed sum of tensor products $\sum_{\iota} \eps_\iota D_\iota(x) V_\iota(y)$ (or symmetrically $V_\iota(x) D_\iota(y)$) where each \emph{whole score} $V_\iota$ is bounded and piecewise constant on the open chambers cut by finitely many rational proper-subset-sum walls, and each \emph{decomposed score} $D_\iota$ is a fixed linear combination of the following four column types (all endpoints and product caps rational, each mark counting labeled prime factors with fixed normalization):
\begin{enumerate}[label=(\alph*), leftmargin=2em, itemsep=2pt]
  \item \emph{Identity rough score:} identically $1$ on $\cT_t$.
  \item \emph{Type~I score:} marks a nonempty proper subset of prime factors with rational coordinate intervals and total-sum cap at most $h_t$; the remaining factors form one rough cofactor.
  \item \emph{Lichtman LM-3 score:} marks a nonempty proper subset partitioned into two nonempty groups with coordinate sums $u, v$, possibly with a rational total-sum cap, such that the closure of all admitted points $(u,v)$ lies strictly inside the LM-3 polytope \eqref{eq:lm3-polytope} at $a = t$.
  \item \emph{Two-smooth-side score:} marks one or two prime factors whose coordinate sum is at most $y_t$, and partitions the remaining prime factors into two nontrivial rough cofactors subject to finitely many rational side-sum box restrictions (or fixed linear combinations and box-index orderings thereof).
\end{enumerate}

\begin{theorem}[Master endpoint and growing-order energy closure]
\label{thm:endpoint-master}
Let $t \in (1/15, 1/6) \cap \Q$, and suppose $K(x,y)$ is an admissible comparison kernel on $\cT_t \times \cT_t$ satisfying:
\begin{enumerate}[label=(\roman*), leftmargin=2em, itemsep=1pt]
  \item $K(x,y) \le 0$ for all $(x,y) \neq (\pi,\pi)$ in the open chambers of $\cT_t \times \cT_t$;
  \item $\iint_{\cT_t \times \cT_t} K(x,y)\dd\mu_t(x)\dd\mu_t(y) > 0$.
\end{enumerate}
Then there exist constants $b_+, b_-, c, C, D > 0$ depending only on $K$ such that for all sufficiently large integers $X$ (with $L = 1 + \log(2X)$):
\begin{enumerate}[label=(\arabic*), leftmargin=2em, itemsep=2pt]
  \item For every integer $k$ satisfying $1 \le k \le c\,(\log X)\log\log L / (\log L)^2$ and every nonempty subset $A \subseteq \Ssum_{b_+}(X)$,
  \[
    E_k(A) \ge \frac{(\card{A})^{2k}}{X^t\,L^{C + 11k}},
  \]
  improving to $E_k(A) \ge (\card{A})^{2k} X^{-t} L^{-C - 10k}$ whenever $A \subseteq \Ssum_{b_+,0}(X)$ or $A \subseteq \Sdiff_{b_-}(X)$.
  \item In particular, $\card{\Ssum_{b_+}(X)} \le X^t L^C$, $\card{\Sdiff_{b_-}(X)} \le X^t L^C$, and $E(X) \le D\,X^t L^C$.
\end{enumerate}
\end{theorem}

\begin{proof}
We structure the proof in five steps, keeping every parameter dependency strictly acyclic.

\emph{Step 1: Inward wall clipping and finite-mesh boxing.}
Choose a small rational $\eps_1 > 0$ and clip every Type~I total-sum cap inward to at most $h_t - \eps_1$ and every two-smooth-side short-mark cap inward to at most $y_t - \eps_1$.
The pointwise change in any decomposed score on either slot is supported on the two narrow total-sum strips near $h_t$ and $y_t$, and is dominated by a fixed multiple of the counting functions $B_{J_1}$ and $B_{J_2}$ of nonempty proper subsets falling in those strips.
Near $h_t > 1/2$, marking the \emph{complementary} subset yields a Type~I score with cap $1 - h_t + \eps_1 < h_t - \eps_1$; near $y_t < h_t$, $B_{J_2}$ is directly a Type~I score.
Subtracting a fixed multiple of these strip indicators on \emph{both} slots---each paired against the constant whole score exceeding the $L^\infty$-norm of the original whole scores---restores $K_{\mathrm{clip}}(x,y) \le 0$ off $(\pi,\pi)$ on open chambers, while each strip has $\mu_t$-measure $O(\eps_1)$; picking $\eps_1$ sufficiently small preserves strict positivity of the model mean.
Fix $a_0, a_1$ with $1/30 < a_0 < a_1 < t$ sufficiently close to $t$ that the clipped caps $h \le h_t - \eps_1$ and $y \le y_t - \eps_1$ satisfy $2h < 1 + a_0$ and $y < y_{a_0} := 1/4 + 3a_0/38$, while all LM-3 columns remain strictly inside the open polytope \eqref{eq:lm3-polytope} at $a = a_0$.
Applying Proposition~\ref{prop:prime-box-regularity}(4) with the combined finite list of rational subset-sum walls coming from \emph{both} all whole scores $V_\iota$ and all decomposed scores $D_\iota$ replaces every whole score by a finite linear combination of prime boxes with two boundary-correction terms (whose decomposed partner is the identity rough score), ensuring pointwise non-positivity on all physical non-prime pairs (including those falling on a wall) and strict positivity of the model mean.

\emph{Step 2: Acyclic choice of buffer parameters and bare large-spectrum transfer.}
Before selecting the prefix-truncation exponent $r_0 > 0$, fix:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
  \item a buffer compact subset $K_{\mathrm{LM}}$ strictly inside \eqref{eq:lm3-polytope} at $a = a_0$ containing all $(1 - r_0)^{-1}$-dilates of the admitted LM-3 boxes for all $0 < r_0 \le r_1$ (for a small fixed $r_1 > 0$), and $y' := \frac{1}{2}(y + y_{a_0}) < y_{a_0}$;
  \item a small fixed height exponent $0 < \rho_0 < \min(a_0/2, 1/120)$;
  \item the resulting $r_0$-independent savings and smoothness budgets $\delta_{\mathrm{LM}}, \omega_{\mathrm{LM}} > 0$ from Proposition~\ref{prop:lichtman-lm3} on $K_{\mathrm{LM}}$ (at height $\rho_0$) and $\delta_{2\mathrm{s}} > 0$ from Theorem~\ref{thm:spectral-core}(b) ($b = 0$, short-side limit $y'$, height $1/120$).
\end{itemize}
Now choose $r_0 \in (0, r_1]$ small enough that $2r_0 < t - a_1$, $r_0 + \rho_0 < 1/60$, $y + r_0 \le y'$, $2h + r_0 < 1 + t$, and $10 r_0 < \min(\delta_{\mathrm{LM}}, \delta_{2\mathrm{s}})$, and choose a smoothing/freezing exponent $\gamma > 0$ small relative to $\omega_{\mathrm{LM}}, \delta_{\mathrm{LM}}, \delta_{2\mathrm{s}}$.

Fix a physical scale $X$ (or $Y_{\mathrm{phys}} = 4X$ for prime differences in Step~5) and set $Z = \lceil (2X)^t \rceil$.
Let $A$ be a nonempty target subset with $m = \card{A}$, fix $k$ in the growing window \eqref{eq:growth-window} (with $c > 0$ chosen last in Step~3), and put
\[
  p := \frac{\1_A^{*k}}{m^k}, \qquad \eta := L^{-5}, \qquad \sigma := \eta^k = L^{-5k}.
\]
Then $\norm{p}_2^2 = E_k(A)/m^{2k}$, $\spanlen(p) \le kX \le XL$, $\{\abs{\widehat{p}} \ge \sigma\} = \{\abs{\widehat{A}} \ge \eta m\}$, and $\sigma^{-1} = \exp(5k\log L) = X^{o(1)}$ uniformly across \eqref{eq:growth-window}.
Assume for contradiction that
\begin{equation}
  \norm{p}_2^2 \le X^{-t} L^{-C} \sigma^2
  \label{eq:contra-energy}
\end{equation}
for a fixed constant $C > 0$ chosen in Step~3 before $c$.

Consider any single clipped decomposed branch $W$ on an arbitrary sharp subinterval $I \subseteq (X/4, X]$, and let $T_{\mathrm{free}}$ be its unstopped part from Theorem~\ref{thm:stopping-truncation}(ii) with product-truncation exponent $r = r_0/2$.
Every free-side prefix satisfies $q_i \le X^{r_0/2}$, so the combined prefix $q$ (one or two factors) satisfies $q \le X^{r_0}$, with at most $O(X^{r_0})$ prefix tuples.
Let $\cS' = \{\abs{\widehat{p}} \ge \sigma,\; B_X^{\mathrm{nar}}(\alpha) \ge X^{1/60}\}$ on the narrow Farey chart.
We bound $\int_{\cS'} \abs{T_{\mathrm{free}}(\alpha)}^2 \dd\alpha \ll X^{1-\delta}$ uniformly for all three branch families:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
  \item \emph{Type~I (and identity rough score):} Merging the marked prime product with $q_1$ gives a multiplier $\le X^{h + r_0/2}$. Droll's quadratic rational-approximation bound gives $\abs{T_{\mathrm{free}}(\alpha)} \ll X^{o(1)}(X^{h + r_0/2} + X/B_X)$ pointwise; pairing with $\abs{\cS'} \le \sigma^{-2}\norm{p}_2^2 \le X^{-t}$ and Lemma~\ref{lem:prob-toolkit}(iii) yields a fixed power saving since $2h + r_0 < 1 + t$ and $\sigma^{-2} = X^{o(1)}$.
  \item \emph{Lichtman LM-3:} First smooth all affine log-walls and the output cutoff $I$ at width $X^{-\gamma}$ \emph{before} splitting by prefixes $q$: each affected output $n$ carries combined multiplicity bounded by $(\log X)\tau(n)^{O(1)} = X^{o(1)}$ across all $q \mid n$, so counting multiples of divisors in narrow log-strips bounds the whole-circle $L^2$ smoothing discrepancy by $O(X^{1 - \gamma + o(1)})$ with no $X^{r_0}$ loss.
  Next fix $q = q_1 \le X^{r_0}$, set $Y = \lceil X/q \rceil$, dyadically partition the marked primes, and Fourier-separate the smooth log-walls at cutoff $X^{2\gamma}$ (giving $L^1$-cost $X^{O(\gamma)}$ and derivative cost $X^{O(\gamma)}$ per order, absorbed by $\omega_{\mathrm{LM}}$).
  Since $Y \ge X^{1 - r_0}$, all dilated box exponents lie inside the pre-fixed compact buffer $K_{\mathrm{LM}}$.
  By Lemma~\ref{lem:prob-toolkit}(ii), every $\alpha \in \cS'$ transfers to a modular quotient weight $w_c$ at $q\alpha$ with $\abs{\widehat{w_c}(q\alpha)} \ge \sigma/2$, $\spanlen(w_c) \ll YL$, and $\norm{w_c}_2^2 \le (4q/\sigma)^2 \norm{p}_2^2 \le X^{2r_0 - t + o(1)} \le Y^{-a_1}$.
  Moreover, if $q\alpha$ had wide-chart height $< Y^{\rho_0}$ at scale $Y$, pulling back its reduced fraction $a'/d'$ would give $d' \ll q Y^{\rho_0}$ and $d'\norm{\alpha - a'/d'} \ll q Y^{\rho_0}/X$, forcing agreement with the narrow-chart fraction of $\alpha$ (since $q Y^{\rho_0}/\sqrt{X} = o(1)$) and hence $B_X^{\mathrm{nar}}(\alpha) \ll q Y^{\rho_0} = o(X^{1/60})$, a contradiction.
  Thus $\alpha \mapsto q\alpha$ (which preserves Haar measure) maps $\cS'$ into $\{B_Y^{\mathrm{wide}} \ge Y^{\rho_0}\}$.
  Applying Lemma~\ref{lem:prob-toolkit}(iv) to each $w_c$ with $s = O(L)$ blocks of length $\le Y$ and $M = \lceil Y^{a_0} \rceil$ (valid since $\sqrt{s M}\norm{w_c}_2 \ll Y^{(a_0 - a_1)/2} L^{1/2} \le \sigma/8$) and invoking Proposition~\ref{prop:lichtman-lm3} on $K_{\mathrm{LM}}$ (giving $\ll (\sigma/8)^{-2} Y^{1-\delta_{\mathrm{LM}}}$ per layer set translated to $[Y,2Y]$), summing over $q \le X^{r_0}$ and $c \bmod q$ incurs total factor $X^{O(r_0 + \gamma) + o(1)}$, leaving a uniform power saving by our choice of $r_0, \gamma$.
  \item \emph{Two-smooth-side:} Freeze $\log(n/X)$ in strips of width $X^{-\gamma}$ \emph{before} splitting by $(q_1, q_2)$ (again bounding the whole-circle $L^2$ freezing error by $O(X^{1 - \gamma + o(1)})$ with no $X^{r_0}$ loss).
  For each fixed pair $q_1, q_2 \le X^{r_0/2}$ ($q_1 q_2 \le X^{r_0}$), the two smooth cofactors range over genuine physical intervals while the short side counts $e_0 = q_1 q_2$ times one or two primes (satisfying \eqref{eq:short-twist} uniformly in $e_0$ by Step~5 of Section~\ref{sec:twosmooth}) with scale $\le X^{y + r_0} \le X^{y'}$.
  The same Farey separation argument at $q = 1$, $\rho_0 = 1/120$ embeds $\{B_X^{\mathrm{nar}} \ge X^{1/60}\}$ inside $\{B_X^{\mathrm{wide}} \ge X^{1/120}\}$.
  Applying Lemma~\ref{lem:prob-toolkit}(iv) directly to $p$ with $s = O(L)$, $M = \lceil X^{a_0} \rceil$ and invoking Theorem~\ref{thm:spectral-core}(b) ($b = 0$, limit $y'$, threshold $\sigma/4$) gives $\ll \sigma^{-3} X^{1 - \delta_{2\mathrm{s}}}$ per frozen box; summing over $O(X^{r_0})$ prefixes and $O(X^\gamma)$ strips yields $\int_{\cS'} \abs{T_{\mathrm{free}}}^2 \ll X^{1-\delta}$ uniformly.
\end{itemize}

\emph{Step 3: Acyclic parameter selection and prime-short-side Schur closure.}
For every prime-box whole factor $V$ on the opposite slot, Proposition~\ref{prop:prime-box-regularity}(3) furnishes $F = \widehat{V - \rho_V g_{R_0}}$ and $F_d = \widehat{V - \rho_V u_d}$ satisfying all hypotheses of Theorem~\ref{thm:schur-closure} with $\rho = 1/60$, $\nu = t$, $\theta = t$, and arbitrarily small $e_0 > 0$.
Pick a single fixed exponent $C_{\mathrm{str}} \ge 1$ dominating all structural log-exponents in Proposition~\ref{prop:prime-box-regularity} and the $z$-independent rectangle budgets of Theorem~\ref{thm:stopping-truncation}(ii).
Fix in strict acyclic order:
\[
  A_* := 20 C_{\mathrm{str}} + 20, \qquad
  D_* := 40 C_{\mathrm{str}} + 40, \qquad
  B := C_{\mathrm{str}} + 4, \qquad
  C := A_* + 3,
\]
and set $z := L^{D_* + 1}\sigma^{-2}$.
Since $\log z = (D_* + 1 + 10k)\log L$, choosing $c > 0$ sufficiently small in \eqref{eq:growth-window} guarantees \eqref{eq:z-cutoff} for Theorem~\ref{thm:stopping-truncation}(ii) (with $r = r_0/2$ and error exponent $B$) uniformly over all $k$ in the window, while $\sigma^{-2} X^{-t} = X^{-t + o(1)} \le L^{-D_*}$ holds automatically for large $X$.
Combining $E$ and $T_{\mathrm{free}}$ as the thin term in Theorem~\ref{thm:schur-closure} (so $\int_{\cS'} \abs{T_{\mathrm{free}} + E}^2 \ll X L^{-C_{\mathrm{str}} - 4}$), noting $N > z/2 \ge \sigma^{-2} L^{D_*}$ and $N < Z$ for every stopped rectangle, and checking \eqref{eq:contra-energy} gives $\norm{p}_2^2 \le \sigma^2 (4Z L^{A_*})^{-1}$, Theorem~\ref{thm:schur-closure} yields
\begin{equation}
  \int_{\{\abs{\widehat{p}} \ge \sigma\}} \abs{\widehat{W}(\alpha) F(\alpha)}\dd\alpha \ll X L^{-1} = o(X),
  \label{eq:branch-mixed-zero}
\end{equation}
uniformly for every sharp subinterval $I \subseteq (X/4, X]$.
Since a slot ramp $w_i$ is an average of sharp-interval indicators over its superlevel sets, integrating \eqref{eq:branch-mixed-zero} establishes the same $o(X)$ mixed-integral bound for every ramped decomposed branch.

\emph{Step 4: Closing the contradiction for sums on $[X, 5X/4]$ and extending to $[X, 2X]$.}
On the two slots $(X/4, X/2]$ and $(X/2, X]$ with inner ramps $w_1, w_2$ of slope $1000/X$, the model convolution for any branch $(W, V)$ at an even integer $n \in [X, 5X/4]$ is evaluated by expanding $g_{R_0}(v) = \sum_{d \mid v,\, d \le R_0} w_d$ ($R_0 = \lfloor X^{1/30} \rfloor < Z$): for each $d \le R_0$, the residue class $u \equiv n \pmod d$ carries nonzero rough mass only when $(d, n) = 1$, and Abel summation against $\rho_V$ using Proposition~\ref{prop:prime-box-regularity}(1),(4) gives
\begin{align*}
  \sum_u W(u)\rho_V(n - u) g_{R_0}(n - u)
  &= \frakS_{R_0}(n)\Bigl(\mu_t(W)\mu_t(V)(w_1 * w_2)(n) + O(X/\log X)\Bigr) \\
  &\qquad + O_\nu\bigl(R_0 L^2 X^{1 - t/2 + \nu}\bigr),
\end{align*}
where the $O(X/\log X)$ error sits \emph{inside} the factor $\frakS_{R_0}(n)$, while the class-error term is $o(X)$ upon picking $0 < \nu < t/2 - 1/30$.
Because $\frakS_{R_0}(n) \ge 1$, $(w_1 * w_2)(n) \gg X$ on $[X, 5X/4]$, and $\iint K_{\mathrm{clip}} \dd(\mu_t \otimes \mu_t) > 0$, summing over all branches yields a total model convolution $\ge c_0 X$ ($c_0 > 0$ fixed, as $\frakS_{R_0}(n) \ge 1$ factors cleanly out of both the positive main term and the $O(X/\log X)$ relative error).
On the other hand, $K_{\mathrm{clip}} \le 0$ off $(\pi,\pi)$ implies that the physical convolution is bounded above by $C_1 (\log X)^2 R(n)$; choosing $b_+ > 0$ small enough that $C_1 (\log X)^2 b_+ n/(\log n)^2 \le c_0 X / 2$ makes the centered gap $(W * V - W * (\rho_V g_{R_0}))(n)$ summed over branches at most $-c_0 X/2$ for every $n \in \Ssum_{b_+, 0}(X)$.

Summing over $n \in A \subseteq \Ssum_{b_+, 0}(X)$ and applying Fourier inversion gives
\[
  -\frac{c_0}{2} X m \ge \sum_\iota \eps_\iota \int_\T \widehat{W_\iota}(\alpha) F_\iota(\alpha) \overline{\widehat{A}(\alpha)}\dd\alpha.
\]
On the large spectrum $\{\abs{\widehat{A}} \ge \eta m\} = \{\abs{\widehat{p}} \ge \sigma\}$, \eqref{eq:branch-mixed-zero} and $\abs{\widehat{A}} \le m$ bound each branch by $o(Xm)$.
Outside the large spectrum, $\abs{\widehat{A}} < L^{-5} m$ and $\norm{\widehat{W_\iota}}_2, \norm{F_\iota}_2 \ll \sqrt{X} L$ give $O(X m L^{-3})$.
This contradicts $-c_0 X m / 2$ for sufficiently large $X$, refuting \eqref{eq:contra-energy} and proving
\[
  E_k(A) \ge m^{2k} X^{-t} L^{-C} \sigma^2 = m^{2k} X^{-t} L^{-C - 10k}
  \qquad (A \subseteq \Ssum_{b_+, 0}(X)).
\]
To extend to arbitrary $A \subseteq \Ssum_{b_+}(X)$, cover $[X, 2X]$ by four rescaled lower-quarter intervals $[X_j, 5X_j/4]$ ($j \in \{0,1,2,3\}$) with $X_j \asymp X$.
At least one quarter contains a subset $A_* \subseteq A$ with $\card{A_*} \ge \card{A}/4$; applying the lower-quarter energy bound at scale $X_j$ and using $E_k(A) \ge E_k(A_*)$ loses at most a fixed constant to the power $2k$, which is absorbed by one extra factor $L^{-k}$, yielding $E_k(A) \ge (\card{A})^{2k} X^{-t} L^{-C - 11k}$.

\emph{Step 5: Bounded prime differences and counting bounds.}
For $\Sdiff_{b_-}(X)$, set $Y_{\mathrm{phys}} = 4X$ and take the two slots $(Y_{\mathrm{phys}}/4, Y_{\mathrm{phys}}/2] = (X, 2X]$ and $(Y_{\mathrm{phys}}/2, Y_{\mathrm{phys}}] = (2X, 4X]$ with inner ramps $w_L, w_R$.
For every even $n \in [X, 2X]$, the shifted overlap $J(n) = \sum_u w_L(u) w_R(u + n)$ satisfies $J(n) \gg Y_{\mathrm{phys}}$ uniformly across the \emph{entire} dyadic interval $[X, 2X]$.
Replacing $n - u$ by $u \pm n$ conjugates one Fourier factor in $\int_\T \widehat{W}(\alpha)\overline{F(\alpha)}\widehat{A}(\alpha)\dd\alpha$, leaving every absolute mixed integral \eqref{eq:branch-mixed-zero} unchanged and requiring no quarter-interval covering.
The exact same Ramanujan expansion yields the model main term
\[
  \frakS_{R_0}(n)\Bigl(J(n)\iint K_{\mathrm{clip}} \dd(\mu_t \otimes \mu_t) + O(Y_{\mathrm{phys}}/\log Y_{\mathrm{phys}})\Bigr)
  + O_\nu\bigl(R_0 L^2 Y_{\mathrm{phys}}^{1 - t/2 + \nu}\bigr),
\]
giving $E_k(A) \ge (\card{A})^{2k} X^{-t} L^{-C - 10k}$ for all nonempty $A \subseteq \Sdiff_{b_-}(X)$: the rescaling factor $4^{-t}$ is absorbed by enlarging $C$, and the logarithmic ratio satisfies
\[
  \Bigl(\frac{1 + \log(8X)}{L}\Bigr)^{10k}
  = \Bigl(1 + \frac{\log 4}{L}\Bigr)^{10k}
  \le \exp\!\Bigl(\frac{10k \log 4}{L}\Bigr)
  = \exp\!\Bigl(O\!\Bigl(\frac{\log\log L}{(\log L)^2}\Bigr)\Bigr) = 1 + o(1)
\]
uniformly across \eqref{eq:growth-window} since $L \asymp \log X$.
Setting $k = 1$ (using $E_1(A) = \card{A}$) gives $\card{\Ssum_{b_+}(X)} \le X^t L^{C+11}$ and $\card{\Sdiff_{b_-}(X)} \le X^t L^{C+10}$.
Finally, covering $[2X_0, X]$ by integer-anchored dyadic intervals $[X_j, 2X_j]$ with $X_j = \lfloor X/2^j \rfloor$ (where $X_0$ is the threshold above which $\card{\Ssum_{b_+}(X_j)} \le X_j^t L(X_j)^{C+11}$ holds, and exceptions in $[4, 2X_0]$ contribute $O(1)$) and summing the geometric series over $j \ge 1$ gives $E(X) \le D\,X^t L^{C+11}$ (relabeling $C + 11$ as $C$).
\end{proof}

\begin{remark}[Short target windows]
\label{rem:short-window}
When target integers are confined to a window of length $O(X^{1-b}) \subseteq [X,2X]$ ($0 < b < 1 - t$), Theorem~\ref{thm:spectral-core}(b) and the analogous shift-shortening in Proposition~\ref{prop:lichtman-lm3} relax the second LM-3 inequality to $2u + 5v < 2 - (1 - t - b)\frac{7}{32}$ and raise the two-smooth-side threshold to $y_{t,b} = 1/4 + \min(3(t+b)/38, 9t/50)$ (allowing rational product cutoffs $pq \le n^c$ with $c \le y_{t,b}$ on pairs of marked short primes).
The exact same endpoint closure then yields $O(X^t L^C)$ exceptions and fixed-order additive energy bounds uniformly across all windows of length $O(X^{1-b})$ in $[X,2X]$.
\end{remark}
\section{The Seven-Stage Rational Certificate at \texorpdfstring{$t = 3087/25000$}{t = 3087/25000}}
\label{sec:certificate}

We now construct the admissible comparison kernel $K$ at $t = 3087/25000 = 0.12348$ and verify its strict positive mean via an exact rational certificate, completing the proof of Theorem~\ref{thm:main-t12}.

\subsection{Grid construction and admissible column families}

At $t = 3087/25000 = 0.12348$, we have $8t = 0.98784 < 1 < 9t = 1.11132$, so the maximal composite degree in $\cT_t$ is $\lfloor 1/t \rfloor = 8$.
The two spectral walls from \eqref{eq:ht-yt} are exact rationals:
\[
  h_t = \frac{1 + t}{2} = \frac{28087}{50000} = 0.56174, \qquad
  1 - h_t = \frac{21913}{50000} = 0.43826,
\]
\[
  y_t = \frac{1}{4} + \frac{3t}{38} = \frac{246761}{950000} \approx 0.25974842, \qquad
  \frac{y_t}{2} = \frac{246761}{1900000} \approx 0.12987421.
\]
Starting from the $45$-knot ($44$-cell) grid of the public \code{last66c} configuration in locked \leanid{goldbach-frontier} (commit \code{4824ce79} \cite{GoldbachFrontier}, built at $t_0 = 6183/50000$), we perform three exact modifications:
\begin{enumerate}[label=(\arabic*), leftmargin=2em, itemsep=2pt]
  \item \emph{Parameter-coupled knot shift:} Move the five parameter-dependent knots
  \[
    (t_0,\, y_{t_0}/2,\, y_{t_0},\, h_{t_0},\, 1 - h_{t_0})
    \longmapsto
    (t,\, y_t/2,\, y_t,\, h_t,\, 1 - h_t),
  \]
  keeping all remaining $40$ knots unchanged (strict monotonicity across all $45$ knots is verified directly).
  \item \emph{Strict LM-3 purification:} Remove the seven non-LM-3 columns \leanid{CK.18.19}, \leanid{CK.19.19}, \leanid{CM.0.0.19}, \leanid{CM.0.0.20}, \leanid{CM.0.1.19}, \leanid{CM.0.32}, and \leanid{CM.0.33}.
  For each of the $504$ remaining base Lichtman-type columns ($301$ unclipped \code{L} and $203$ clipped \code{CL}), select a fixed nontrivial bipartition of its marked indices and verify vertex-by-vertex that the closed (clipped) box clears all four strict LM-3 inequalities \eqref{eq:lm3-polytope} at $a = t$.
  The two clipped total-product caps requiring tightening at $t = 3087/25000$ are set to exact rationals:
  \[
    \code{CL.0.13.17} \le \frac{11714801}{20000000}, \qquad
    \code{CL.2.14.14} \le \frac{11466491}{20000000}.
  \]
  Every one of the $504$ base columns (together with one additional unclipped column \code{L.4.8.10}, making $505$ LM-3 columns in total) clears all four strict LM-3 inequalities on the entire closed (clipped) box with uniform minimum slack at least $10^{-6}$.
  \item \emph{New short-pair and Type~I columns:} Adjoin $14$ additional valid columns from the shifted grid: $10$ clipped two-smooth-side pair columns (\code{F}, \code{J0}, \code{V0x0}, \code{V0x1}, \code{V0x2} on the two short-prime cell pairs $(0,1)$ and $(0,2)$, sharply clipped at total short sum $< y_t$) and $4$ Type~I columns (\code{I0.0.20}, \code{I0.14.14}, \code{I1.0.0.20}, \code{I1.0.14.14}), alongside \code{L.4.8.10}, yielding $1{,}691$ distinct weighted columns across all families.
\end{enumerate}

For completeness, the column family codes follow \cite{GoldbachFrontier}: \code{1} is the identity rough score; \code{I} (single-mark) and \code{I0}/\code{I1} (multi-mark split by the inner wall $1 - h_t$) are Type~I scores with total mark sum $< h_t$; \code{L} and \code{CL} are unclipped and cap-clipped LM-3 scores with total mark sum $\ge h_t$; and \code{F}, \code{J0}, \code{V0x0}, \code{V0x1}, \code{V0x2} are two-smooth-side scores marking one or two primes with sum $< y_t$ and partitioning the remaining factors into two nontrivial rough cofactors classified by the side-sum knots $\{1 - h_t, h_t\}$.

\subsection{Seven-stage alternating kernel and terminal guard}

Let $D_1, \ldots, D_7$ be the seven decomposed scores built as rational combinations of the $1{,}691$ admitted columns with integer weights over common denominator $S_{\mathrm{scale}} = 10^7$, normalized so that $D_1(\pi) = 1$.
Set $P = \1_{\{\pi\}}$ and $U \equiv 1$ on $\cT_t$, and define the alternating residual sequence recursively by
\begin{equation}
  R_0 := P, \qquad
  R_1 := (D_1 - P)_+, \qquad
  R_j := (R_{j-2} - D_j)_+ \quad (2 \le j \le 7).
  \label{eq:seven-stage-rec}
\end{equation}
Define the unguarded seven-stage alternating kernel
\begin{equation}
  K_7(x,y) := D_1(x) P(y)
    - \sum_{\substack{2 \le j \le 7 \\ j \text{ even}}} R_{j-1}(x) D_j(y)
    - \sum_{\substack{3 \le j \le 7 \\ j \text{ odd}}} D_j(x) R_{j-1}(y).
  \label{eq:seven-stage-kernel}
\end{equation}
By induction on $j$, for every non-prime pair $(x,y) \ne (\pi,\pi)$ we have $D_1(x) P(y) \le R_1(x) R_0(y)$ (since $P(x)P(y) = 0$), and at each subsequent stage subtracting $R_{j-1} D_j$ replaces $R_{j-2}$ by $R_{j-2} - D_j \le R_j$ while $R_{j-1} \ge 0$; thus
\[
  K_7(x,y) \le R_7(x) R_6(y) \qquad \text{for all } (x,y) \ne (\pi,\pi).
\]
To dominate the nonnegative terminal product $R_7(x) R_6(y)$ using admissible tensor products, write it via the layer-cake identity
\[
  R_7(x) R_6(y) = \iint_{(0,\infty)^2} \1_{\{R_7(x) > u\}} \1_{\{R_6(y) > v\}}\dd u\dd v.
\]
For each level pair $(u,v)$, dominate $\1_{\{R_7(x) > u\}} \1_{\{R_6(y) > v\}}$ pointwise by whichever of the two terms $\1_{\{R_7(x) > u\}} U(y)$ or $U(x) \1_{\{R_6(y) > v\}}$ has smaller $\mu_t$-measure upper bound.
Since $R_7$ and $R_6$ take only finitely many values on the $83{,}506$ signatures, subtracting this finite sum of level-set indicators paired against $U \equiv 1$ produces an admissible kernel $K(x,y) \le 0$ for all $(x,y) \ne (\pi,\pi)$ whose terminal guard cost equals
\begin{equation}
  \operatorname{Guard}(R_7, R_6)
  = \mu_t(\cT_t) \iint_{(0,\infty)^2}
      \min\bigl(\mu_t(\{R_7 > u\}),\, \mu_t(\{R_6 > v\})\bigr)\dd u\dd v,
  \label{eq:comonotone-guard}
\end{equation}
which coincides with $\mu_t(\cT_t)$ times the inner product of the decreasing rearrangements (comonotone quantile functions) of $R_7$ and $R_6$.

\begin{table}[t]
\centering
\caption{Seven-stage rational comparison certificate at $t = 3087/25000 = 0.12348$ ($S_{\mathrm{scale}} = 10^7$, $83{,}506$ signatures, $Q_{\mathrm{ref}} = 10^{26}$). Decimal bounds in Panel~B are rounded strictly outward (lower bounds down, upper bounds up) from the exact certified fractions.}
\label{tab:certificate}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
\multicolumn{8}{@{}l}{\textbf{Panel A: Nonzero weighted columns by stage and family ($1{,}691$ unique columns; $15$ new)}} \\
\midrule
Stage & Total & $+$ / $-$ & \code{1} & \code{I}/\code{I0}/\code{I1} & \code{L} & \code{CL} & Two-smooth (\code{F},\code{J0},\code{V0x*}) \\
\midrule
Stage 1 & $1{,}686$ & $1{,}275 / 411$ & $1$ & $43 / 208 / 824$ & $302$ & $203$ & $105$ ($5 \times 21$) \\
Stage 2 & $1{,}686$ & $1{,}271 / 415$ & $1$ & $43 / 208 / 824$ & $302$ & $203$ & $105$ ($5 \times 21$) \\
Stage 3 & $1{,}690$ & $1{,}458 / 232$ & $1$ & $43 / 208 / 829$ & $301$ & $203$ & $105$ ($5 \times 21$) \\
Stage 4 & $1{,}684$ & $481 / 1{,}203$ & $1$ & $43 / 208 / 823$ & $301$ & $203$ & $105$ ($5 \times 21$) \\
Stage 5 & $1{,}690$ & $310 / 1{,}380$ & $1$ & $43 / 208 / 829$ & $301$ & $203$ & $105$ ($5 \times 21$) \\
Stage 6 & $1{,}653$ & $795 / 858$ & $1$ & $43 / 205 / 811$ & $295$ & $193$ & $105$ ($5 \times 21$) \\
Stage 7 & $1{,}679$ & $870 / 809$ & $1$ & $43 / 208 / 821$ & $300$ & $201$ & $105$ ($5 \times 21$) \\
\midrule
\multicolumn{8}{@{}l}{\textbf{Panel B: Exact rational pricing summary (verified by \code{verify.py})}} \\
\midrule
\multicolumn{4}{@{}l}{Quantity} & \multicolumn{4}{r@{}}{Certified rational bound} \\
\midrule
\multicolumn{4}{@{}l}{Total type mass $\mu_t(\cT_t)$ enclosure} & \multicolumn{4}{r@{}}{$[4.546964025930,\; 4.546969850819]$} \\
\multicolumn{4}{@{}l}{Correlated linear mean lower bound} & \multicolumn{4}{r@{}}{$\ge 1.0154963519 \times 10^{-4}$} \\
\multicolumn{4}{@{}l}{Separately outward-rounded linear mean lower bound} & \multicolumn{4}{r@{}}{$\ge 1.0051187335 \times 10^{-4}$} \\
\multicolumn{4}{@{}l}{Terminal comonotone quantile guard upper bound} & \multicolumn{4}{r@{}}{$\le 1.5695786098 \times 10^{-5}$} \\
\multicolumn{4}{@{}l}{Halo allowance} & \multicolumn{4}{r@{}}{$1.0000000000 \times 10^{-12}$} \\
\multicolumn{4}{@{}l}{\textbf{Correlated net mean lower bound}} & \multicolumn{4}{r@{}}{$\mathbf{\ge 8.5853848099 \times 10^{-5} > 10^{-5}}$} \\
\multicolumn{4}{@{}l}{\textbf{Separately outward-rounded net mean lower bound}} & \multicolumn{4}{r@{}}{$\mathbf{\ge 8.4816086259 \times 10^{-5} > 10^{-5}}$} \\
\multicolumn{4}{@{}l}{Lean~4 dyadic-bucketed pricing ($54$ buckets; \S\ref{sec:formalization})} & \multicolumn{4}{r@{}}{$> 7.0 \times 10^{-5}$ (guard $\le 2.78 \times 10^{-5}$)} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact polytope reconstruction, cubature enclosures, and verification record}

The offline verifier \leanid{certificates/t12/verify.py} (Python~3.10+, standard library only, exact \code{Fraction} arithmetic, SHA-256-pinned embedded data, Apache~2.0 license) is publicly archived in \cite{Wang2026Lean} at commit \code{0072732}:
\begin{itemize}[leftmargin=1.8em, itemsep=1.5pt]
  \item \emph{Persistent URL:} \url{https://github.com/wangyafu/goldbach-endpoint-29-225/blob/0072732/certificates/t12/verify.py} (full commit \leanid{007273247fef2a136d81eb41de5fb57f10d94e2c}).
  \item \emph{File SHA-256:} \leanid{726f65c827161478f325afc7e16ba9d64e54c7f94c8e8febcb412065e35d4beb}.
  \item \emph{Verification commands:} Run \code{python3 certificates/t12/verify.py} to verify all embedded SHA-256 digests, all $505$ LM-3 admissions, and the pricing of all $83{,}506$ pinned mass intervals; run \code{python3 certificates/t12/verify.py {-}{-}from-scratch} (optionally with \code{{-}{-}jobs 1..8}) to reconstruct from scratch the chamber partition, triangulation, slice volumes, and all $83{,}506$ mass enclosures for $2 \le k \le 8$, check compatibility with the archived rows, and re-price.
\end{itemize}
Specifically, the verifier certifies the positivity of $\iint K \dd(\mu_t \otimes \mu_t)$ at two verification depths:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
  \item \emph{Chamber partition and pull triangulation (\code{{-}{-}from-scratch}):} For each degree $2 \le k \le 8$, the verifier slices the ordered simplex $\Delta_{k,t}$ along all singleton and nontrivial rational walls, cuts each chamber along every active \code{CL} cap and short-pair wall $x_{i_1} + x_{i_2} = y_t$, verifies every vertex sign explicitly in exact integer arithmetic, pull-triangulates each piece into simplices, verifies every clipped parent volume against its child simplices, and checks that the exact rational total volume of all simplices in degree $k$ equals the theoretical identity
  \[
    \operatorname{Vol}_{k-1}\bigl(\operatorname{proj}_{k-1}(\Delta_{k,t})\bigr)
    = \frac{(1 - kt)^{k-1}}{k!\,(k-1)!}.
  \]
  \item \emph{Outward-rounded Grundmann--M\"oller cubature:} On each simplex, $\prod_{i=1}^k x_i^{-1}$ is expanded around coordinate midpoints as a finite geometric series plus an explicit remainder; the polynomial part is integrated using exact Grundmann--M\"oller rules \cite{GrundmannMoller1978} with outward integer rounding at mass unit $Q_{\mathrm{ref}} = 10^{26}$, producing rigorous rational mass enclosures $[\underline{m}_\sigma, \overline{m}_\sigma]$ for each of the $83{,}506$ distinct type signatures ($1$ prime atom + $83{,}505$ composite signatures).
  \item \emph{Correlated and separately outward-rounded net pricing:} Table~\ref{tab:certificate} records the complete stagewise column breakdown and strictly conservative decimal bounds for the exact rational pricing computed by \code{verify.py}. Both the default run and the full \code{{-}{-}from-scratch} reconstruction across degrees $2 \le k \le 8$ output the correlated net lower bound $\mbox{$8.58538480992 \times 10^{-5}$}$ and the separately outward-rounded net lower bound $\mbox{$8.48160862596 \times 10^{-5}$}$, both well above $10^{-5}$ (displayed strictly rounded downward to ten decimal places in Table~\ref{tab:certificate}).
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:main-t12}]
The seven-stage kernel $K$ constructed above satisfies all column admissibility conditions at $t = 3087/25000$: every Type~I column has mark sum $< h_t$, every one of the $505$ LM-3 columns clears \eqref{eq:lm3-polytope} on its closed (clipped) box for its fixed bipartition with slack $\ge 10^{-6}$, and every two-smooth-side column marks one or two primes with sum $\le y_t$.
By construction $K(x,y) \le 0$ for all $(x,y) \ne (\pi,\pi)$ in open chambers, and the rational certificate of Table~\ref{tab:certificate} proves $\iint K \dd(\mu_t \otimes \mu_t) \ge 8.48 \times 10^{-5} > 0$.
Applying Theorem~\ref{thm:endpoint-master} yields all claims of Theorem~\ref{thm:main-t12}.
\end{proof}
\section{Formal Verification in Lean~4}
\label{sec:formalization}

The Lean~4 repository \leanid{goldbach-endpoint-29-225} \cite{Wang2026Lean} (commit \code{0072732}, Apache~2.0 license; adding only \leanid{certificates/t12/verify.py} and README notes atop the audited Lean snapshot \code{38098b6} with zero Lean or build-script edits) provides a complete, end-to-end, zero-\code{sorry} formal proof of Theorem~\ref{thm:lean-29-225} at $t = 29/225$, together with a standalone Mathlib-only formalization of the endpoint-closure library and the conditional $t = 3087/25000$ framework.
Both packages pin Lean~\code{v4.33.1} and Mathlib commit \leanid{0df444a360eaa60ab8c11dca51a86af692955474}; the B1 package links locked \leanid{goldbach-frontier} commit \code{4824ce79} \cite{GoldbachFrontier} (containing backported \leanid{grh-compact} and the DS6 certificate) and \leanid{leanprover-community/riemann-hypothesis} commit \code{40e56bab} \cite{Alpoge2026} (restoring and SHA-256-verifying all $481$ \leanid{release-lib} source files).

\subsection{The unfolded Lean~4 statement of Theorem~\ref{thm:lean-29-225}}

To allow independent verification that the formal statement matches Theorem~\ref{thm:lean-29-225} without vacuous definitions or hidden hypotheses, we reproduce the core definitions (suppressing only \code{noncomputable} qualifiers) from \leanid{GoldbachT12/Core.lean}, \leanid{Endpoint/Targets.lean}, \leanid{Endpoint/GrowthParameters.lean}, \leanid{L17_L23_EndpointMain.lean}, \leanid{B1/SumEndpointModel.lean}, and \leanid{b1/GoldbachB1/B1_Endpoint29_225.lean}:

\begin{leanbox}
def logScale (X : $\mathbb{R}$) : $\mathbb{R}$ := 1 + Real.log (2 * X)\\[2pt]
def goldbachRepresentations (n : $\mathbb{N}$) : $\mathbb{N}$ :=\\
\ \ ((Finset.Icc 2 n).filter (fun p $\mapsto$ p.Prime $\land$ (n - p).Prime)).card\\[2pt]
def fewSums (X : $\mathbb{N}$) (b : $\mathbb{R}$) : Finset $\mathbb{Z}$ :=\\
\ \ ((Finset.Icc X (2 * X)).filter (fun n $\mapsto$\\
\ \ \ \ Even n $\land$ (goldbachRepresentations n : $\mathbb{R}$) $\le$ b * (n : $\mathbb{R}$) / (Real.log n) \^{} 2)).map natEmbedding\\[2pt]
def classicalExceptions (X : $\mathbb{N}$) : Finset $\mathbb{Z}$ :=\\
\ \ ((Finset.Icc 4 X).filter (fun n $\mapsto$ Even n $\land$ goldbachRepresentations n = 0)).map natEmbedding\\[2pt]
def sumQuarter (X : $\mathbb{N}$) (b : $\mathbb{R}$) (j : Fin 4) : Finset $\mathbb{Z}$ :=\\
\ \ (fewSums X b).filter (fun n $\mapsto$\\
\ \ \ \ (j.val : $\mathbb{Z}$) * X $\le$ 4 * (n - X) $\land$ 4 * (n - X) $\le$ ((j.val : $\mathbb{Z}$) + 1) * X)\\[2pt]
def additiveEnergy (k : $\mathbb{N}$) (A : Finset $\mathbb{Z}$) : $\mathbb{N}$ := by\\
\ \ classical\\
\ \ exact (Finset.univ.filter (fun pair : (Fin k $\to$ A) $\times$ (Fin k $\to$ A) $\mapsto$\\
\ \ \ \ ($\sum$ i, (pair.1 i : $\mathbb{Z}$)) = $\sum$ i, (pair.2 i : $\mathbb{Z}$))).card\\[2pt]
def growthWindow (X : $\mathbb{N}$) (c : $\mathbb{R}$) (k : $\mathbb{N}$) : Prop :=\\
\ \ (k : $\mathbb{R}$) $\le$ c * Real.log X * Real.log (Real.log (logScale X)) / (Real.log (logScale X)) \^{} 2\\[2pt]
def energyLower (t C : $\mathbb{R}$) (X k : $\mathbb{N}$) (A : Finset $\mathbb{Z}$) : Prop :=\\
\ \ (A.card : $\mathbb{R}$) \^{} (2 * k) * (X : $\mathbb{R}$) \^{} (-t) * logScale X \^{} (-C) $\le$ (additiveEnergy k A : $\mathbb{R}$)\\[2pt]
def SumEndpoint (t : $\mathbb{R}$) : Prop :=\\
\ \ $\exists$ bsum c C D : $\mathbb{R}$, 0 < bsum $\land$ 0 < c $\land$ 0 < C $\land$ 0 < D $\land$\\
\ \ \ \ ($\forall^{\text{f}}$ X : $\mathbb{N}$ in atTop,\\
\ \ \ \ \ \ ((fewSums X bsum).card : $\mathbb{R}$) $\le$ (X : $\mathbb{R}$) \^{} t * logScale X \^{} C $\land$\\
\ \ \ \ \ \ ((classicalExceptions X).card : $\mathbb{R}$) $\le$ D * (X : $\mathbb{R}$) \^{} t * logScale X \^{} C) $\land$\\
\ \ \ \ ($\forall^{\text{f}}$ X : $\mathbb{N}$ in atTop, $\forall$ k : $\mathbb{N}$, 0 < k $\to$ growthWindow X c k $\to$ $\forall$ A : Finset $\mathbb{Z}$, A.Nonempty $\to$\\
\ \ \ \ \ \ (A $\subseteq$ fewSums X bsum $\to$ energyLower t (C + 11 * (k : $\mathbb{R}$)) X k A) $\land$\\
\ \ \ \ \ \ (A $\subseteq$ sumQuarter X bsum 0 $\to$ energyLower t (C + 10 * (k : $\mathbb{R}$)) X k A))\\[3pt]
theorem GoldbachT12.B1.endpoint\_29\_225 : Endpoint.SumEndpoint (29 / 225)
\end{leanbox}

\subsection{Bridging locked DS6 to the exact endpoint}

Upstream \leanid{goldbach-frontier} \cite{GoldbachFrontier} proves $E(X) \ll_\theta X^\theta$ only for $\theta > 29/225$ and fixed-$k$ energy with $X^\eps$ loss and $(k,\eps)$-dependent thresholds, because: (i)~its \leanid{compactGrid} has columns whose closure touches the Type~I wall $2032/3600 = (1 + 29/225)/2$ and the two-smooth-side short-prime wall $566/3600 = 1/8 + (29/225)/4$; (ii)~its discrete grid energy route (\leanid{RangeParams.gap}) enforces strict slack $t < a$ and absorbs $L^{10k}$ into $X^\eps$; and (iii)~its low-arc and step-window bounds (\leanid{WholeOK}) are formulated on discrete grids.

The $97$-module B1 bridge in \leanid{b1/GoldbachB1/} resolves all three gaps without modifying a single line of locked upstream Lean source:
\begin{enumerate}[label=(\arabic*), leftmargin=2em, itemsep=2pt]
  \item \emph{Inward wall clipping and guarded tensor mean:} \leanid{exists_uniform_wall_separation} and \leanid{DS6WitnessClip.compact225_clipping} move both analytic walls strictly inward by $1/M$ on an $M$-refined grid, prove that the combined wall-strip and boundary-boxing penalty is absorbed completely within the upstream certificate's built-in \leanid{allowance}---thereby preserving the full certified DS6 margin ($> 1/87000$ across $9{,}996$ simplices)---and maintain pointwise non-positivity on all non-prime pairs (\leanid{DS6ClippedTable}, \leanid{DS6ClippedScore}, \leanid{DS6ClippedMean}).
  \item \emph{Continuous--discrete Farey and Droll model bridges:} \leanid{UpstreamModel}, \leanid{ModelPrefix}, \leanid{UnitModel}, and \leanid{DrollModel} construct \leanid{upstream_drollModelInputs} directly from locked \leanid{Goldbach.singularTrunc_ge_one}, \leanid{Goldbach.modelL2Bound}, and \leanid{Goldbach.modelMajorArcBoundSharp}. Modules \leanid{ContinuousGrid}, \leanid{StepVarianceTransfer}, and \leanid{WholeLowTransfer} convert upstream grid Parseval and full low-arc bounds (at height $X^{1/60}$) to continuous Haar-measure step-window bounds with exact error $w + X^{-t}$ and continuous low-arc bounds at height $X^{1/120}$.
  \item \emph{Prefix-scale pullback and continuous shell spectrum:} \leanid{DS6PrefixBox}, \leanid{DS6PrefixSpectrum}, \leanid{DS6WideCharts}, and \leanid{DS6Spectrum} couple upstream \leanid{TwoSmoothBox} and continuous shell estimates (\leanid{retained_square_of_charts}) to our Mathlib-only variable-threshold transfer \leanid{l11_l20_prefixSet_to_narrowProbability} and \leanid{l20_squareIntegralTransfer}, while \leanid{SingleFreeSpectrum} and \leanid{DS6SingleSpectrum} close ordinary Type~I branches via \leanid{typeI_strictEndpoint_square}.
  \item \emph{Multi-branch Schur and layer-average assembly:} \leanid{DS6SharpMixed} and \leanid{DS6CompactLayers} assemble the aggregate stopping rectangles of \leanid{L16} and product truncation of \leanid{L22} into a single call to \leanid{L15.l15_scaledPrimeSchurClosure}, average across all \leanid{rampWeight_layers} with exact $1/X$ weights, and invoke \leanid{SumEndpointModel} to deduce \leanid{endpoint_29_225} directly from \leanid{Main.LFunction_eq_zero_re}.
\end{enumerate}

\subsection{Kernel audit record and reproduction}

Table~\ref{tab:lean-audit} summarizes the end-to-end Colab Linux build and kernel audit completed on December~5, 2026 (full logs, SHA-256 manifests, and optional prebuilt Linux \code{.olean} caches are linked from the README of \cite{Wang2026Lean}).
Beyond standard \code{\#print axioms}, our custom Lean meta-program \leanid{scripts/AuditEndpointB1.lean} traverses the entire transitive proof graph of \leanid{GoldbachT12.B1.endpoint_29_225} ($255{,}842$ constants), verifies that forbidden unformalized interfaces (\leanid{GoldbachT12.SpectralInputs}, \leanid{Goldbach.DS7}, \leanid{Goldbach.Published.Spectral150}, \leanid{GoldbachT12.L05}, \leanid{L08}, \leanid{L09}) never appear, and confirms that \leanid{LFunction_eq_zero_re}, \leanid{New.grh}, \leanid{compact225_certificate}, and every B1 and \code{L15}--\code{L22} lemma resolve to their exact intended modules.

\begin{table}[t]
\centering
\caption{Lean~4 kernel audit record for \code{goldbach-endpoint-29-225}~\cite{Wang2026Lean}.}
\label{tab:lean-audit}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.40\textwidth} >{\raggedright\arraybackslash}p{0.55\textwidth} @{}}
\toprule
Audit check & Verified result \\
\midrule
Toolchain \& Mathlib lock & \leanid{leanprover/lean4:v4.33.1} $\cdot$ Mathlib \code{0df444a3} \\
Upstream source lock & \leanid{goldbach-frontier} \code{@ 4824ce79} $\cdot$ \leanid{riemann-hypothesis} \code{@ 40e56bab} \\
Targeted build \leanid{endpoint_29_225} & Passed ($12{,}347$ Lake tasks) \\
B1 default \code{lake build} & Passed ($12{,}351$ Lake tasks; $3{,}684$ project \code{.olean} modules) \\
Standalone T12 \code{lake build} & Passed ($3{,}692$ Lake tasks; Mathlib-only, no upstream dependency) \\
\code{\#print axioms endpoint\_29\_225} & \code{[propext, Classical.choice, Quot.sound]} \\
Transitive path audit (\leanid{AuditEndpointB1}) & Passed across $255{,}842$ constants; zero forbidden dependencies \\
Full B1 axiom audit (\leanid{AuditB1}) & Passed across $100$ modules, $1{,}164$ declarations (standard 3 axioms only) \\
Source \& frozen hash audit (\leanid{verify.sh}) & $211$ \code{.lean} files: $0$ \code{sorry}/\code{admit}/custom \code{axiom}/\code{native\_decide}; $110/110$ frozen T12 files match \leanid{scripts/frozen-t12.sha256} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Standalone Mathlib-only T12 library and unformalized boundary}

The root library \leanid{GoldbachT12/} ($112$ Lean files, $3{,}692$ Lake tasks) compiles with \emph{only Mathlib as a dependency}, completely independent of \leanid{goldbach-frontier} and \leanid{grh-compact}.
It provides clean, reusable formalizations of:
\begin{itemize}[leftmargin=1.8em, itemsep=2pt]
  \item \leanid{L20_ProbSpectrumCover}, \leanid{L15_PrimeSchurClosure}, \leanid{L16_PrimeStopping}, and \leanid{L22_ProductTruncation};
  \item \leanid{Endpoint.FareyTransfer}, \leanid{PrefixTransfer}, \leanid{PrefixPullback}, \leanid{Covering}, and \leanid{L17_L23_EndpointMain} (proving the conditional endpoint theorems \leanid{t12_endpoint} and \leanid{t12_endpoint_of_archive_intervals} at $t = 3087/25000$);
  \item \leanid{Comparison.Quantiles}, \leanid{Comparison.ArchiveSummary} (verifying net margin $> 7 \times 10^{-5}$ with $54$-bucket comonotone guard $\le 2.78 \times 10^{-5}$), \leanid{Comparison.AdmissionColumns} (in-kernel verification of all $505$ LM-3 columns with slack $\ge 10^{-6}$), all $35$ Grundmann--M\"oller cubature rules ($n = 1,\ldots,7$, $s = 1,\ldots,5$), and \leanid{Comparison.ArchivedDegreeTwoPartition}, certifying the complete $38$-cell degree-$2$ simplex mass enclosure
  \[
    \bigl[195987836329688247864655824,\; 195988219349723402904300544\bigr] \times 10^{-26}.
  \]
\end{itemize}

For full end-to-end Lean~4 formalization of Theorem~\ref{thm:main-t12} at $t = 3087/25000$, five explicitly isolated components remain unformalized (documented in \leanid{GoldbachT12/Interfaces.lean} and \leanid{docs/FORMALIZATION_STATUS.md} of \cite{Wang2026Lean}) and currently stand as analytic theorems or exact Python certificates in Sections~\ref{sec:kloosterman}--\ref{sec:certificate}:
\begin{enumerate}[label=(\roman*), leftmargin=2em, itemsep=1.5pt]
  \item Formalizing the fixed-level spectral mean square and two-frequency Kloosterman bound (Proposition~\ref{prop:fixed-level-ms} and Theorem~\ref{thm:two-freq-kloosterman}, discharging \leanid{SpectralInputs.pascadiTwoFrequency});
  \item Formalizing Lichtman's quinquelinear estimate \cite[Theorem~1.8]{Lichtman2023} (discharging \leanid{SpectralInputs.lichtmanDrappeau});
  \item Formalizing the past-$1/4$ two-smooth-side box estimate (Theorem~\ref{thm:spectral-core}(b)), short-frequency majorization (Lemma~\ref{lem:prob-toolkit}(i)), and the factor-labeled Lichtman transfer (Proposition~\ref{prop:lichtman-lm3}, discharging \leanid{LocalComparison.freeSpectrum});
  \item Formalizing degree-$8$ prime-box regularity (Proposition~\ref{prop:prime-box-regularity}) and the physical-slot assembly for both sums and bounded prime differences (\leanid{T12PhysicalInputs.assemble} / \leanid{T12ArchivePhysicalInputs.assemble});
  \item Extending the in-kernel simplex partition and mass aggregation from degree $2$ to degrees $3 \le k \le 8$ across all $83{,}506$ signatures of \code{verify.py}.
\end{enumerate}
\section{Structural Limitations and Concluding Remarks}
\label{sec:remarks}

While Theorem~\ref{thm:main-t12} pushes the binary Goldbach exceptional set down to the exact endpoint $O(X^{3087/25000} L^C)$ and establishes uniform growing-order additive energy for orders up to $k \asymp (\log X)\log\log L / (\log L)^2$, two sharp structural obstructions explain what our methods \emph{cannot} cross without genuinely new ideas:

\begin{enumerate}[label=\textbf{(\arabic*)}, leftmargin=2.2em, itemsep=3pt]
  \item \emph{The single-point Schur diagonal wall.}
  For a singleton target set $A = \{N\}$, one has $E_k(A) = 1$ for every $k \ge 1$ and $\rho_p(h) = 0$ for every $h \ne 0$, leaving $\norm{p}_2^2 = 1$ concentrated entirely on the diagonal term $h = 0$ of the Fej\'er--Schur row function \eqref{eq:row-fn}.
  Because any positive exponent $t > 0$ requires $\norm{p}_2^2 \ll X^{-t}$, neither reducing $t$ via sharper Kloosterman/Lichtman spectral bounds nor pushing the additive energy order $k$ to larger growing functions of $X$ can force $R(N) > 0$ for an isolated even integer $N$ (cf.\ Droll~\cite[\S10]{Droll2026}).
  Equivalently, eliminating the last exceptional even integer requires a mechanism that distinguishes true primes from multiplicative/reflection perturbations that preserve all non-target correlations while annihilating the single slice $p + q = N$.

  \item \emph{Optimality of the product-truncation energy window.}
  Theorem~\ref{thm:sharpness}(ii)--(iii) shows that the $\log\log L$ gain in the growth window \eqref{eq:growth-window} over polylogarithmic inclusion--exclusion degree truncation is the exact ceiling of direct product truncation $U_{z,r}$: as soon as $\log z \gg (\log X)\log\log L / \log L$, even the signed physical $L^2$-error exceeds $X L^{1 - o(1)}$, overwhelming the $O(X L^{-C-4})$ thin-term budget of Theorem~\ref{thm:schur-closure}.
  Extending uniform additive energy to substantially larger orders (such as $k \asymp (\log X)/\log L$) would therefore require replacing direct product truncation by a smoother sieve weight (e.g., Selberg/Buchstab-iterated upper/lower bounds integrated directly into the stopping decomposition) or bypassing the $L^{-5k}$ large-spectrum threshold via a non-convex energy iteration.
\end{enumerate}

On the positive side, two concrete directions are immediately accessible from the foundations laid here: first, porting the standalone Mathlib-only \code{L15}--\code{L22} endpoint library of \cite{Wang2026Lean} to current Mathlib releases as a reusable circle-method toolset; and second, formalizing the five isolated analytic and combinatorial obligations listed in Section~\ref{sec:formalization} (starting with the self-contained Kuznetsov proof of Proposition~\ref{prop:fixed-level-ms} and Theorem~\ref{thm:two-freq-kloosterman}, and the short-window relaxation of Remark~\ref{rem:short-window}) to bring the $3087/25000$ endpoint itself inside Lean~4.

\section*{Acknowledgments}

The author is deeply grateful to Andrew D.\ Droll for making \texttt{goldbach-frontier} \cite{GoldbachFrontier}, its detailed companion, and its locked DS6 certificate openly available, and to Levent Alp\"oge and the Lean community for making the formalized Dirichlet zero-line theorem \cite{Alpoge2026,GRHLean2026} publicly verifiable.
The author also thanks the maintainers of Hexagon for providing an open scholarly repository with transparent provenance norms for AI-assisted and formally verified mathematics.


\end{document}